\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\usepackage{enumitem,booktabs,array}
\setlist{leftmargin=2em,itemsep=3pt,topsep=4pt,parsep=0pt}
\usepackage[dvipsnames]{xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\definecolor{ink}{HTML}{12385A}
\definecolor{sea}{HTML}{006863}
\definecolor{clay}{HTML}{9F431D}
\definecolor{leaf}{HTML}{176442}
\definecolor{wine}{HTML}{8E2630}
\definecolor{paperbg}{HTML}{F7F9FB}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=wine,citecolor=leaf,urlcolor=ink,
 linktocpage=true,pagebackref=true,bookmarksopen=true,bookmarksopenlevel=1,
 bookmarksnumbered=true,
 pdfauthor={Kun He and Wenjie Jian},
 pdftitle={A Quantitative Strengthening of Schanuel's Conjecture},
 pdfsubject={Simultaneous Lifting and Short Integer Relations on Exponential Graphs}]{hyperref}
\usepackage{bookmark}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifcase #1\relax\or
  \textcolor{gray}{\footnotesize(Cited on p.~#2.)}\else
  \textcolor{gray}{\footnotesize(Cited on pp.~#2.)}\fi}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools}

\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\crefname{claim}{Claim}{Claims}
\crefname{remark}{Remark}{Remarks}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cU}{\mathcal{U}}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Norm}{N}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spn}{span}

\DeclareMathOperator{\haff}{h_{\mathrm{aff}}}

\title{\vspace{-1.2em}\textbf{A Quantitative Strengthening of Schanuel's Conjecture}\\[7pt]
{\large Simultaneous Lifting and Short Integer Relations on Exponential Graphs}}
\author{Kun He\thanks{Renmin University of China. Email: \texttt{hekun2023@ruc.edu.cn}.}
  \and Wenjie Jian\thanks{Beijing Institute of Technology. Email: \texttt{1120233310@bit.edu.cn}.}}
\date{}

\begin{document}
\pagenumbering{roman}
\pdfbookmark[0]{Title and Abstract}{front}
\maketitle
\thispagestyle{empty}
\begin{abstract}
Schanuel's conjecture bounds the rational rank of a tuple $z$ of
complex numbers by the transcendence degree of $(z,\exp z)$.
Using OpenAI's finite-precision mixed Shimura comparison theorem, we
prove a quantitative strengthening that also applies to approximate
polynomial relations.

Let $z\in\C^s$, $0\le p<s$ and $X\ge2$, with $|z_j|,|e^{\pm z_j}|\le e^X$.
Suppose every choice of $p+1$ coordinates of $(z,\exp z)$ satisfies
a nonzero polynomial equation up to an error of at most $e^{-T}$.
For each equation, the degree, the logarithmic heights of its coefficients
and the degree of their number field are at most $X$.
There is a computable exponent $b=b(s)$ such that for $T\ge X^b$
all these equations hold exactly at a common point $(z',\exp z')$.
Its arguments satisfy $s-p$ independent integer relations $q_i\cdot z'=0$,
with
\[
 \|z'-z\|_\infty\le \exp(-T/X^{b/4}),\qquad
 \sum_{i=1}^{s-p}\log(2+\|q_i\|_\infty)\le X+b\log X.
\]
For exact equations, the bound on the rows is independent of $T$.
Passing to a constant subsequence of row tuples as $T\to\infty$
gives the relations at $z$ itself and recovers Schanuel's inequality.

The result extends to mixed systems with algebraic powers and
multiplicative shifts that stay fixed during the correction.
We derive a quantitative estimate for exponential towers and compute
the full zero set of an integer linear recurrence of arbitrary order.
On the real exponential graph over a unit box of fixed dimension,
we decide feasibility of Boolean combinations of polynomial sign
conditions in polynomial bit time for dense integer input.
We also obtain polynomial root barriers for fixed real numbers
definable without parameters in the real exponential field.
\end{abstract}

\medskip
\begin{center}
\begin{minipage}{.90\linewidth}
\noindent\textcolor{ink}{\rule{\linewidth}{.45pt}}\par\smallskip
\small
\noindent\textbf{Effectivity and main inputs.}
The lifting results build on \Cref{in:algebraic,in:comparison}, including
Lemma~6.1, Theorem~7.6, and the Kummer presentation in \S10.1
of~\cite{OAI}, invoking the comparison theorem only at $g=0$.
Proof search gives computable exponents without practical
numerical estimates. In the fixed-dimensional algorithms these exponents
are constants. We give no running-time bound for the general box
or recurrence algorithms.
\par\medskip
\noindent\textbf{AI disclosure and status of this draft.}
GPT-6.3 Astra produced the core proof of the main theorem.
We used AI tools to check intermediate claims and to draft and revise
the manuscript. This research draft has not been formally verified.
\end{minipage}
\end{center}
\vfill
\begin{center}
\small\textit{For the consequences and their precise statements, see
\hyperref[sec:applications]{Section~\ref*{sec:applications}, p.~\pageref*{sec:applications}}.}
\end{center}

\clearpage
\pdfbookmark[0]{Contents}{contents}
\setcounter{tocdepth}{2}
\begingroup\small\tableofcontents\endgroup
\vfill
\begin{center}
\begin{minipage}{.93\linewidth}
\small
\noindent\textcolor{ink}{\rule{\linewidth}{.45pt}}\par\medskip
\noindent\textbf{Reading guide}
\par\smallskip
\noindent\textit{What follows from lifting?}
\Cref{sec:applications} gives the pointwise inequality and the tower bound.
See Appendix~\ref{app:recurrences} for recurrence zeros and Appendix~\ref{app:signs} for
exact computation on the real graph.\par\smallskip
\noindent\textit{Purely algebraic/analytic engine (\Cref{sec:alg-analysis,sec:refinement,sec:diff-proj}).}
Everything in \Cref{sec:alg-analysis} is elementary and self-contained.
\Cref{sec:refinement,sec:diff-proj} use only \Cref{in:algebraic} (fixed-dimension low-complexity algebraic elimination and real cylindrical algebraic decomposition) and are independent of the finite-precision comparison theorem (\Cref{in:comparison}).
\par\medskip
\noindent\textit{Where the mixed Shimura comparison theorem enters (\Cref{sec:kummer}).}
\Cref{in:comparison} (\cite[Theorem~7.6]{OAI}) is invoked \emph{only} at the single coarse precision scale $g=0$ in \Cref{sec:kummer}, to supply (i) an initial real-imaginary gap point on the exponential graph and (ii) base-layer short integer rows sharing a column-truncated product budget. All arbitrary-precision refinements in \Cref{sec:main-thm,sec:path-margin,sec:compact-box} are driven solely by the algebraic/analytic engine.
\par\medskip
\noindent\textit{Two independent routes to arithmetic distance lower bounds.}
\Cref{sec:main-thm} derives the arithmetic distance bound (\Cref{cor:distance-arbitrary}) directly from the arbitrary-precision lifting theorem (\Cref{thm:main-lifting}).
\Cref{sec:cond-q135} gives a second, self-contained reduction (\Cref{thm:distance-fixed}, without invoking \Cref{in:comparison}) showing that fixed-precision common lifting alone, together with \Cref{in:algebraic}, already implies the arithmetic distance lower bound.
\end{minipage}
\end{center}
\vfill
\clearpage
\pagenumbering{arabic}

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Motivation and overview}

How much arithmetic information survives when polynomial equations
hold only approximately? Consider Schanuel's conjecture
\cite{Lang66,OAISchanuel} in the form
\[
 \dim_{\Q}\spn_{\Q}\{z_1,\ldots,z_s\}
 \ \le\ \trdeg_{\Q}\Q(z_1,\ldots,z_s,e^{z_1},\ldots,e^{z_s}).
\]
If every $p+1$ coordinates on the right are algebraically dependent,
with $0\le p<s$, the conjecture predicts $s-p$ independent integer
relations among the arguments. How large must their coefficients be?
If the polynomial equations have small residuals, how far must we
move the arguments to recover the equations and the integer relations
at the same point?

We study both questions on the exponential graph and in the presence
of fixed algebraic powers $U_i=a_i^{n_i}$ and multiplicatively shifted
exponentials $V_j(z)=e^{z_j}\prod_{\ell=1}^r\alpha_\ell^{M_{j\ell}}$.
This setting connects transcendence on exponential graphs~\cite{Ax71}
with the study of linear recurrences and the real exponential
field~\cite{MW96}. Only the arguments $z_j$ may move.

\Cref{sec:applications} illustrates the two questions with Schanuel's
inequality, exponential towers, recurrence zeros, and exact feasibility
on the real exponential graph. Each uses a different feature of the
lifting results. The recurrence argument uses only the discrete
specialization. The proof of Schanuel's inequality uses a bound on
integer relations that stays fixed as the error tends to zero.

In \Cref{thm:main-lifting}, once the discrete exponents satisfy
$n_i\ge u=X^b$ for a dimension-dependent computable exponent
$b\ge B(d,s,r)$, we can ask for \emph{any} precision $T\ge u$.
The displacement is at most $\exp(-T/u^{1/4})$. Each test that is
nonzero at the corrected point has modulus greater than
$\exp(-T/u^{1/8})$ at both points.
At the same time, when every $h$-tuple of continuous coordinates $(z,V(z))$ carries a small test, we obtain $s-h+1$ linearly independent integer relations $q_i\cdot z'=0$ at the \emph{same} lifted point $z'$ whose logarithmic lengths share a single column-truncated budget determined by the largest $\min(h-1,d+r+1)$ scales among $n_i$, the columns of $M$, and $\|z\|_\infty$.

A key architectural feature of our proof is the clean isolation of the coarse-scale arithmetic step.
The finite-precision comparison theorem of~\cite{OAI} (\Cref{in:comparison}) is invoked \emph{only} at the single coarse scale $g=0$ (\Cref{sec:kummer}), where it produces two ingredients: an initial real-imaginary gap point on the exponential graph, and a base-layer rank-defect bound yielding short integer rows with a shared column-truncated budget.
Everything beyond that single coarse step---raising the precision from $g=0$ to arbitrary $\Lambda = T/u^{1/4}$, constructing continuous graph arcs preserving closed semialgebraic constraints and strict signs, and descending differential rank defects along chains of irreducible low loci---is carried out by a purely algebraic and real-analytic engine (\Cref{sec:alg-analysis,sec:refinement,sec:diff-proj}) that depends only on fixed-dimension low-complexity algebraic elimination (\Cref{in:algebraic}) and does not re-invoke~\cite[Theorem~7.6]{OAI}.

This separation of concerns pays an immediate structural dividend in our study of quantitative arithmetic distance lower bounds (bounding polynomial evaluations below in terms of linear-form distances $\Delta_R(z)$).
We establish these bounds by \emph{two} independent routes:
\begin{enumerate}
\item From our arbitrary-precision lifting theorem (\Cref{thm:main-lifting}), a short direct argument (\Cref{cor:distance-arbitrary}) yields the row bound $R_*=kX+b\log X$ and exponent $H^{1/4}$ without changing the threshold function beyond $\max\{B,8(s+1)\}$.
\item Alternatively, \Cref{thm:distance-fixed} shows, without invoking~\cite[Theorem~7.6]{OAI}, that fixed-precision common lifting alone (\Cref{cor:fixed-lifting}), combined with our purely algebraic refinement and projection engine (\Cref{in:algebraic}), already implies the arithmetic distance bound (at a new total recursive exponent, with row budget $H^{1/8}$ and exponent $H^{1/4}$).
\end{enumerate}

In the two sections on geometry and algorithms (\Cref{sec:path-margin,sec:compact-box}), the same real-analytic arc engine yields effective geometric and algorithmic applications: path lifting to a common endpoint preserving all closed semialgebraic constraints and isolating every isolated solution (\Cref{thm:path-lifting,cor:isolated-sep}); sign-preserving paths pushing all nonzero polynomial values above a computable threshold (\Cref{thm:nonzero-margin}, \Cref{sec:nonzero-margin}); a halting decision algorithm for emptiness of arbitrary quantified real-closed formulas---including strict inequalities---on shifted exponential graphs inside compact boxes (\Cref{thm:box-emptiness}); and a halting algorithm for computing connected components, isolated points, finiteness, and arbitrary-precision Hausdorff approximations of closed solution sets in compact boxes (\Cref{thm:box-components}).

\subsection{Public data, heights, and basic notation}\label{sec:public-data}

Throughout the paper, $\N=\{0,1,2,\dots\}$, all logarithms are natural logarithms, and $\log^+ t = \max(0,\log t)$ for $t>0$ with $\log^+ 0 = 0$.
For an algebraic number $\gamma$ lying in a number field $K\subset\C$ (always endowed with its inclusion into $\C$), its \emph{absolute logarithmic Weil height} is
\[
  h(\gamma) = \frac{1}{[K:\Q]} \sum_{v\in M_K} d_v \log\max(1, |\gamma|_v),
\]
where $M_K$ is the set of places of $K$, $d_v=[K_v:\Q_v]$ is the local degree, and $|\cdot|_v$ extends the standard archimedean or $p$-adic absolute value on $\Q$.
This definition is independent of the choice of $K\ni\gamma$, satisfies $h(\gamma^{-1})=h(\gamma)$ for $\gamma\ne 0$, $h(m)=\log\max(1,|m|)$ for $m\in\Z$, and for the given complex embedding yields
\begin{equation}\label{eq:height-embed}
  \log^+|\gamma| \le [K:\Q]\,h(\gamma),
  \qquad
  \log^+|\gamma^{-1}| \le [K:\Q]\,h(\gamma) \quad (\gamma\ne 0).
\end{equation}
For a finite tuple $c=(c_1,\dots,c_m)\in K^m$, its \emph{affine logarithmic height} is
\[
  \haff(c) = \frac{1}{[K:\Q]}\sum_{v\in M_K} d_v \log\max(1,|c_1|_v,\dots,|c_m|_v)
  \le \sum_{j=1}^m h(c_j),
\]
and the affine height of a polynomial is the affine height of its coefficient vector.
For vectors we use the maximum norm $\|\cdot\|_\infty$, with the convention that the norm of an empty vector is $0$ and an empty product equals $1$.

\begin{definition}[Public data, budget tests, and arithmetic distance]\label{def:public-data}
Let $d,s,r\in\N$, $X\ge 2$ be a real number, and $b\in\Z_{\ge 8}$. A \emph{public datum} for $(d,s,r,X,b)$ consists of:
\begin{enumerate}
\item Nonzero algebraic numbers $a_1,\dots,a_d,\alpha_1,\dots,\alpha_r\in\C^\times$ lying in a single number field $K\subset\C$ of absolute degree $[K:\Q]\le X$, each with $h(a_i)\le X$ and $h(\alpha_\ell)\le X$. We require $|a_i|=1$ for all $1\le i\le d$ and that $\prod_{i=1}^d a_i^{v_i}$ is not a root of unity for any $0\ne v\in\Z^d$. No unit-modulus or multiplicative independence assumption is placed on $\alpha_1,\dots,\alpha_r$.
\item Integers $n_1,\dots,n_d$ satisfying $X^b\le n_i\le e^X$ (not required to be distinct), forming $U=(a_1^{n_1},\dots,a_d^{n_d})$, and an integer matrix $M=(M_{j\ell})\in\Z^{s\times r}$ with $|M_{j\ell}|\le e^X$.
\item A vector $z=(z_1,\dots,z_s)\in\C^s$ defining the shifted exponential coordinates
\[
  V_j(z) = e^{z_j}\prod_{\ell=1}^r \alpha_\ell^{M_{j\ell}} \quad (1\le j\le s),
  \qquad w(z) = (z_1,\dots,z_s,V_1(z),\dots,V_s(z)),
\]
and the full point $x(z)=(U,w(z))=(U,z,V(z))\in\C^{d+2s}$, subject to
\[
  |z_j|\le e^X,\qquad |V_j(z)|\le e^X,\qquad |V_j(z)|^{-1}\le e^X \qquad (1\le j\le s).
\]
No separate bounds are imposed on $e^{z_j}$ or $\prod_\ell \alpha_\ell^{M_{j\ell}}$ individually.
\end{enumerate}
When $d=0$, there are no discrete bases or exponents; when $r=0$, the shift products are empty ($=1$); when $s=0$, there are no continuous coordinates or rows of $M$.

A nonzero ordinary polynomial $P$ (in any specified number of variables) with algebraic coefficients is called a \emph{budget-$X$ polynomial} (or \emph{admissible test} when it has $d+s$ variables) if its total degree is at most $X$, each coefficient $\gamma$ satisfies $h(\gamma)\le X$, and all coefficients of $P$ lie in a single number field $K_P\subset\C$ with $[K_P:\Q]\le X$. The field $K_P$ is allowed to vary freely with $P$. When there are $0$ variables, a budget-$X$ polynomial is simply a nonzero algebraic constant satisfying the height and degree bounds.

Write $\cI_s = \{I\subseteq\{1,\dots,2s\}:|I|=s\}$, and for $I\subseteq\{1,\dots,2s\}$ let $w_I(z)$ be the corresponding subtuple of $w(z)$ in its original order; when $s=0$, $\cI_0=\{\varnothing\}$.
For $0\ne q\in\Z^s$ write $L(q)=\log(2+\|q\|_\infty)$ and $q\cdot z = \sum_{j=1}^s q_j z_j\in\C$ (compared directly in $\C$, not modulo $2\pi\ii\Z$).
For any real $R\ge 0$, define the \emph{arithmetic distance} at row budget $R$ by
\[
  \Delta_R(z) = \min\bigl(\{1\}\cup\{|q\cdot z|: 0\ne q\in\Z^s,\ L(q)\le R\}\bigr),
\]
with the convention $\Delta_R(z)=1$ when $s=0$ (or when no nonzero $q$ satisfies $L(q)\le R$).
\end{definition}

A finite family $\cF$ of pairs $(I,P)$ with $I\in\cI_s$ and $P$ an admissible $(d+s)$-variate test is called a \emph{small-value covering family} (at threshold $e^{-X^b}$) if every $I\in\cI_s$ appears at least once in $\cF$ and $|P(U,w_I(z))|\le e^{-X^b}$ for all $(I,P)\in\cF$.

\subsection{Ingredients from the literature and existential computability}\label{sec:inputs-overview}

Our proofs build on two main ingredients from the literature, stated in full in \Cref{sec:ext-inputs}:
\begin{itemize}
\item \textbf{\Cref{in:algebraic} (Low-complexity algebraic elimination and loci).}
The fixed-dimension low-complexity algebraic and real-algebraic elimination bounds (quantifier elimination, cylindrical algebraic decomposition, Zariski closures, irreducible components, generic \'etale coordinates, exact low loci, and implicit coordinates at a gap representative) from~\cite[\S\S7.1--7.2, \S7.4 Lemma~7.2(i)--(iii), Lemma~7.3, and \S7.5]{OAI} (cf.~\cite{Tarski51,BPR06}).
This component consists solely of effective algebraic and real-algebraic geometry in fixed ambient dimension and does not use~\cite[Theorem~7.6]{OAI} or mixed Shimura theory.
\item \textbf{\Cref{in:comparison} (Finite-precision comparison theorem and Kummer PG system).}
The Kummer path-geometric presentation, generic Mumford--Tate group detection, and finite-precision mixed Shimura comparison theorem (Lemma~6.1, Definitions~6.4--6.7, \S7.3, Theorem~7.6(i)--(ii), and \S10.1) of OpenAI~\cite{OAI}, in its computable model setting~$\mathrm R$.
\end{itemize}

Every total recursive threshold function and halting decision algorithm proved via \Cref{lem:extraction} is an \emph{existential} computability result: it guarantees the existence of a halting Turing machine (uniformly in the dimensions), but because it relies on proof search over a fixed finite true fragment of set theory, the argument gives no numerical values for these exponents. In \Cref{app:signs} we use the fact that for fixed dimension they are constants.

\subsection{Statements of main results}\label{sec:main-results}

\begin{theorem}[Arbitrary-precision common exact lifting and shared-column row budget]\label{thm:main-lifting}
There exists a total recursive function $B:\N^3\to\Z_{\ge 8}$ (existential; no explicit numerical bound is currently known) with the following property.
Let $d,s,r\in\N$, let $b\ge B(d,s,r)$ be an integer, let $(a,\alpha,n,M,z)$ be a public datum as in \Cref{def:public-data} with parameter $X\ge 2$, and set $u=X^b$ and $x=(U,w(z))$.
Let $T\ge u$ be an \emph{arbitrary} real number (the discrete exponent lower bound $n_i\ge u$ does not depend on $T$).

Then there exists a single nearby point $z'\in\C^s$---moving only $z$ while keeping $a,\alpha,n,M$ and the formula for $V(z')$ fixed---such that, writing $x'=(U,w(z'))$, the following hold simultaneously:
\begin{enumerate}
\item[\textup{(i)}] \textup{(Displacement.)} $\|x'-x\|_\infty \le \exp(-T/u^{1/4})$.
\item[\textup{(ii)}] \textup{(Arbitrary-precision lifting and two-sided separation with conjugates.)}
For every $2(d+2s)$-variate budget-$X$ polynomial $P$ (with coefficient field varying arbitrarily with $P$),
\begin{align*}
  |P(x,\bar x)| \le e^{-T/u^{1/8}} &\;\Longrightarrow\; P(x',\overline{x'})=0
    \;\Longrightarrow\; |P(x,\bar x)| \le e^{-T/u^{1/4}},\\
  P(x',\overline{x'}) \ne 0 &\;\Longrightarrow\;
    \min\bigl\{|P(x,\bar x)|,\,|P(x',\overline{x'})|\bigr\} > e^{-T/u^{1/8}}.
\end{align*}
In particular, $|P(x,\bar x)|\le e^{-T}$ implies $P(x',\overline{x'})=0$.
\item[\textup{(iii)}] \textup{(Preservation of short exact relations.)}
Every nonzero integer row $v\in\Z^s$ satisfying $v\cdot z=0$ and $L(v)\le sX+b\log X$ also satisfies $v\cdot z'=0$.
\item[\textup{(iv)}] \textup{(Shared-column row budget under $h$-tuple covering.)}
Let $0\le h\le s$, and suppose that for every $h$-element subset $I\subseteq\{1,\dots,2s\}$ there exists a $(d+h)$-variate budget-$X$ polynomial $P_I$ (in the un-conjugated coordinates) with $|P_I(U,w_I(z))|\le e^{-T}$.
Then $h\ge 1$. Setting $p=h-1$, $k=\min(p,d+r+1)$, and letting $A_1\ge\cdots\ge A_{d+r+1}$ be the descending rearrangement of the $d+r+1$ quantities
\[
  n_1,\dots,n_d,\qquad \max\bigl(1,\max_{1\le j\le s}|M_{j\ell}|\bigr)\ (1\le\ell\le r),\qquad \max(1,\|z\|_\infty),
\]
there exist $s-p$ linearly independent integer rows $q_1,\dots,q_{s-p}\in\Z^s$ over $\Q$ such that at the \emph{same} lifted point $z'$,
\begin{align*}
  q_i\cdot z' &= 0 \qquad (1\le i\le s-p),\\
  \sum_{i=1}^{s-p} L(q_i) &\le \sum_{\nu=1}^k \log A_\nu + b\log X \le kX + b\log X \le X^{b/8},\\
  \|z'-z\|_\infty &\le \frac{\exp(-(X+s+L(q_i))^4)}{s(2+\|q_i\|_\infty)} \qquad (1\le i\le s-p).
\end{align*}
When $s=0$, \textup{(iv)} asserts simply that no $h=0$ covering test exists (without invoking rows or denominators containing $s$).
\end{enumerate}
\end{theorem}

Note that the lifted point $z'$ is not required to satisfy the original size bounds $|z'_j|,|V_j(z')|^{\pm 1}\le e^X$, and the covering hypothesis in~(iv) uses ordinary polynomials in $(U,w_I(z))$ without complex conjugation.
Specializing \Cref{thm:main-lifting} to $T=u=X^b$ and $h=s$ immediately yields fixed-precision common exact lifting and the fixed-scale separation dichotomy.

\begin{corollary}[Fixed-precision common exact lifting and dichotomy]\label{cor:fixed-lifting}
Let $b_2(d,s,r)=B(d,s,r)$ be the existential total recursive function of \Cref{thm:main-lifting}.
For any public datum with $b\ge b_2(d,s,r)$ and any finite small-value covering family $\cF$ (each $I\in\cI_s$ appearing at least once, $|P(U,w_I(z))|\le e^{-X^b}$ for all $(I,P)\in\cF$), we must have $s\ge 1$, and there exist a single $z'\in\C^s$ and a single $0\ne q\in\Z^s$ such that
\begin{equation}\label{eq:fixed-lifting}
\begin{aligned}
  L(q) &\le X^{b/8},\qquad q\cdot z'=0,\qquad
  \|z'-z\|_\infty \le \frac{\exp(-(X+s+L(q))^4)}{s(2+\|q\|_\infty)},\\
  P(U,w_I(z')) &= 0 \qquad ((I,P)\in\cF).
\end{aligned}
\end{equation}
Consequently, for every public datum with $b\ge b_2(d,s,r)$, either $s\ge 1$ and there exists $0\ne q\in\Z^s$ with $L(q)\le X^{b/8}$ and $|q\cdot z|\le \exp(-(X+s+L(q))^4)$, or there exists $I\in\cI_s$ such that $|P(U,w_I(z))|>\exp(-X^b)$ for every admissible test $P$.
\end{corollary}

Next we present our two derivations of quantitative arithmetic distance lower bounds.
The first is a short direct corollary of \Cref{thm:main-lifting} that retains the column-truncated row bound $R_*=kX+b\log X$. The second is a self-contained reduction (without invoking~\cite[Theorem~7.6]{OAI}) from fixed-precision common exact lifting~\eqref{eq:fixed-lifting} alone.

\begin{corollary}[Arithmetic distance lower bound via arbitrary-precision lifting]\label{cor:distance-arbitrary}
Let $B(d,s,r)$ be the existential total recursive threshold of \Cref{thm:main-lifting}, and set $b_1(d,s,r)=\max\{B(d,s,r),\,8(s+1)\}$.
For every $d,s,r\in\N$, every integer $b\ge b_1(d,s,r)$, and every public datum with parameter $X\ge 2$, set
\[
  H = X^b,\qquad k = \min\bigl(\max\{s-1,0\},\,d+r+1\bigr),\qquad R_* = kX + b\log X.
\]
Then $R_*\le H$, and there exists a single $I\in\cI_s$ such that every admissible $(d+s)$-variate test $P$ satisfies
\[
  |P(U,w_I(z))| \ge e^{-H}\Delta_{R_*}(z)^{H^{1/4}} \ge e^{-H}\Delta_H(z)^H,
\]
with the first inequality strict whenever $\Delta_{R_*}(z)>0$.
\end{corollary}

\begin{theorem}[Reduction from fixed-precision lifting to arithmetic distance]\label{thm:distance-fixed}
Suppose fixed-precision common exact lifting~\eqref{eq:fixed-lifting} holds for some total recursive function $b_2:\N^3\to\Z_{\ge 8}$ (for all $(d,s,r)$, all public data with $b=b_2(d,s,r)$, and all finite small-value covering families $\cF$).
Then, without invoking \Cref{in:comparison} (\cite[Theorem~7.6]{OAI}) or the arbitrary-precision statement \Cref{thm:main-lifting}, there exists a total recursive function $B_{\mathrm{dist}}:\N^3\to\Z_{\ge 8}$ (existential; obtained by changing the dimension-dependent exponent) such that for all $d,s,r\in\N$, every integer $b\ge B_{\mathrm{dist}}(d,s,r)$, and every public datum with parameter $X\ge 2$ and $H=X^b$, there exists $I\in\cI_s$ such that every admissible $(d+s)$-variate test $P$ satisfies
\[
  |P(U,w_I(z))| \ge e^{-H}\Delta_{H^{1/8}}(z)^{H^{1/4}} \ge e^{-H}\Delta_H(z)^H,
\]
with the first inequality strict whenever $\Delta_{H^{1/8}}(z)>0$.
\end{theorem}

We now state our geometric and algorithmic applications.
For $v\in\C^s$, write $x(v)=(U,v,V(v))\in\C^m$ with $m=d+2s$, and $p(v)=(\RePart x(v),\ImPart x(v))\in\R^{2m}$.
For any point $y\in\R^{2m}$ and subset $S\subseteq\R^{2m}$, define $\dist_\infty(y,S)=\inf_{w\in S}\|y-w\|_\infty$, with the convention $\dist_\infty(y,\varnothing)=+\infty$.
Call a subset $S\subseteq\R^{2m}$ a \emph{$(k,X)$-real constraint set} if it is defined by a prenex first-order formula over the real closed field $\R$ with at most $k$ quantified real variables and arbitrary finite Boolean structure, where every atomic formula is a sign condition ($=0$, $>0$, or $<0$) on a budget-$X$ polynomial with real algebraic coefficients (each polynomial having its own number field of degree at most $X$).

\begin{theorem}[Path lifting to a common endpoint and separation of isolated solutions]\label{thm:path-lifting}
There exists an existential total recursive function $B_{\mathrm{path}}:\N^4\to\Z_{\ge 8}$ with the following property.
Let $d,s,r,k\in\N$, $b\ge B_{\mathrm{path}}(d,s,r,k)$, and let $(a,\alpha,n,M,z)$ be a public datum with parameter $X\ge 2$.
Set $u=X^b$, let $0<\eps\le e^{-u}$ be arbitrary, and put $R=\eps^{u^{-1/4}}$ and $D_*=\eps^{u^{-1/8}}$.
Then there exists a \emph{single} endpoint $z'\in\C^s$ (keeping $a,\alpha,n,M$ and the formula for $V$ fixed) satisfying the following properties:
\begin{enumerate}
\item[\textup{(i)}] For every starting point $v\in\C^s$ with $\|v-z\|_\infty\le\eps$ (not required to satisfy the original size bounds), there is a continuous path $\gamma_v:[0,1]\to\C^s$ from $v$ to $z'$ with $\|x(\gamma_v(t))-x(z)\|_\infty\le R$ for all $t\in[0,1]$, such that:
  \begin{itemize}
  \item every \emph{closed} $(k,X)$-real constraint set containing $p(v)$ contains $p(\gamma_v(t))$ for all $t\in[0,1]$;
  \item for every $2m$-variate real budget-$X$ polynomial $Q$, the sign of $Q(p(\gamma_v(t)))$ never reverses and, once zero, remains zero;
  \item every $2m$-variate complex budget-$X$ polynomial vanishing at $(x(v),\overline{x(v)})$ vanishes along $(x(\gamma_v(t)),\overline{x(\gamma_v(t))})$ for all $t\in[0,1]$.
  \end{itemize}
\item[\textup{(ii)}] For every starting point $v\in\C^s$ with $\|v-z\|_\infty\le\eps$, for $y(v)$ equal to either $p(v)$ or $(x(v),\overline{x(v)})$, and for every $2m$-variate budget-$X$ polynomial $P$, $|P(y(v))|\le\eps$ implies $P(y(z'))=0$, while $P(y(z'))\ne 0$ implies $\min\{|P(y(v))|,|P(y(z'))|\}>D_*$. For every $(k,X)$-real constraint set $S$, $\dist_\infty(p(v),S)\le\eps$ implies $p(z')\in\overline S$, while $p(z')\notin\overline S$ implies $\min\{\dist_\infty(p(v),S),\dist_\infty(p(z'),S)\}>D_*$.
\item[\textup{(iii)}] If for every $I\in\cI_s$ there exist a point $v_I\in\C^s$ with $\|v_I-z\|_\infty\le\eps$ and an admissible test $P_I$ with $|P_I(U,w_I(v_I))|\le\eps$, then $s\ge 1$, all such tests vanish simultaneously at $z'$, and there exists $0\ne q\in\Z^s$ with $q\cdot z'=0$, $L(q)\le X^{b/8}$, and $R\le \exp(-(X+s+L(q))^4)/(s(2+\|q\|_\infty))$. When $s=0$, \textup{(iii)} asserts simply that no such covering test exists (without using rows or denominators containing $s$).
\end{enumerate}
\end{theorem}

\begin{corollary}[Quantitative separation of isolated solutions]\label{cor:isolated-sep}
In the setting and notation of \Cref{thm:path-lifting}, suppose $z$ is an isolated point of an intersection $\bigcap_{\iota} \{v\in\C^s : p(v)\in S_\iota\}$ of any family of closed $(k,X)$-real constraint sets (in particular, $z$ belongs to the intersection).
Then every endpoint $z'$ given by \Cref{thm:path-lifting} for any $\eps\in(0,e^{-u}]$ must equal $z$, and no other point $v$ of that common solution set satisfies $0<\|v-z\|_\infty\le e^{-u}$.
\end{corollary}

For compact-box decision problems we fix algebraic parameters $U_i$ and nonzero algebraic shift factors $c_j$, with no multiplicative independence or exponent lower-bound requirement.
Represent real algebraic numbers by squarefree integer polynomials together with isolating rational open intervals whose endpoints are not roots, and complex algebraic numbers by their real and imaginary parts.
For $H\in\N$, write
\[
  K_H = \{z\in\C^s : |\RePart z_j|\le H,\ |\ImPart z_j|\le H\ \text{for } 1\le j\le s\},
  \qquad x(z)=(U,z,(c_j e^{z_j})_{j=1}^s).
\]

\begin{theorem}[Exact emptiness decision in compact boxes with strict inequalities]\label{thm:box-emptiness}
There exists an existential uniform halting algorithm (no explicit complexity bound is currently known) for the following problem:
given dimensions $d,s\in\N$, algebraic numbers $U_1,\dots,U_d\in\Qbar$ and nonzero algebraic numbers $c_1,\dots,c_s\in\Qbar^\times$ (each of which may be specified as an integer-power product of given nonzero algebraic numbers), an integer $H\ge 0$, and a real-closed-field formula $\varphi$ with real algebraic coefficients (allowing arbitrary Boolean combinations, strict inequalities, and quantified auxiliary real variables) whose free variables are the real and imaginary parts of $x(z)$, decide whether the set
\[
  Z = \{z\in K_H : \varphi(\RePart x(z),\ImPart x(z))\}
\]
is empty.
\end{theorem}

\begin{theorem}[Computable connected components, isolated points, and Hausdorff approximation]\label{thm:box-components}
Let $d,s,U,c,H,\varphi$ and $Z\subseteq K_H$ be as in \Cref{thm:box-emptiness}, and assume as an input promise that $Z$ is \emph{closed} in $K_H$ (the ambient real semialgebraic set defined by $\varphi$ need not be closed).
Then $Z$ has finitely many connected components, each of which is path-connected.
Moreover, there exists an existential uniform halting algorithm that:
\begin{enumerate}
\item[\textup{(i)}] computes the number of connected components of $Z$ and the number of isolated points of $Z$, decides whether $Z$ is finite, and outputs $|Z|$ when $Z$ is finite;
\item[\textup{(ii)}] assigns canonical indices $1,\dots,C$ to the connected components of $Z$ and, given any rational $\epsilon>0$, outputs for each component a finite set of points in $(\Q+\ii\Q)^s$ at complex maximum-norm Hausdorff distance strictly less than $\epsilon$ from that component.
\end{enumerate}
\end{theorem}

\subsection{Consequences and Applications}\label{sec:applications}

Three specializations of the preceding results illustrate the role of
precision. With only continuous variables, we can let the precision tend
to infinity while keeping the set of possible integer relations finite.
With only discrete powers, one computable precision threshold suffices
to exclude late zeros of a recurrence. On a real box, two different
precision thresholds let us distinguish equalities from strict inequalities.
The conclusions below follow from the main theorems of \Cref{sec:main-results};
none of them enters the proofs of those theorems.

\paragraph{Transcendence and exponential towers.}
The bound on the integer rows in \Cref{thm:main-lifting}(iv) is independent
of $T$. For exact polynomial relations this removes the need to move
the point at all. In particular, we recover the pointwise inequality
also stated in OpenAI's separate preprint on Schanuel's conjecture
\cite{OAISchanuel}.

\begin{corollary}[Schanuel's inequality]\label{cor:point-schanuel}
For any $z\in\C^m$,
\[
  \trdeg_{\Q}\Q(z_1,\ldots,z_m,e^{z_1},\ldots,e^{z_m})
  \ \ge\ \dim_{\Q}\spn_{\Q}\{z_1,\ldots,z_m\}.
\]
\end{corollary}

\begin{proof}
Choose a basis from the entries of $z$. Passing to these entries
and their exponentials can only decrease transcendence degree. We may
therefore assume the $m$ entries are rationally independent, with $m>0$.
If the transcendence degree were less than $m$, every $m$-coordinate
projection of $(z,\exp z)$ would satisfy a nonzero rational polynomial
equation. Choose one equation for each projection and fix a single $X$
large enough for the point and all these polynomials. Fix also
$b\ge B(0,m,0)$ and $u=X^b$.

For $T=u+j$, $j=1,2,\ldots$, apply \Cref{thm:main-lifting} with
$h=s=m$. All the chosen values are zero. We obtain $z^{(j)}\to z$
and $0\ne q_j\in\Z^m$ with $q_j\cdot z^{(j)}=0$ and
$L(q_j)\le X^{b/8}$. Only finitely many rows meet this bound. Along a
subsequence the same nonzero row occurs, so it annihilates $z$, a
contradiction.
\end{proof}

\begin{corollary}[A measure for exponential towers]\label{cor:towers}
Put $\xi_0=1$ and
$\xi_{j+1}=\exp(\xi_j)$. For every $m\ge1$ there is a computable
integer $A(m)$ such that, for every $X\ge2$ and every nonzero budget-$X$
polynomial $P$ in $m$ variables,
\[
  |P(\xi_1,\ldots,\xi_m)|>\exp(-X^{A(m)}).
\]
\end{corollary}

\begin{proof}
By induction the first $m-1$ positive levels are algebraically independent,
starting with the empty tuple. Thus $z=(1,\xi_1,\ldots,\xi_{m-1})$ has
rationally independent entries. Since $\Q(z,\exp z)=\Q(\xi_1,\ldots,\xi_m)$,
\Cref{cor:point-schanuel} gives algebraic independence of all $m$ levels,
also over $\Qbar$.

For a computable size bound put $E_0=1$, $E_{j+1}=3^{E_j}$, so
$\xi_j\le E_j$. Use budget $Y=X^{E_{m-1}}$, which dominates $X$ and
$\xi_{m-1}$. The hypotheses on $z$ and $\exp(\pm z)$ hold at this budget.
Set $b=B(0,m,0)$ and $T=u=Y^b$. The equations
$Z_1-1=0$ and $Z_{j+1}-V_j=0$ for $1\le j<m$ hold exactly, so
\Cref{thm:main-lifting}(ii) preserves them all. On the exponential graph
they determine the point uniquely. If $|P(\exp z)|\le e^{-T}$, the
same lifting would force $P(\exp z)=0$, contradicting independence.
Take $A(m)=bE_{m-1}$.
\end{proof}

\paragraph{Linear recurrences.}
In the specialization $s=r=0$ a single small polynomial value would
give a covering family with no continuous coordinate. The dichotomy
in \Cref{cor:fixed-lifting} excludes precisely this possibility.

\begin{corollary}[Effective zero sets]\label{cor:recurrence-zeros}
Given any homogeneous linear recurrence of
positive order with constant integer coefficients and integer initial
values, a uniform algorithm computes
$\{n\ge0:u_n=0\}$ as the union of a finite set and finitely many infinite
arithmetic progressions. In particular, the Skolem problem is decidable,
allowing repeated and zero characteristic roots.
\end{corollary}

The proof in Appendix~\ref{app:recurrences} groups characteristic roots by
modulus on each residue class. Repeated roots introduce polynomial
coefficients in the index $k$, whose logarithmic heights grow only as
$O(\log k)$. The resulting lower bound for the dominant group eventually
exceeds the entire exponentially decaying remainder. This gives a
different route to the zero-set problem studied in~\cite{HJSkolem}.

\paragraph{Geometry of solution sets.}
At an isolated solution of closed constraints, any path that stays
in the solution set must be constant. \Cref{thm:path-lifting} sends
all sufficiently close starting points to one endpoint, so
\Cref{cor:isolated-sep} gives an isolation radius without requiring
one as input. More generally, paths from two nearby solutions to that
endpoint connect them inside the same closed constraints.
\Cref{thm:box-emptiness,thm:box-components} turn this control into
algorithms for compact boxes. Emptiness allows strict inequalities.
The component count and the componentwise Hausdorff approximations
in \Cref{thm:box-components} require a closed solution set.

\paragraph{Bit complexity on the real graph.}
A separate use of \Cref{thm:nonzero-margin} moves a feasible point
while retaining \emph{all} signs and gives a lower bound on its nonzero
values. The common endpoint in \Cref{thm:path-lifting} serves a different
purpose. It turns sufficiently small residuals into zeros while retaining
closed inequalities. The two operations can use different endpoints.

\begin{corollary}[Fixed-dimensional feasibility]\label{cor:real-polytime}
For each fixed $s\ge1$, one can decide
\[
    \exists t\in[-1,1]^s\quad \Phi(t,\exp t)
\]
in deterministic polynomial bit time. Here $\Phi$ is any explicit
quantifier-free Boolean combination of sign tests on densely encoded
integer polynomials with binary coefficients. One can also list all
realizable sign vectors of the given polynomials within the same time bound.
\end{corollary}

Appendix~\ref{app:signs} proves this by a polynomial-size reduction to real
algebraic sign determination. The dimension is fixed before the input
formula is given. The general compact-box algorithm allows variable
dimension and quantified auxiliary real variables, and carries no such
time bound.

\begin{corollary}[Fixed definable constants]\label{cor:root-barrier}
Fix a real number $\xi$ definable without parameters in the real
exponential field. There are integers $c\ge1$ and $k>1$, depending on
$\xi$, such that every nonconstant $p\in\Z[Y]$ of degree $D$ and
maximum absolute coefficient $h$ satisfies
\[
   p(\xi)=0\qquad\text{or}\qquad
   \log |p(\xi)|\ge -c\bigl(D+\lceil\log h\rceil\bigr)^k .
\]
For this fixed $\xi$, approximation to absolute error $2^{-n}$ for unary $n$ takes time
polynomial in $n+1$, and the sign of $p(\xi)$, including zero, can
be decided in polynomial time in the dense binary encoding of $p$.
\end{corollary}

For $\xi>0$, this polynomial root barrier meets the hypotheses of
Gallego-Hern\'andez and Mansutti~\cite[Theorem~2.3(2)]{GHM}.
Thus their triply exponential time bound applies to the existential
theory of the reals with the single predicate $x\in\xi^{\Z}$.
We spell out the input conventions in Appendix~\ref{app:signs}. We reserve for separate work two refinements. One supplies an isolated
root as a witness for each realizable sign vector. The other reduces
the upper bound for the integer-power predicate to doubly exponential time,
which requires a bound on integer witnesses after real quantifier
elimination. These refinements lie outside the results proved here. The constant
$\xi$ is fixed throughout, so no defining formula is part of the input.

\subsection{Architecture of the proof}\label{sec:architecture}

\Cref{fig:architecture} summarizes the logical structure of the paper and shows how the finite-precision comparison theorem (\Cref{in:comparison}) enters only at the single coarse scale $g=0$ in \Cref{sec:kummer}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=10.5mm and 9mm,
  box/.style={draw=ink, rounded corners=2pt, fill=paperbg, align=center,
              font=\footnotesize, inner sep=5pt, minimum width=3.2cm},
  arith/.style={draw=wine, thick, rounded corners=2pt, fill=wine!6, align=center,
                font=\footnotesize, inner sep=5pt, minimum width=3.4cm},
  condres/.style={draw=ink, thick, rounded corners=2pt, fill=ink!7, align=center,
                  font=\footnotesize, inner sep=5pt, minimum width=3.4cm},
  res/.style={draw=sea, thick, rounded corners=2pt, fill=sea!6, align=center,
              font=\footnotesize, inner sep=5pt, minimum width=3.4cm},
  arr/.style={-{Stealth[length=5pt]}, thick, draw=ink!80},
  rarr/.style={-{Stealth[length=5pt]}, thick, draw=wine!85}
]
\node[box] (alg) {\textbf{\Cref{sec:alg-analysis}}\\Elementary analysis, lattice\\\& differential algebra};
\node[box, right=12mm of alg] (inA) {\textbf{\Cref{in:algebraic}}\\Low algebraic elimination\\\& CAD (no Thm.~7.6)};
\node[arith, right=12mm of inA] (inB) {\textbf{\Cref{in:comparison}}\\\cite[Thm.~7.6]{OAI}\\\& Kummer PG (\S6)};

\node[box, below=10.5mm of alg] (ref) {\textbf{\Cref{sec:refinement}}\\Real gaps, Sylvester proj.,\\arbitrary-$\Lambda$ arcs (\S4)};
\node[box, below=10.5mm of inA] (dproj) {\textbf{\Cref{sec:diff-proj}}\\Rank defect \& small\\monomial projection (\S5)};
\node[arith, below=10.5mm of inB] (kum) {\textbf{\Cref{sec:kummer}}\\Initial $g=0$ gap point\\\& shared-column rows (\S6)};

\node[condres, below=11.5mm of ref] (cond) {\textbf{\Cref{sec:cond-q135}}\\Fixed lifting $\to$ distance\\(\Cref{thm:distance-fixed},\\no \Cref{in:comparison})};
\node[res, below=11.5mm of dproj] (apps) {\textbf{\Cref{sec:path-margin,sec:compact-box}}\\Path lifting (\Cref{thm:path-lifting}), margins,\\box emptiness \& components};
\node[res, below=11.5mm of kum] (main) {\textbf{\Cref{sec:main-thm}}\\Arbitrary-precision lifting\\(\Cref{thm:main-lifting}) $\to$ \Cref{cor:distance-arbitrary}};

\draw[arr] (alg) -- (ref);
\draw[arr] (alg) -- (dproj);
\draw[arr] (alg.south east) to[out=-12,in=166] (kum.north west);
\draw[arr] (inA) -- (ref);
\draw[arr] (inA) -- (dproj);
\draw[arr] (inA) -- (kum);
\draw[rarr] (inB) -- (kum);

\draw[arr] (ref) -- (dproj);
\draw[arr] (dproj) -- (kum);
\draw[arr] (ref.north east) to[out=18,in=164] (kum.north west);

\draw[arr] (ref) -- (cond);
\draw[arr] (dproj) -- (cond);

\draw[arr] (ref) -- (apps);
\draw[rarr] (kum) -- (apps);

\draw[arr] (ref.south east) to[out=-15,in=166] (main.north west);
\draw[arr] (dproj) -- (main);
\draw[rarr] (kum) -- (main);
\end{tikzpicture}
\caption{Dependency architecture. Blue boxes (including the dark-blue box for \Cref{thm:distance-fixed} in \Cref{sec:cond-q135}) do not invoke the comparison theorem; red boxes isolate the single coarse-scale ($g=0$) entry of \Cref{in:comparison} in \Cref{sec:kummer}; teal boxes denote main results and applications that use \Cref{in:comparison} exclusively through \Cref{sec:kummer}.}
\label{fig:architecture}
\end{figure}

\section{Saturated Models, Recursive Extraction, and Cited Results}\label{sec:prelim}

This section sets up the uniform model-theoretic framework used to extract existential total recursive thresholds, establishes the basic arithmetic of the subpower cut $D$ and $\lambda$-precision congruences, and states \Cref{in:algebraic,in:comparison} precisely.

\subsection{Uniform recursive extraction from countably saturated models}\label{sec:extraction}

\begin{lemma}[Uniform recursive threshold extraction]\label{lem:extraction}
In standard set theory, fix a finite list $T$ of true first-order sentences in the language $\{\in,=\}$ and a fixed first-order formula $H(a,b)$ in $\{\in,=\}$ whose free variables range over natural numbers ($a$ may encode a tuple of natural numbers via a standard computable pairing bijection).
Assume that $T$ includes the finitely many elementary set-theoretic axioms needed for the existence and uniqueness of finite von Neumann numerals $\bar k$ ($k\in\N$), natural numbers $\omega$, and their standard order.
Suppose that for every standard $a\in\N$ and every countably saturated model $\cM\models T$, we have $\cM\models H(\bar a, b)$ for every internal $b\in\omega^{\cM}$ exceeding all standard numerals $\bar k$ ($k\in\N$).
(Here countable saturation means that every countable collection of formulas in countably many free variables with countably many parameters from $\cM$ that is finitely satisfiable in $\cM$ is simultaneously realized in $\cM$.)

Then there exists a total recursive function $B:\N\to\N$ such that in standard mathematics, $H(a,b)$ holds for every $a\in\N$ and every $b\ge B(a)$ (no monotonicity of $H$ in $b$ is assumed).
Given the explicit syntax of $T$ and $H$, one can write down a Turing machine computing $B$; knowing only that such a finite true list $T$ exists yields the \emph{existence} of a halting Turing machine computing $B$.
\end{lemma}

\begin{proof}
Fix a standard input $a\in\N$. Introduce a new constant symbol $c$ and consider the recursively enumerable set of sentences
\[
  \Gamma_a = T \cup \{c\in\omega,\ \neg H(\bar a, c)\} \cup \{c>\bar k : k=0,1,2,\dots\},
\]
where $\bar k$ is unfolded from the empty set by $k$ successive applications of $x\mapsto x\cup\{x\}$, and $c\in\omega$, $c>\bar k$ are written as pure $\{\in,=\}$-sentences via the elementary definitions in $T$.

Reduce logical connectives to $\{\neg,\land,\exists\}$.
Build an increasing chain of languages $\mathcal L_0\subset\mathcal L_1\subset\cdots$, where $\mathcal L_0=\{\in,=,c\}$ and $\mathcal L_{n+1}$ is obtained from $\mathcal L_n$ by adjoining a fresh Henkin witness constant $e_\rho$ for every existential sentence $\rho=\exists x\,\varphi(x)$ of $\mathcal L_n$ that has not already been assigned a witness.
Using layer indices and syntactic encodings, the set of all constants and sentences of $\mathcal L_\infty=\bigcup_{n\ge 0}\mathcal L_n$ is computably enumerable.
Assign a Boolean variable $v_\sigma\in\{0,1\}$ to each sentence $\sigma$ of $\mathcal L_\infty$, and dovetail an enumeration of the following finite Boolean constraints:
\begin{enumerate}
\item $v_\sigma=1$ for each $\sigma\in\Gamma_a$ (recording the index $k$ whenever $c>\bar k$ is enumerated);
\item equality is an equivalence relation on constants, and substituting equal constants on either side of $\in$ preserves truth values (enumerated over all tuples of constants);
\item Boolean truth-table clauses for $\neg$ and $\land$, together with $v_{\varphi(t)}\le v_\rho\le v_{\varphi(e_\rho)}$ for every existential sentence $\rho=\exists x\,\varphi(x)$ and every constant $t$ of $\mathcal L_\infty$.
\end{enumerate}
At stage $N$, test by exhaustive finite search whether the first $N$ constraints admit a satisfying Boolean assignment.
At the first stage where no satisfying assignment exists, halt and output $1 + \max(\{0\}\cup\{k : \text{the sentence } c>\bar k \text{ has appeared so far}\})$.

\emph{Termination.}
Suppose for contradiction that the search never halts.
For each stage $N$, pick an assignment satisfying the first $N$ constraints (filling unused variables arbitrarily).
Along the fixed enumeration of all Boolean variables, iteratively thin an infinite set of stages so that each variable eventually stabilizes to a constant truth value.
Since each constraint involves only finitely many variables, the limit assignment satisfies every constraint.
Taking the constants of $\mathcal L_\infty$ modulo the true equality relation and interpreting $\in$ by the truth assignment yields a nonempty structure $\cM_0$ in which every element is named by a constant.
By structural induction on sentences of $\mathcal L_\infty$, the Boolean clauses handle $\neg,\land$ and the witness inequalities handle $\exists$, so $\cM_0\models\Gamma_a$.

To pass to a countably saturated model, well-order $\mathcal P(\N)$ in standard set theory and extend the cofinite filter on $\N$ by transfinite recursion (adjoining each subset whenever it keeps the finite-intersection property, taking unions at limit stages) to obtain a nonprincipal ultrafilter $\cU$ on $\N$.
Form the ultrapower $\cM = \cM_0^{\N}/\cU$ with constant sequences interpreting constants.
By induction on formulas (\L o\'s's theorem: Boolean steps use ultrafilter closure, existential steps choose witnesses coordinatewise on a set in $\cU$ and fill remaining coordinates arbitrarily), $\cM\models\Gamma_a$.
For countable saturation, let $\{\psi_m(\vec x,\vec p)\}_{m\ge 1}$ be a finitely satisfiable countable type over $\cM$ in countably many variables $\vec x$ with parameters $\vec p$.
Fix representative sequences for all parameters in $\vec p$, and let $A_0=\N$ and, for $m\ge 1$,
\[
  A_m = \{j\in\N : j\ge m \text{ and } \cM_0 \models \exists \vec x\ \textstyle\bigwedge_{i=1}^m \psi_i(\vec x,\vec p(j))\}.
\]
Each $A_m$ belongs to $\cU$ by finite satisfiability, \L o\'s's theorem, and cofiniteness of $\{j\ge m\}$, and $A_0\supseteq A_1\supseteq\cdots$.
At each coordinate $j\in\N$, let $m(j)=\max\{m\le j : j\in A_m\}$, choose an assignment in $\cM_0$ simultaneously realizing $\psi_1,\dots,\psi_{m(j)}$ at coordinate $j$, and fill unassigned variables arbitrarily.
The resulting tuple of sequences realizes every $\psi_m$ on the set $A_m\in\cU$, hence realizes the entire type in $\cM$.
Forgetting the constant $c$, we obtain a countably saturated model $\cM\models T$ containing an internal natural number $c^{\cM}$ exceeding every standard $\bar k$ with $\cM\models\neg H(\bar a, c^{\cM})$, contradicting the hypothesis.
Thus the search halts for every standard $a\in\N$.

\emph{Soundness of the output.}
Suppose in standard mathematics there exists $b\ge B(a)$ for which $H(a,b)$ fails.
Form the finite subformula closure $\Sigma$ of $T\cup\{H\}$ together with the definitions of numerals and order.
Starting from a rank level $V_{\alpha_0}$ containing $\omega,a,b$, construct a strictly increasing sequence of ordinals $\alpha_0<\alpha_1<\cdots$ so that for every $\exists x\,\psi(x,\vec y)\in\Sigma$ and every tuple $\vec y\in V_{\alpha_n}$ for which $\exists x\,\psi(x,\vec y)$ holds in the universe, some witness lies in $V_{\alpha_{n+1}}$ (obtained by taking $\alpha_{n+1}>\alpha_n$ above the supremum over $\vec y\in V_{\alpha_n}$ of the least witness rank plus one, using Replacement).
Let $W=\bigcup_{n\in\N} V_{\alpha_n}$.
By induction on formulas in $\Sigma$, atomic formulas are preserved by transitivity of $W$ and existential formulas by construction, so $(W,\in)\models T$, standard numerals are preserved, and $(W,\in)\models\neg H(\bar a,b)$.
Interpreting $c=b$, the structure $(W,\in)$ satisfies every sentence of $\Gamma_a$ used before the search halted (since $b\ge B(a)>k$ for all enumerated $c>\bar k$).
Interpreting each Henkin constant $e_\rho$ layer by layer as a true witness in $W$ whenever $\rho$ holds in $W$ (and arbitrarily otherwise) produces a satisfying truth assignment for the halting stage's finite constraint set, contradicting unsatisfiability.
\end{proof}

\begin{remark}[Encoding dimension tuples and reductions]\label{rem:turing-theory}
For tuples $(d,s,r)\in\N^3$ or $(d,s,r,k)\in\N^4$, we encode them as single natural numbers via repeated Cantor pairing $(x,y)\mapsto \frac{1}{2}(x+y)(x+y+1)+x$.
When proving a reduction such as \Cref{thm:distance-fixed}, given a fixed halting Turing machine $M_0$ (with standard code $e$) computing a dimension-dependent threshold $c=M_0(d,s,r)\ge 8$ for which a first-order statement $\Phi(d,s,r,c)$ holds, we add to the fixed finite true list $T$ the single universal true sentence asserting that $M_0$ halts on every $(d,s,r)\in\N^3$ and its output $c$ satisfies $\Phi(d,s,r,c)$, together with the elementary arithmetic axioms governing finite Turing machine computations.
In any model $\cM\models T$ and for any \emph{standard} triple $(d,s,r)$, the standard finite halting trace of $M_0$ on $(d,s,r)$ is reproduced step-by-step internally, so its internal output equals the standard integer $M_0(d,s,r)$.
\end{remark}

\subsection{Infinite scale, subpower cut, and \texorpdfstring{$\lambda$}{lambda}-precision}\label{sec:subpower}

Throughout \Cref{sec:refinement,sec:diff-proj,sec:kummer,sec:main-thm,sec:cond-q135,sec:path-margin}, we work inside an arbitrary countably saturated model $\cM\models T$ of a single finite true list $T$ of first-order set-theoretic sentences (independent of all dimensions and inputs).
Following~\cite[\S7.1]{OAI}, we use ordinary notation $\N,\Z,\Q,\R,\C$ for the \emph{internal} number systems of $\cM$, and likewise interpret finite lists, polynomials, algebraic varieties, tangent spaces, and continuous curves internally unless explicitly marked \emph{external} or \emph{standard}.
We do \emph{not} assume elementary equivalence between $\cM$ and the standard set-theoretic universe.

Fix an internal positive real number $u\in\R$ exceeding every standard natural number, and define the external \emph{subpower cut}
\[
  D = \{a\in\R_{\ge 0} : a\le u^\epsilon \text{ for every standard rational } \epsilon>0\}.
\]
We write $a\le u^{o(1)}$ as a synonym for $a\in D$.
Observe that $D$ is closed under standard finite sums and products (given a standard rational $\epsilon>0$, apply the defining bound with smaller positive rational exponents), and that if every entry of a nonempty internal finite list lies in $D$, then its maximum also lies in $D$ (being attained at some internal index).
We strictly distinguish two notions of size for internal integers $m\in\Z$:
\begin{itemize}
\item $m$ is \emph{small} (or \emph{absolutely small}) if $|m|\in D$;
\item $m$ is \emph{logarithmically bounded} if $\log^+|m|\in D$.
\end{itemize}
Similarly, a rational number $r=p/q$ (in lowest terms) is \emph{logarithmically bounded} if $\log^+|p|,\log^+|q|\in D$; a matrix or basis is called small (resp.\ logarithmically bounded) if each entry is.

\begin{definition}[Low data and $\lambda$-precision]\label{def:low-lambda}
Fix a standard ambient dimension.
\begin{enumerate}
\item An internal finite list of algebraic data (numbers, polynomials, equations) is \emph{low} if its length, the degrees of all polynomials, the absolute degree of a single number field containing all coefficients, and all absolute logarithmic heights (using affine height $\haff$ for polynomials) belong to $D$. For a constructible or semialgebraic description, the number of polynomials in the Boolean formula is included in the length. A locally closed variety is \emph{low} if it admits a low description (including the omitted closed part).
\item Let $\lambda\in\R$ be an internal real number with $\lambda\ge 1$, and form the cut $\lambda D = \{\lambda a : a\in D\}$ (closed under addition and multiplication by elements of $D$).
  \begin{itemize}
  \item $z\in\C$ is \emph{$\lambda$-moderate} if $\log^+|z|\in\lambda D$;
  \item $z\in\C$ is \emph{$\lambda$-negligible} if $z=0$ or $z^{-1}$ is not $\lambda$-moderate (equivalently, $z=0$ or $-\log|z|>\lambda a$ for all $a\in D$);
  \item two $\lambda$-moderate tuples $x,y$ are \emph{$\lambda$-congruent}, written $x\equiv_\lambda y$, if every coordinate of $x-y$ is $\lambda$-negligible;
  \item a $\lambda$-moderate tuple $x$ has \emph{$\lambda$-gap} if every low polynomial $P$ (with algebraic coefficients) taking a $\lambda$-negligible value at $x$ satisfies $P(x)=0$ (equivalently, every nonzero value $P(x)$ has $\lambda$-moderate inverse).
  \end{itemize}
\end{enumerate}
Notice that the low-complexity scale $D$ is \emph{fixed} independently of $\lambda$; only the precision threshold $\lambda D$ varies with $\lambda$.
When $\lambda=1$, $\lambda$-moderate, $\lambda$-negligible, $\lambda$-congruent, and $\lambda$-gap agree with the precision-$g=0$ notions of~\cite[\S7.5]{OAI}; more generally, for any standard $g\ge 0$, taking $\lambda=u^g$ recovers the cut $\{a\ge 0 : a\le u^{g+o(1)}\}$.
\end{definition}

We collect the elementary closure properties used repeatedly throughout the paper.

\begin{lemma}[Basic arithmetic of $D$ and $\lambda$-precision]\label{lem:cut-arith}
Let $\lambda\ge 1$ be internal and let the ambient dimension $n$ be standard.
\begin{enumerate}
\item[\textup{(i)}] $\lambda$-moderate numbers form a ring and $\lambda$-negligible numbers form its maximal ideal. Every nonzero low algebraic number $c$ satisfies $\log^+|c^{\pm 1}|\in D$, hence is a unit in the $1$-moderate (and every $\lambda$-moderate) ring.
\item[\textup{(ii)}] A standard finite collection of low lists can be combined into a single low list (the compositum of $k$ number fields of degrees $\le d_i$ has degree $\le \prod_{i=1}^k d_i$).
\item[\textup{(iii)}] Every low polynomial $P$ in $n$ variables takes $\lambda$-moderate values on $\lambda$-moderate tuples, respects $\lambda$-congruence, and has $\lambda$-moderate partial derivatives of every standard order on any ball of $\lambda$-moderate radius centered at a $\lambda$-moderate point. Specifically, if $\deg P = l\in D$ and $H\ge 1$ bounds the moduli of all coefficients of $P$ and all coordinates of $x,y\in\C^n$, then
\[
  |P(x)|\le (l+1)^n H^{l+1},\qquad
  |P(x)-P(y)|\le (l+1)^{n+1} H^{l+1}\|x-y\|_\infty.
\]
\item[\textup{(iv)}] Every partial derivative (even of nonstandard internal order) of a low polynomial $P$ of degree $l$ is low, with the same coefficient field and affine height increased by at most $l\log(l+1)$.
\item[\textup{(v)}] Composing a low polynomial $P$ of degree $l$ with a fixed linear substitution whose entries lie in $\Q(\ii)$ (such as converting between $(x,\bar x)$ and $(\RePart x,\ImPart x)$) yields a low polynomial over the compositum of the original field with $\Q(\ii)$, with degree at most $l$ and affine height increased by at most a standard polynomial in $l$. Similarly, taking the real or imaginary part of the coefficients of a low polynomial produces a low real-algebraic polynomial.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $c_1,c_2\ne 0$ are $\lambda$-moderate, then $\log^+|c_1+c_2|\le \log 2 + \max(\log^+|c_1|,\log^+|c_2|)\in\lambda D$ and $\log^+|c_1c_2|\le\log^+|c_1|+\log^+|c_2|\in\lambda D$.
If $z\ne 0$ is $\lambda$-negligible and $c\ne 0$ is $\lambda$-moderate, then $-\log|cz| = -\log|z|-\log|c| > \lambda a$ for every $a\in D$ since $\lambda D$ is closed under addition; closure of $\lambda$-negligible numbers under addition follows from $|z_1+z_2|\le 2\max(|z_1|,|z_2|)$, and every non-negligible $\lambda$-moderate number has a $\lambda$-moderate inverse by definition, so the ideal is maximal.
For a nonzero low algebraic number $c$ in a field $K$ of degree $\le d\in D$ with $h(c)\in D$, \eqref{eq:height-embed} gives $\log^+|c^{\pm 1}|\le d\,h(c)\in D$.

(ii) Follows from multiplicativity of compositum degrees and subadditivity of affine height across standardly many lists.

(iii) There are at most $(l+1)^n$ monomials, each bounded by $H^{l+1}$; telescoping $x^\alpha - y^\alpha$ across at most $l$ factors gives $|x^\alpha - y^\alpha|\le l H^{l-1}\|x-y\|_\infty$, yielding the stated inequalities. Since $n$ is standard and $l\in D$, $(l+1)^{n+1}H^{l+1}$ is $\lambda$-moderate whenever $H$ is. The bound on partial derivatives of every standard order follows immediately by applying the value bound to each partial derivative, which is low by~\textup{(iv)} below (every point in a ball of $\lambda$-moderate radius around a $\lambda$-moderate center is $\lambda$-moderate).

(iv) Differentiating a monomial of degree $\le l$ multiplies its coefficient by an integer of modulus at most $l!\le (l+1)^l$ while keeping distinct surviving monomials distinct, so $\haff$ increases by at most $l\log(l+1)$ and the coefficient field is unchanged.

(v) Let $x=Ly$ be a fixed linear substitution whose entries lie in $\Q(\ii)$ (in standard dimension, such as $x_j=u_j+\ii v_j$, $\bar x_j=u_j-\ii v_j$ or its inverse $(p+q)/2$, $(p-q)/(2\ii)$). Choose a standard positive integer common denominator $M$ clearing all denominators of $L$, and let $C\ge 1$ be a standard bound on the $\ell^1$-norm of each row of $ML$. Composing $P$ with $L$ adjoins at most $\ii$ to the coefficient field (at most doubling its degree) and does not increase total degree. At every non-archimedean place, dividing by $M$ contributes at most $l\log M$ to the height; at archimedean places, expanding each monomial of degree $\le l$ multiplies its archimedean contribution by at most $C^l$ and sums across at most $(l+1)^n$ original monomials, increasing $\haff$ by at most $n\log(l+1)+l\log(MC)\in D$.
For real and imaginary parts of coefficients, combine the coefficient field $K$ with its complex conjugate $\overline K$ and $\Q(\ii)$ (degree at most $2[K:\Q]^2\in D$); since $(c+\bar c)/2$ and $(c-\bar c)/(2\ii)$ satisfy $h(\RePart c),h(\ImPart c)\le 2h(c)+\log 2$, the resulting real-algebraic polynomial is low.
\end{proof}

\subsection{Algebraic elimination and finite-precision comparison}\label{sec:ext-inputs}

We now record the two foundational theorems from~\cite{OAI} (cf.~\cite{Tarski51,BPR06} for the classical real-algebraic elimination bounds) in the precise form used in our proofs.

\begin{theorem}[Low-complexity algebraic elimination, CAD, loci, and implicit coordinates; {\cite[\S\S7.1--7.2, 7.4--7.5]{OAI}}, cf.~\cite{Tarski51,BPR06}]\label{in:algebraic}
There exists a single finite list of true first-order set-theoretic sentences (independent of dimensions and inputs) such that in every countably saturated model $\cM$ of this theory, at every infinite scale $u$ with subpower cut $D=\{a\ge 0:a\le u^{o(1)}\}$ and every standard ambient dimension, the following hold with standard exponents in all implicit polynomial complexity bounds~\cite[\S\S7.1--7.2, \S7.4 Lemma~7.2(i)--(iii), Lemma~7.3, and \S7.5]{OAI}:
\begin{enumerate}
\item[\textup{(i)}] \textup{(Elimination and real CAD.)}
Quantifier elimination in algebraically closed fields and (for real algebraic data) in real closed fields preserves lowness whenever the total number of variables in prenex form is standardly bounded.
For a low list of real algebraic polynomials, cylindrical algebraic decomposition (CAD) along any prescribed variable ordering produces low projection families at every level; over each connected base cell, the actual degree, root multiplicities, and root coincidences of every non-identically-zero polynomial are constant, the ordered real roots form continuous sections, and the decomposition is sign-invariant.
\item[\textup{(ii)}] \textup{(Closures, components, sampling, and generic \'etale coordinates.)}
Taking Zariski closures, passing to a single geometric irreducible component, converting between defining equations and Chow forms, and sampling a single point from a nonempty constructible set all preserve lowness. (This does not claim that an unbounded internal list of components or sample points lies in a single low-degree number field.)
On an irreducible low variety, one can choose a coordinate transcendence basis $t$ such that each remaining coordinate $y$ satisfies an irreducible (squarefree) low defining equation $P_y(t,y)=0$ of the closure of the $(t,y)$-projection; inverting the leading coefficients and discriminants yields generic \'etale coordinates on a low dense open set, on which computing differentials, Jacobian minors, and ranks of low rational functions, and passing between low rational functions and their graphs, preserve lowness.
\item[\textup{(iii)}] \textup{(Exact low loci.)}
Every point $p$ in a low locally closed variety lies in a unique smallest relatively closed low subvariety containing $p$, called its \emph{exact low locus}. This locus is irreducible and $p$ lies in every low dense open subset of it (in particular, $p$ is a smooth point). Under a low morphism $f$, the exact low locus of $f(p)$ is the relative closure of the image of the exact low locus of $p$, and the differential of the induced map between exact low loci is surjective at $p$.
\item[\textup{(iv)}] \textup{(Implicit coordinates at a gap representative.)}
Fix any standard $g\ge 0$ and take $\lambda=u^g$. At a $\lambda$-gap representative $q$ of a $\lambda$-moderate affine tuple, let $Y$ be its exact low locus, and let $t$ be a coordinate transcendence basis with low projection equations $P_y(t,y)=0$ as in~\textup{(ii)}. Then $\partial_y P_y(q)\ne 0$ has $\lambda$-moderate inverse, and $Y$ admits a local analytic implicit chart $y=\psi(t)$ on a ball centered at $t(q)$ whose radius has $\lambda$-moderate inverse. This implicit graph contains all points of $Y$ sufficiently close to $q$ (within a ball of radius having $\lambda$-moderate inverse), can be taken inside any prescribed low open neighborhood of $q$ in $Y$ (keeping $\lambda$-moderate inverse radius), and after shrinking the radius by a fixed factor has $\lambda$-moderate derivative bounds.
\end{enumerate}
\end{theorem}

\begin{theorem}[Finite-precision comparison and Kummer PG system; {\cite[Lemma~6.1, Definitions~6.4--6.7, Theorem~7.6, \S10.1]{OAI}}]\label{in:comparison}
In the computable model setting~$\mathrm R$ of~\cite{OAI}, over a single finite list of true first-order set-theoretic sentences common to all inputs, the following hold:
\begin{enumerate}
\item[\textup{(i)}] \textup{(Generic Mumford--Tate group detection, \cite[\S6.1 Lemma~6.1 \& \S7.3(ii)]{OAI}.)}
Let $V=\bigoplus_i V_i \oplus \Q(1)$ be a finite direct sum of admissible rational variations of mixed Hodge structure (with invariant full lattices, polarizable weight gradeds, and quasi-unipotent local monodromy at infinity) together with a separate Tate summand $\Q(1)$ of type $(-1,-1)$.
On the universal cover of the smooth locus of an irreducible locally closed subvariety $X$ with a flat marking, given the ranks and Hodge index bounds of the summands, there is a fixed finite computable list of representations, each a direct sum of tensor constructions $\bigl(\bigotimes_i V_i^{\otimes n_i}\bigr)(m)$ ($n_i\ge 0$, $m\in\Z$, using the separate Tate block for twists), such that the joint generic Mumford--Tate group $M_X$ (retaining the Tate block) is precisely the pointwise stabilizer in $\prod_i \mathrm{GL}(V_i)\times\mathrm{GL}(\Q(1))$ of all generic Hodge vectors (rational vectors in $W_0\cap F^0$ identically across the marked cover) in these representations. Under the fixed presentation conventions of~\cite[\S7.3]{OAI}, the detection list and degree bounds are standard.
\item[\textup{(ii)}] \textup{(Kummer path system and PG generators, \cite[Definitions~6.4--6.7 \& \S10.1]{OAI}.)}
Over $B=\G_m\setminus\{1\}$, the dual (path) Kummer system $L(v)^\vee\simeq L(v)(1)$ (where $L(v)=H^1(\G_m,\{1,v\};\Q)$) is an extension of $\Q(0)$ by $\Q(1)$. In the Betti basis given by a path from $1$ to $v$ followed by a positive loop, and de Rham coordinates given by endpoint multiplicity and $\int\dd z/z$, the Betti-to-de Rham comparison matrix and Hodge filtration are
\[
  c(v) = \begin{pmatrix} 1 & 0 \\ \log v & \theta \end{pmatrix},
  \qquad \theta = 2\pi\ii,
  \qquad F^0 = \ker\!\left(\int \frac{\dd z}{z}\right),
\]
with logarithm computed along the chosen path. In the $2$-adic \'etale realization, a lift of the unit generator is described by compatible $2$-power roots of $v$, acted on by the positive loop via the cyclotomic generator; $\Q(1)$ carries the cyclotomic action and period $\theta$.
The smooth affine surface family
\[
  A_v = \{(x,y,z)\in\A^2\times\G_m : xy=(z-1)(z-v)\}
\]
satisfies $H^2(A_v)(1)\simeq L(v)$ compatibly in all three realizations (via the relative pair for $y=0$, excision of $x=0$, and the K\"unneth isomorphism), with explicit rational differential/cone certificates over the function field.
Under~\cite[Definition~6.7]{OAI}, with unit anchor $\Q(0)$ on a point, integer Tate twists of $H^h$ of smooth affine families of relative dimension $h$ (admitting smooth projective compactifications with relative simple normal crossings boundary over a dense open) are path-geometric (PG) generators; triples realized on a dense open after finite \'etale cover as subquotients of finite direct sums of generators compatibly in all three realizations are PG systems, closed under pullback along projections and direct sum.
\item[\textup{(iii)}] \textup{(Finite-precision comparison theorem, \cite[\S\S7.3--7.6, Theorem~7.6]{OAI}.)}
Fix a PG system (or finite direct sum of fixed PG systems with decomposition given in all three realizations) on a smooth base $S$, pass to a connected finite \'etale level cover trivializing the Betti lattice modulo~$4$, include a separate Tate summand $\Q(1)$, and choose algebraic charts on a simple normal crossings compactification, real-algebraic semialgebraic sectors with slightly larger continuation domains, and markings by flat Betti bases and algebraic frames of the canonical logarithmic extensions.
In setting~$\mathrm R$, assume the triple and PG presentation satisfy all defining properties internally together with the standardness conventions~\cite[\S7.3(i)--(iii)]{OAI}: standard finite presentations for varieties, maps, connections, charts, and subquotients; standard finite semialgebraic Betti topology, markings, and Hodge bounds; arithmetic compatibilities and $2$-adic lattice stability over number fields of standard bounded degree (no standard values are assumed for internal periods).
Let $u$ be an infinite scale and fix any standard $g\ge 0$ (precision cut $\{|t|\le u^{g+o(1)}\}$).
  \begin{itemize}
  \item \textup{(Small Hodge bases.)} For every low irreducible subvariety $X\subset S$ marked at a smooth point in a sector, in each fixed construction by direct sums, tensor products, and Tate twists of either sign, the generic Hodge vectors on $X$ admit a rational basis whose numerators and denominators are bounded in absolute value by $u^{o(1)}$.
  \item \textup{(Lifting and submersion.)} In a closed affine embedding of the chart containing the sector (including inverses of local boundary equations), let $\sigma$ range over tuples of invertible matrices for each summand (Tate summand separate, including all inverse matrices), and allow standardly many free auxiliary coordinates $w$. Let $p=(x,c(x),w)$ be a moderate point on the comparison graph $\sigma=c(x)$, let $Y$ and $X$ be the residue low loci of $p$ and $x$ (the exact low loci of any gap representatives in their residues), and let $M_X$ be the generic Mumford--Tate group of $X$. Set $\Phi = c(x)^{-1}\sigma$ and $\Omega = \Phi^{-1}\dd\Phi = \sigma^{-1}\nabla\sigma$. Then at every gap representative $q$ in the residue of $p$, $\Phi|_Y$ maps a germ into $M_X$ as a submersion, so
  \[
    \Omega_q(T_q Y) = \Lie(M_X)_{\C}
  \]
  (using the marking continued to the slightly larger sector). Moreover, there exists a gap representative $(x',c(x'),w')$ in the residue of $p$ lying on the comparison graph itself (with no claim that the free coordinates $w$ stay fixed).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{remark}[Scope of \Cref{in:algebraic,in:comparison}]
\Cref{in:algebraic} relies solely on fixed-dimension effective algebraic and real-algebraic geometry (cf.~\cite{Tarski51,BPR06}) and is independent of \Cref{in:comparison}.
Moreover, \Cref{in:comparison} is never used in \Cref{sec:alg-analysis,sec:refinement,sec:diff-proj,sec:cond-q135} or \Cref{sec:qe-budget}; in the rest of the paper it enters only at the single coarse scale $g=0$ in \Cref{sec:kummer}.
Note also that in~\cite{OAI}, Theorem~7.6 is proved by an arithmetic-tensor argument without invoking Schanuel's conjecture or Skolem decidability, so there is no circularity with the consequences in \Cref{sec:applications}.
\end{remark}

\section{Purely Algebraic and Analytic Tools}\label{sec:alg-analysis}

Every result in this section is elementary, completely self-contained, and independent of both \Cref{in:algebraic} and \Cref{in:comparison}. Each statement is uniform across all finite dimensions and parameters, hence holds internally inside any model $\cM\models T$ containing the corresponding universal set-theoretic truths.

\subsection{Quantitative local implicit correction}\label{sec:local-correction}

For vectors in $\R^n$ we use the maximum norm $\|x\|=\|x\|_\infty$, and for linear maps $A:\R^a\to\R^b$ and bilinear maps $B:\R^a\times\R^a\to\R^b$ we use the induced operator norms
\[
  \|A\| = \sup_{\|u\|_\infty\le 1}\|Au\|_\infty,
  \qquad
  \|B\| = \sup_{\|u\|_\infty,\|v\|_\infty\le 1}\|B[u,v]\|_\infty.
\]
With this convention, if a $C^2$ map $F$ satisfies $\|D^2F(y)\|\le M$ along the segment $[x,x+u]$, then the fundamental theorem of calculus gives $\|DF(x+u)-DF(x)\|\le M\|u\|$.
When $l=0$, empty matrices are treated as invertible operators on the zero-dimensional space with operator norm and residual both equal to $0$.

\begin{lemma}[Quantitative re-selection of common zeros]\label{lem:reselect}
Let $G$ be a $C^2$ map defined on an open neighborhood of $\overline B(a,R)\subset\R^n$ with values in $\R^h$ such that $G(a)=0$.
Let $F$ consist of $l$ components of $G$, and let $J:\R^l\to\R^n$ be the coordinate embedding of $l$ chosen variables.
Suppose $M\ge 1$, $0<R\le (4M^2)^{-1}$, $A=DF(a)J$ is invertible with $\|A^{-1}\|\le M$, $\|DF\|\le M$ and $\|D^2F\|\le M$ on $\overline B(a,R)$, and $\rk DG(y)\le l$ at every $y\in\overline B(a,R)$ with $F(y)=0$.

Then for every $x\in\R^n$ with $\|x-a\|\le R/(8M^2)$, there exists $b\in B(a,R)$ such that
\[
  G(b)=0,\qquad b-x\in\im J,\qquad \|b-x\|\le 2M\|F(x)\|,
\]
and there is a $C^1$ arc from $a$ to $b$ lying in $\{y\in B(a,R): G(y)=0\}$.
Moreover, in an internal model with an additive downward-closed real cut $D'\subseteq\R_{\ge 0}$ containing all standard nonnegative integers (calling $\log^+|c|\in D'$ moderate and $c=0$ or $c^{-1}$ non-moderate negligible), if the local derivative bounds, $\|A^{-1}\|$, and the inverse working radius are moderate and $\|x-a\|$ is negligible, then after shrinking $R$ one obtains $b$ congruent to $x$ with $\|b-x\|$ bounded by a moderate multiple of $\|F(x)\|$.
\end{lemma}

\begin{proof}
If $l=0$, take $b=x$ and the segment $y_t=a+t(x-a)$; $\rk DG\le 0$ gives $DG\equiv 0$ on $\overline B(a,R)$, so $G(y_t)=G(a)=0$.
Assume $l\ge 1$, set $x_t=a+t(x-a)$ for $t\in[0,1]$, and on $\{v\in\R^l:\|v\|\le R/2\}$ define
\[
  \Psi_t(v) = v - A^{-1}F(x_t+Jv).
\]
For $\|v\|\le R/2$ we have $\|x_t+Jv-a\|\le R/(8M^2)+R/2 < R$, so $x_t+Jv\in B(a,R)$.
By the second-derivative bound and $DF(x_t+Jv)J - A = (DF(x_t+Jv)-DF(a))J$,
\[
  \|D\Psi_t(v)\| = \|A^{-1}(A-DF(x_t+Jv)J)\| \le M^2 R \le \tfrac{1}{4},
  \qquad
  \|\Psi_t(0)\| = \|A^{-1}F(x_t)\| \le M^2\|x-a\| \le \tfrac{R}{8}.
\]
Thus $\Psi_t$ maps $\overline B(0,R/2)$ into itself as a contraction of ratio at most $1/4$.
Iterating from $0$ converges uniformly in $t\in[0,1]$ to the unique fixed point $v(t)\in\overline B(0,R/2)$, with $v(0)=0$ and $\|v(t)\|\le \frac{4}{3}\|\Psi_t(0)\|\le 2M\|F(x_t)\|\le R/4$.
Hence $v$ is continuous and $y_t=x_t+Jv(t)\in B(a,R)$ satisfies $F(y_t)=0$.
Since $\|I - A^{-1}DF(y_t)J\|\le 1/4$, the block $DF(y_t)J$ is invertible.
Subtracting the fixed-point identities at $t$ and $t'$ yields $\frac{3}{4}\|v(t')-v(t)\|\le M^2\|x_{t'}-x_t\|$, and a first-order expansion of $F(x_{t'}+Jv(t'))-F(x_t+Jv(t))=0$ gives
\[
  v'(t) = -\bigl(DF(y_t)J\bigr)^{-1} DF(y_t)(x-a),
\]
so $v$ is $C^1$ on $[0,1]$ (one-sided derivatives at endpoints).
At each $y_t$, $F(y_t)=0$ implies $\rk DG(y_t)\le l=\rk DF(y_t)$, so the rows of $DF(y_t)$ span those of $DG(y_t)$.
Since $DF(y_t)y'_t = \frac{\dd}{\dd t}F(y_t)=0$, it follows that $DG(y_t)y'_t=0$, whence $G(y_t)=G(a)=0$ for all $t\in[0,1]$.
Setting $b=y_1$ gives the quantitative claim.

In the cut setting, take $M\ge 1$ moderate bounding all derivative norms and $\|A^{-1}\|$, and replace $R$ by $\min(R,(4M^2)^{-1})$, whose inverse remains moderate. Since $8M^2/R$ is moderate and $\|x-a\|$ is negligible, $\|x-a\|\le R/(8M^2)$ holds, and $\|F(x)\|\le M\|x-a\|$ keeps $\|b-x\|$ negligible.
\end{proof}

\begin{lemma}[Pointwise correction along a continuous arc and constancy of unselected components]\label{lem:arc-correct}
Let $0<\rho\le 1/8$ and $M\ge 1$. Let $\gamma:[0,\rho]\to\R^n$ be continuous, and let $G$ be a $C^2$ map with values in $\R^h$ defined on an open domain containing $\gamma([0,\rho])$ such that $G(\gamma(0))=0$.
Select $l$ components $F$ of $G$ and a coordinate embedding $J:\R^l\to\R^n$ of $l$ variables.
Assume that for every $0<t\le\rho$:
\begin{enumerate}
\item[\textup{(i)}] $A_t = DF(\gamma(t))J$ is invertible with $\|A_t^{-1}\|\le t^{-M}$, and $\|F(\gamma(t))\|\le t^{6M}$;
\item[\textup{(ii)}] the closed ball $B_t=\overline B(\gamma(t),t^{4M})$ lies in the domain of $G$, with $\|D^2F\|\le t^{-M}$ on $B_t$;
\item[\textup{(iii)}] at every $x\in\operatorname{int}(B_t)$ with $F(x)=0$, we have $\rk DG(x)\le l$.
\end{enumerate}
Then there exists a continuous arc $\eta:[0,\rho]\to\R^n$ such that
\[
  \eta(0)=\gamma(0),\qquad G(\eta(t))=0\ \ (0\le t\le\rho),\qquad
  \|\eta(t)-\gamma(t)\|\le 2t^{-M}\|F(\gamma(t))\|\ \ (0<t\le\rho).
\]
Furthermore, for any $C^1$ function $f$ on the domain of $G$ such that $\rk D(G,f)(x)\le l$ at every $x\in\operatorname{int}(B_t)$ ($0<t\le\rho$) with $F(x)=0$, the composition $f\circ\eta$ is constant on $[0,\rho]$.
\end{lemma}

\begin{proof}
If $l=0$, take $\eta=\gamma$; then $DG$ (and $Df$) vanish on each $\operatorname{int}(B_t)$, so $G\circ\eta$ and $f\circ\eta$ are locally constant on $(0,\rho]$, hence constant on $[0,\rho]$ by continuity at $0$.
Assume $l\ge 1$. For each $t\in(0,\rho]$, define $\Psi_t:\overline B(0,t^{4M})\to\R^l$ by
\[
  \Psi_t(v) = v - A_t^{-1}F(\gamma(t)+Jv).
\]
On $\overline B(0,t^{4M})$ we have $\|D\Psi_t(v)\|\le t^{-M}\cdot t^{-M}\cdot t^{4M} = t^{2M}\le (1/8)^2 < 1/2$ and $\|\Psi_t(0)\|\le t^{-M}\cdot t^{6M}=t^{5M}\le \frac{1}{8}t^{4M}$.
Hence $\Psi_t$ maps $\overline B(0,t^{4M})$ into itself as a contraction of ratio $<1/2$, with a unique fixed point $v(t)$ satisfying
\[
  \|v(t)\|\le 2\|\Psi_t(0)\| \le 2t^{-M}\|F(\gamma(t))\| \le 2t^{5M} < t^{4M}.
\]
Because the $k$-th iterate from $0$ is continuous in $t\in(0,\rho]$ and changes by at most $2^{-k}\rho^{5M}$ uniformly in $t$, the limit $v(t)$ is continuous on $(0,\rho]$, and $\eta(t)=\gamma(t)+Jv(t)$ extends continuously to $\eta(0)=\gamma(0)$ since $\|v(t)\|\le 2t^{5M}\to 0$.
Moreover, $\eta(t)\in\operatorname{int}(B_t)$, $F(\eta(t))=0$, and $DF(x)J$ is invertible throughout $B_t$ since $\|I - A_t^{-1}DF(x)J\|<1/2$.

Fix $t_0\in(0,\rho]$. Near $\eta(t_0)$, solving $F(y)=w$ for the $l$ selected variables as a function of $w$ and the $n-l$ unselected variables via the same frozen-inverse contraction shows that $\{x:F(x)=0\}$ is locally a $C^1$ submanifold parameterized by an open ball in the unselected variables, with tangent space $\ker DF$.
Inside $\operatorname{int}(B_{t_0})$, the rank bound $\rk DG(x)\le l=\rk DF(x)$ implies $\ker DF(x)\subseteq\ker DG(x)$ (and likewise $\ker DF(x)\subseteq\ker Df(x)$ for any $f$ satisfying $\rk D(G,f)(x)\le l$).
Integrating along line segments in the local parameter ball shows that $G$ (and $f$) are constant on this local sheet.
Since $\eta(t)$ stays in $\{F=0\}$ and is continuous, $G\circ\eta$ and $f\circ\eta$ are locally constant on the connected interval $(0,\rho]$, hence constant on $(0,\rho]$, and by continuity at $0$ equal to $G(\gamma(0))=0$ and $f(\gamma(0))$ on $[0,\rho]$.
\end{proof}

\subsection{Product bound for a basis of the integer left kernel}\label{sec:lattice-kernel}

\begin{lemma}[Integer left kernel basis with product bound]\label{lem:lattice-kernel}
Let $A\in\Z^{a\times b}$ be an integer matrix of rank $j$, and let $D\ge 1$ bound the absolute value of every $j\times j$ minor of $A$ (with the empty $0\times 0$ minor equal to $1$ when $j=0$).
Set $h=a-j$. Then the integer left kernel $\{v\in\Z^{1\times a}: vA=0\}$ admits a $\Z$-basis $v_1,\dots,v_h$ satisfying
\[
  \prod_{i=1}^h \|v_i\|_\infty \le \left(\frac{2}{\sqrt{3}}\right)^{h(h-1)/2} \binom{a}{j}^{1/2} D \le 2^{a^2} D,
\]
where the empty product ($h=0$) equals $1$.
\end{lemma}

\begin{proof}
Select $j$ linearly independent columns of $A$ to form an $a\times j$ integer matrix $B$, which has the same left kernel.
For any matrix $W$ with linearly independent columns in $\R^a$, define its Euclidean volume $\vol(W)=\sqrt{\det(W^{\mathsf T}W)}$ (with $\vol=1$ for $0$ columns).

By integer row operations (row swaps, sign flips, and adding an integer multiple of one row to another, iterating the Euclidean algorithm on the first column and recursing on the remaining rows/columns), we find a unimodular matrix $U\in\mathrm{GL}_a(\Z)$ such that $U^{-1}B$ is upper triangular with only its top $j$ rows nonzero.
Writing $U=(U_1,U_2)$ with $U_1\in\Z^{a\times j}$, we have $B=U_1 C$ for a nonsingular integer matrix $C\in\Z^{j\times j}$, whence $|\det C|\ge 1$ and $\vol(U_1)\le\vol(B)$.
The last $h$ columns of $U^{-\mathsf T}$ form a $\Z$-basis $W\in\Z^{a\times h}$ of the transposed integer left kernel $\{x\in\Z^a : B^{\mathsf T}x=0\}$, because $U^{\mathsf T}$ preserves $\Z^a$ and sends this kernel to vectors with first $j$ coordinates zero.
Set $G=U^{\mathsf T}U$, which has $\det G=1$.
Then $W^{\mathsf T}W$ is the lower-right $h\times h$ block of $G^{-1}$.
Block Gaussian elimination on the upper-left $j\times j$ block $U_1^{\mathsf T}U_1$ of $G$ gives $\det(W^{\mathsf T}W)=\det(U_1^{\mathsf T}U_1)/\det G$ (also valid when $j=0$ or $h=0$).
Combined with the Cauchy--Binet identity (obtained by multilinearity in the columns of $\det(B^{\mathsf T}B)$), we get
\[
  \vol(W) = \vol(U_1) \le \vol(B) = \left(\sum_{|I|=j} \det(B_I)^2\right)^{1/2} \le \binom{a}{j}^{1/2} D.
\]

We next show by induction on the rank $h\ge 0$ that every Euclidean lattice $\Lambda\subset\R^a$ of rank $h$ has a $\Z$-basis $w_1,\dots,w_h$ with $\prod_{i=1}^h \|w_i\|_2 \le (2/\sqrt{3})^{h(h-1)/2}\vol(\Lambda)$.
The cases $h\le 1$ are immediate. For $h\ge 2$, choose a shortest nonzero vector $w\in\Lambda$ (existing because any bounded ball meets $\Lambda$ in finitely many points).
Its coordinates in any $\Z$-basis are coprime, so unimodular reduction extends $w$ to a $\Z$-basis of $\Lambda$.
The orthogonal projection $\pi(\Lambda)$ onto $w^\perp$ is a lattice of rank $h-1$ with $\vol(\pi(\Lambda))=\vol(\Lambda)/\|w\|_2$.
By the induction hypothesis, choose a $\Z$-basis $\bar w_2,\dots,\bar w_h$ of $\pi(\Lambda)$ satisfying the bound for $h-1$.
Lift each $\bar w_i$ to a vector $w_i\in\Lambda$ and subtract an integer multiple of $w$ so that $|\langle w_i,w\rangle|\le \frac{1}{2}\|w\|_2^2$.
Since $\ker(\pi|_{\Lambda})=\Z w$, the tuple $(w,w_2,\dots,w_h)$ is a $\Z$-basis of $\Lambda$.
By minimality of $w$, $\|w_i\|_2\ge\|w\|_2$, so
\[
  \|\bar w_i\|_2^2 = \|w_i\|_2^2 - \frac{|\langle w_i,w\rangle|^2}{\|w\|_2^2} \ge \|w_i\|_2^2 - \tfrac{1}{4}\|w\|_2^2 \ge \tfrac{3}{4}\|w_i\|_2^2,
\]
giving $\|w_i\|_2 \le (2/\sqrt{3})\|\bar w_i\|_2$ for each $2\le i\le h$.
Multiplying these $h-1$ bounds by $\|w\|_2$ completes the induction.

Applying this to the lattice spanned by the columns of $W$, transposing to rows $v_1,\dots,v_h$, and using $\|v_i\|_\infty\le \|v_i\|_2$ gives the first inequality; the second follows from $h\le a$, $\binom{a}{j}\le 2^a$, and $2/\sqrt{3}\le 2$.
\end{proof}

\subsection{Differential algebra on function fields and monomial constant lattices}\label{sec:diff-alg}

\begin{lemma}[Non-increase of generic rank of regular $1$-forms on subvarieties]\label{lem:rank-subvariety}
Over a field $k$ of characteristic $0$, let $Z\subseteq Y$ be nonempty irreducible reduced algebraic varieties, and let $\omega_1,\dots,\omega_h$ be differential $1$-forms regular in a neighborhood of the generic point of $Z$, locally written as $\sum_i a_i\,\dd b_i$ with $a_i,b_i$ regular on $Y$ there.
Then
\[
  \rk_{k(Z)}(\omega_j|_Z)_{j=1}^h \le \rk_{k(Y)}(\omega_j|_Y)_{j=1}^h,
\]
where the rank over a function field is computed on the columns of partial derivatives with respect to any transcendence basis (equivalently, the generic rank on the smooth tangent space). This holds even if $Z$ lies entirely inside the singular locus of $Y$.
\end{lemma}

\begin{proof}
Pass to a common affine open neighborhood of the generic point of $Z$ on which all $a_i,b_i$ are regular; write $A$ for the coordinate ring of $Y$, $\mathfrak p\subset A$ for the prime ideal of $Z$, $K=\Frac(A)$, and $L=\Frac(A/\mathfrak p)$.
Over a finitely generated field extension in characteristic $0$, any assignment of derivatives on a transcendence basis extends uniquely to a derivation into any overfield (for each successive algebraic element $\xi$ with minimal polynomial $p$, setting $\mathrm D\xi = -(\mathrm Dp)(\xi)/p'(\xi)$ is forced and respects the defining relation). Hence the rank is independent of the transcendence basis, and any tuple of derivations into an overfield produces columns in the overfield span of the partial derivative columns.

Choose $y_1,\dots,y_l\in A$ whose images form a transcendence basis of $L/k$, and set $F=k(y_1,\dots,y_l)\subseteq K,L$.
Localizing $A$ at $k[y_1,\dots,y_l]\setminus\{0\}$ yields a finitely generated $F$-algebra $A_1$ with $A_1/\mathfrak p A_1 = L$ (a finite-dimensional domain over $F$ is a field).
We claim there exist algebraically independent $t_1,\dots,t_m\in A_1$ such that $A_1$ is module-finite over $S=F[t_1,\dots,t_m]$ and every $t_i$ maps to $0$ in $L$: if $A_1$ has algebraically dependent generators, pick a nonzero polynomial relation and replace all generators except the last one $x$ by differences subtracting distinct powers of $x$ (chosen as successive powers of an integer exceeding the total degree) so that $x$ becomes integral over the remaining new generators; induction gives Noether normalization over $S=F[t_1,\dots,t_m]$. Replacing each $t_i$ by the monic minimal polynomial of its image in $L/F$ evaluated at $t_i$ preserves algebraic independence and module-finiteness while sending each $t_i$ to $0$ in $L$.

If $m=0$, then $A_1$ is a finite-dimensional domain over $F$, so $A_1=K=L$ and $Z=Y$, making the assertion trivial.
Assume $m\ge 1$. Let $E$ be an algebraic closure of $L(c_1,\dots,c_m)$ where $c_1,\dots,c_m$ are algebraically independent over $L$.
Embed $S\hookrightarrow E[[T]]$ via $t_i\mapsto c_i T$ (injective by homogeneity).
We extend this to $K\hookrightarrow E((T^{1/e}))$ mapping $A_1$ into $E[[T^{1/e}]]$ so that constant terms recover the given homomorphism $\phi_0:A_1\to L\subseteq E$.

Since $F$ is infinite and $K/F(t)$ is finite separable, choose an $F$-linear combination $\beta$ of generators of $A_1$ that simultaneously separates all $F(t)$-embeddings of $K$ into $\overline{F(t)}$ and separates all (finitely many) $F$-algebra homomorphisms $A_1\to E$ vanishing on $t_1,\dots,t_m$ (each distinct pair forbids a proper $F$-linear subspace).
Then $K=F(t)(\beta)$, and the monic minimal polynomial $P(X)$ of $\beta$ over $F(t)$ has coefficients in $S$ (its conjugates are integral over the integrally closed UFD $S$).
We show by induction on $n=\deg P$ that any monic polynomial $P(X)\in E[[\tau]][X]$ (in a formal parameter $\tau$) splits over $E[[\tau^{1/e}]]$ for some $e\in\Z_{\ge 1}$:
$n=1$ is trivial. For $n\ge 2$, shift $X$ to remove the $X^{n-1}$ term; if only $X^n$ remains, we are done. Otherwise let $\lambda=\min_{i\ge 2,\,a_i\ne 0}\ord_\tau(a_i)/i$ where $a_i$ is the coefficient of $X^{n-i}$, substitute $X=\tau^\lambda \widetilde X$, divide by $\tau^{n\lambda}$, and pass to $\tau'=\tau^{1/e_0}$. The reduction modulo $\tau'$ is a monic polynomial with zero $X^{n-1}$-term and at least one nonzero lower coefficient, hence has at least two distinct roots in $E$ and factors into two coprime positive-degree monic factors $G_0,H_0$.
Hensel lifting modulo $(\tau')^j$ solves $H_0\Delta G + G_0\Delta H = R_j$ ($\deg\Delta G<\deg G_0$, $\deg\Delta H<\deg H_0$); coprimality makes this linear map injective between equidimensional spaces, hence surjective. Thus $P$ factors strictly over $E[[\tau']]$, and induction on $n$ with a common root denominator finishes the Puiseux splitting.

Apply this to $P\in E[[T]][X]$. Since $\phi_0(\beta)$ is a root of $P\bmod T$, pick a root $\widetilde\beta\in E[[T^{1/e}]]$ with constant term $\phi_0(\beta)$.
Sending $\beta\mapsto\widetilde\beta$ embeds $K\hookrightarrow E((T^{1/e}))$.
Every element of $A_1$ is integral over $S$, hence maps into $E[[T^{1/e}]]$ (otherwise the top term of its monic equation would have a unique minimal valuation).
Evaluating at $T^{1/e}=0$ gives an $F$-algebra homomorphism $A_1\to E$ vanishing on $t_1,\dots,t_m$ and agreeing with $\phi_0$ at $\beta$, hence equal to $\phi_0$ on all of $A_1$.

Finally, extend the partial derivatives $\partial/\partial y_j$ on $L$ to $E$ (sending $c_i\mapsto 0$) and then coefficientwise to $E((T^{1/e}))$ (sending $T^{1/e}\mapsto 0$).
Evaluating $(\omega_1,\dots,\omega_h)$ on these derivations gives a matrix over $E[[T^{1/e}]]$ whose rank is at most $\rk_{k(Y)}(\omega_j|_Y)$.
Since taking constant terms commutes with coefficientwise differentiation, the constant-term matrix is precisely the derivative matrix of $(\omega_j|_Z)$ on $L$; every minor of size exceeding $\rk_{k(Y)}(\omega_j|_Y)$ vanishes identically, hence has zero constant term. (When $l=0$, the left-hand rank is already $0$.)
\end{proof}

\begin{lemma}[Rational row space of common derivation constants]\label{lem:common-const-rows}
Let $K/k$ be a finitely generated field extension of characteristic $0$, $N\ge 0$, $x=(x_i)\in K^N$, and $y=(y_i)\in(K^\times)^N$.
On $T=\Der_k(K,K)$, consider the $K$-linear tuple of forms
\[
  \omega_i(\partial) = \partial x_i - \frac{\partial y_i}{y_i}\quad(1\le i\le N),\qquad
  W = \omega(T)\subseteq K^N,\qquad t=\dim_K W.
\]
Set $\cD = \ker(\omega:T\to K^N)$, $F=\{f\in K : \delta f=0\ \forall\delta\in\cD\}$, and
\[
  \cB = \{b\in\Q^N : b\cdot x\in F\}.
\]
Then $W^\perp\subseteq K\cB$ (under ordinary row-column pairing, with $K\cB$ the $K$-linear span of $\cB$), and for every matrix $B$ whose rows form a $\Q$-basis of $\cB$,
\[
  \rk_K(B\omega) = t - N + \dim_\Q\cB.
\]
Moreover, an integer row $b\in\Z^N$ lies in $\cB$ if and only if $y^b\in F$.
\end{lemma}

\begin{proof}
For $b\in\Z^N$ and $\delta\in\cD$, $\delta x_i=\delta y_i/y_i$ gives $\delta(b\cdot x)=\delta(y^b)/y^b$, proving the last equivalence.
Clearly $F$ is a subfield containing $k$, relatively algebraically closed in $K$ (differentiating a separable minimal polynomial forces $\delta$ to vanish on every element algebraic over $F$).

\emph{Step 1: $W^\perp$ is spanned by $F$-valued relations.}
By induction on support size, $W^\perp$ is spanned by nonzero relations of minimal support.
Fix such a minimal relation $c=(c_1,\dots,c_N)\in W^\perp$, normalized so that some $c_{i_0}=1$.
For any $\delta\in\cD$ and $\partial\in T$, expanding via the quotient rule yields the identity
\begin{equation}\label{eq:cartan-omega}
  \delta(\omega_i(\partial)) - \partial(\omega_i(\delta)) = \omega_i([\delta,\partial]),
  \qquad [\delta,\partial]=\delta\partial-\partial\delta\in T.
\end{equation}
Since $\omega_i(\delta)=0$, applying $\delta$ to $\sum_i c_i\omega_i(\partial)=0$ and subtracting $\sum_i c_i\omega_i([\delta,\partial])=0$ gives $\sum_i (\delta c_i)\omega_i(\partial)=0$ for all $\partial\in T$.
Because $\delta c_{i_0}=0$, support minimality forces $\delta c_i=0$ for all $i$, so $c\in F^N$.

\emph{Step 2: $c\in K\cB$.}
If $\trdeg_F K=0$, then $F=K$ and $\cB=\Q^N$, so the claim is immediate.
Otherwise, take any ordered transcendence basis $h,t_2,\dots,t_m$ of $K/F$, put $E=F(t_2,\dots,t_m)$ and $J=E(h)$, so $K/J$ is finite separable.
Extend $\dd/\dd h$ uniquely to a derivation $\partial:K\to K$.
Since $c_i\in F$, setting $g=\sum_i c_i x_i$ gives $\partial g = \sum_i c_i (\partial y_i)/y_i$.
Passing to a normal closure of $K/J$, uniqueness of the extension of $\dd/\dd h$ implies compatibility with all $J$-embeddings, so taking the trace $\Tr_{K/J}$ gives
\[
  \frac{\dd}{\dd h}\Tr_{K/J}(g) = \sum_{i=1}^N c_i \frac{(\dd/\dd h)\Norm_{K/J}(y_i)}{\Norm_{K/J}(y_i)}.
\]
Comparing the $h^{-1}$-coefficients (residues at $h=0$) of both sides in $E((h))$---an ordinary derivative has residue $0$, while the logarithmic derivative of a nonzero rational function has residue equal to its order at $h=0$---yields $c\cdot v = 0$ for the integer column
\[
  v = \bigl(\ord_{h=0}\Norm_{K/J}(y_i)\bigr)_{i=1}^N \in \Z^N.
\]
The common rational left kernel of all such columns $v$ (as the ordered transcendence basis varies) is precisely $\cB$: clearing denominators to $b\in\Z^N$, if $y^b\in F$ then $\Norm_{K/J}(y^b)\in F^\times$ has order $0$, so $bv=0$; conversely, if $y^b\notin F$ then $y^b$ is transcendental over $F$ (as $F$ is relatively algebraically closed in $K$), so choosing $h=y^b$ and extending to a transcendence basis gives $bv = \ord_{h=0}(h^{[K:J]}) = [K:J] > 0$.
Selecting a finite column basis of the $\Q$-span of all these columns $v$, rational Gaussian elimination commutes with base change to $K$, so $c\in K\cB$.

Finally, the kernel of $b\mapsto b\omega$ on $K^N$ is $W^\perp\subseteq K\cB$, so its restriction to $K\cB$ still has kernel dimension $N-t$. By rank-nullity, $\rk_K(B\omega) = \dim_K(K\cB)-(N-t) = t - N + \dim_\Q\cB$.
\end{proof}

\begin{lemma}[Defining equations of the monomial algebraic-constant lattice]\label{lem:monomial-lattice}
Let $K=F(t_1,\dots,t_l)$ be a finitely generated field extension with $m=\trdeg_F K$, and let $y_1,\dots,y_N\in K^\times$.
Let $D_{\deg}$ be the maximum of $1$ and the finite list of extension degrees $[K:F(g,y_j)]$ taken over all $(m-1)$-element subsets $g\subseteq\{t_1,\dots,t_l\}$ and all $1\le j\le N$ for which $(g,y_j)$ is a transcendence basis of $K/F$ (the list is empty if $m=0$).
Then the rational subspace
\[
  L = \bigl\{b\in\Q^N : \exists\, a\in\Z_{\ge 1}\text{ with }ab\in\Z^N\text{ and }y^{ab}\text{ algebraic over }F\bigr\}
\]
(equivalently, ``for every $a\in\Z_{\ge 1}$ with $ab\in\Z^N$'') is the rational left kernel of an integer matrix having at most $N$ columns and all entries bounded in absolute value by $D_{\deg}$.
\end{lemma}

\begin{proof}
Because algebraicity over $F$ is invariant under taking nonzero integer powers and closed under products and inverses, $L$ is a $\Q$-subspace and the choice of denominator $a$ is irrelevant.
If $m=0$ or $N=0$, take the empty matrix.
Otherwise, it suffices to exhibit for each $b\in\Z^N\setminus L$ an integer column $v\in\Z^N$ with $Lv=0$, $bv\ne 0$, and $\|v\|_\infty\le D_{\deg}$; a basis of the $\Q$-span of all such columns gives at most $N$ columns cutting out $L$.

Fix $b\in\Z^N\setminus L$, so $h=y^b$ is transcendental over $F$.
Extend $h$ using elements of $\{t_1,\dots,t_l\}$ to a transcendence basis $(g,h)$ of $K/F$, and set $E=F(g)$, so $K/E(h)$ is finite.
Consider local subrings $(O,\mathfrak m)$ of $K$ dominating $(E[h]_{(h)},(h))$ (i.e.\ $E[h]_{(h)}\subseteq O$ and $\mathfrak m\cap E[h]_{(h)}=(h)$).
The union of any chain of dominating local subrings is again a dominating local subring (any element outside the union of maximal ideals is already a unit at some stage), so by Zorn's lemma choose a maximal dominating pair $(O,\mathfrak m)$.
We claim $O$ is a valuation ring of $K$: if $a\in K^\times\setminus O$, then $\mathfrak m O[a]=O[a]$ (otherwise localizing $O[a]$ at a maximal ideal containing $\mathfrak m O[a]$ would strictly enlarge $O$); if also $a^{-1}\notin O$, then $1=c_0+c_1a^{-1}+\cdots+c_na^{-n}$ with $c_i\in\mathfrak m$, and since $1-c_0\in O^\times$, multiplying by $(1-c_0)^{-1}a^n$ shows $a$ is integral over $O$, making $O[a]$ a finitely generated $O$-module.
Writing $\mathfrak m O[a]=O[a]$ in matrix form $(I-M)\vec u = 0$ with $M$ having entries in $\mathfrak m$ gives $\det(I-M)\in 1+\mathfrak m\subseteq O^\times$, forcing $O[a]=0$, a contradiction.

Writing the totally ordered abelian group $\Gamma = K^\times/O^\times$ additively with quotient map $w:K^\times\to\Gamma$ ($w(a)\ge w(b)\iff a/b\in O$), dominance yields $w(h)>0$, $w(E^\times)=0$, and $w(E(h)^\times)=\Z w(h)$.
For any subfield $J\subseteq K$, elements of $K^\times$ representing distinct cosets of $w(J^\times)$ in $\Gamma$ are $J$-linearly independent (every nontrivial $J$-linear combination has a unique minimal-valuation term, hence is nonzero).
Taking $J=E(h)$ shows $[\Gamma:\Z w(h)]\le [K:E(h)]<\infty$.
Since $\Gamma$ is torsion-free and totally ordered, it embeds order-preservingly into $\frac{1}{e}\Z$ ($e=[\Gamma:\Z w(h)]$), so we normalize $\Gamma=\Z$ order-preservingly.

Set $v_j = w(y_j)\in\Z$. If $v_j\ne 0$, then $y_j$ is transcendental over $E$ (any algebraic relation over $E$ would require two equal minimal valuations), so $(g,y_j)$ has length $m=\trdeg_F K$ and is a transcendence basis of $K/F$.
Moreover $w(E(y_j)^\times)=\Z v_j$, and coset independence for $J=E(y_j)$ yields $|v_j|=[\Z:\Z v_j]\le [K:E(y_j)]\le D_{\deg}$.
Finally, any element algebraic over $F$ has valuation $0$ (otherwise its minimal polynomial over $F$ would have a unique minimal-valuation term), so $Lv=0$, while $bv=w(h)>0$.
\end{proof}

\section{Purely Algebraic Real Gaps, Semialgebraic Projection, and Precision Refinement}\label{sec:refinement}

Throughout this section we work in an arbitrary countably saturated model $\cM$ of the finite true theory of \Cref{in:algebraic} (augmented by finitely many universal set-theoretic truths for elementary real/complex analysis and finite matrix algebra), without invoking \Cref{in:comparison}.
All precision notions are relative to a fixed infinite scale $u$ and subpower cut $D=\{a\ge 0: a\le u^{o(1)}\}$ (\Cref{def:low-lambda}), with ambient dimensions standard.

\subsection{Real gap representatives and regular graph charts at arbitrary precision}\label{sec:real-gap-chart}

\begin{proposition}[Real gap representatives at arbitrary precision $\lambda$]\label{prop:real-gap}
Let $\lambda\ge 1$ be any internal real number (not required to be a standard power of $u$).
Every $\lambda$-moderate real tuple $p\in\R^n$ admits a $\lambda$-congruent real representative $a\in\R^n$ having $\lambda$-gap.
Write $Y_\lambda\subset\C^n$ for the complex exact low locus of $a$. Then:
\begin{enumerate}
\item[\textup{(i)}] $Y_\lambda$ is conjugation-invariant and depends only on the $\lambda$-residue class of $p$;
\item[\textup{(ii)}] for every low polynomial $P$ (with possibly complex algebraic coefficients),
\[
  P(p)\text{ is }\lambda\text{-negligible} \iff P(a)=0 \iff P|_{Y_\lambda}=0;
\]
\item[\textup{(iii)}] every $\lambda$-moderate (real or complex) point of $Y_\lambda$ that is $\lambda$-congruent to $p$ also has $\lambda$-gap;
\item[\textup{(iv)}] if $\lambda'\ge\lambda\ge 1$, then $Y_\lambda\subseteq Y_{\lambda'}\subseteq Y_{\mathrm{ex}}$, where $Y_{\mathrm{ex}}$ is the complex exact low locus of $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since the ambient dimension $n$ is standard, choose externally among all real tuples $\lambda$-congruent to $p$ a point $a\in\R^n$ whose complex exact low locus $Y=Y_a$ (\Cref{in:algebraic}(iii)) has minimal dimension.
Suppose for contradiction that some low (possibly complex) polynomial $f$ satisfies $f(a)\ne 0$ while $f(a)$ is $\lambda$-negligible.
Set $Z=Y(\R)$ and $S=Z\cap\{f=0\}$. By \Cref{lem:cut-arith}(v), splitting defining equations of $Y$ and $f$ into real and imaginary parts expresses $Z$ and $S$ as low closed semialgebraic subsets of $\R^n$.
No point of $S$ can be $\lambda$-congruent to $a$, since otherwise that point would lie in the proper low closed subvariety $Y\cap\{f=0\}$, contradicting minimality of $\dim Y$.
If $S\ne\varnothing$, the minimum distance $\dist_\infty(a,S)$ is attained on a closed bounded ball around $a$, hence is positive and has $\lambda$-moderate inverse.
Thus there exists an internal real $t_0\in(0,1]$ with $\lambda$-moderate inverse satisfying both $t_0\le(1+\|a\|_\infty)^{-1}$ (possible since $a$ is $\lambda$-moderate) and, when $S\ne\varnothing$, $t_0\le \dist_\infty(a,S)$.

For $w=|f(a)|>0$ and every $t\in(0,t_0]$, the witness $b=a$ satisfies the low real-closed-field predicate
\[
  \exists\,b\in Z:\quad t\|b\|_\infty\le 1,\qquad (\RePart f(b))^2+(\ImPart f(b))^2\le w^2 \land w\ge 0,\qquad
  \forall\,c\in S:\ \|c-b\|_\infty\ge t.
\]
By \Cref{in:algebraic}(i), eliminating the quantified real variables yields a low Boolean combination of sign conditions on bivariate low real polynomials in $(t,w)$.
Expand each appearing polynomial in powers of $w$; let $A\in D$, $A\ge 2$, bound all degrees and all $\log^+|c^{\pm 1}|$ of nonzero numerical coefficients in this low list, and set $t=t_0 e^{-5A}$.
Then $t^{-1}$ is still $\lambda$-moderate. For every nonzero $w$-coefficient polynomial $C(t)=\sum_{j\ge j_0} c_j t^j$ ($c_{j_0}\ne 0$), we have $|c_{j_0}|\ge e^{-A}$ while $\sum_{j>j_0}|c_j|t^{j-j_0}\le A e^A t \le A e^{-4A} < \frac{1}{2}e^{-A}$, so $|C(t)|\ge \frac{1}{2}e^{-A} t^{j_0}$ has $\lambda$-moderate inverse.
Fixing this $t$, each bivariate polynomial specializing to a nonzero polynomial in $w'$ is dominated by its lowest-degree $w'$-term for all $0<w'\le w$, because $w$ is $\lambda$-negligible and the ratio of higher coefficients to the leading one is $\lambda$-moderate.
Hence the predicate holds for all $w'\in(0,w]$.
However, the set $K_t=\{b\in Z : t\|b\|_\infty\le 1,\ \dist_\infty(b,S)\ge t\}$ is closed, bounded, and nonempty ($a\in K_t$), so $|f|$ attains a minimum on $K_t$.
Since the predicate gives points in $K_t$ with $|f(b)|\le w'$ for arbitrarily small $w'>0$, this minimum must be $0$, attained at some $b_*\in K_t\subseteq Z$; then $b_*\in S$, contradicting $\forall\,c\in S:\|c-b_*\|_\infty\ge t>0$.

Thus $a$ has $\lambda$-gap. For any low polynomial $P$, $P(p)$ is $\lambda$-negligible iff $P(a)$ is $\lambda$-negligible (\Cref{lem:cut-arith}(iii)), iff $P(a)=0$ (by $\lambda$-gap), iff $P|_{Y_a}=0$ (by minimality of $Y_a$).
Since $Y_a$ is defined by low equations (\Cref{in:algebraic}(ii)), (ii) implies (i) and (iii) (as well as $\overline{Y_a}=Y_a$, because $a\in\R^n$).
Finally, $\lambda'\ge\lambda$ implies that $\lambda'$-negligibility is stronger than $\lambda$-negligibility, yielding (iv) by evaluating defining equations of $Y_{\lambda'}$ and $Y_{\mathrm{ex}}$.
\end{proof}

We now specialize to the real-imaginary representation of exponential tuples.
For standard $d,s\ge 0$, set $n=2(d+2s)$, let $y\in\R^n$ denote the real and imaginary coordinates of $(U,z,V)\in\C^d\times\C^s\times\C^s$, and let $\pi:\C^n\to\C^{d+2s}$ be the fixed $\C$-linear map sending each real-imaginary pair $(u,v)$ to $u+\ii v$.
On the open set where all $U_i,V_j\ne 0$, write
\[
  \omega = \Bigl(\frac{\dd U}{U},\ \dd z - \frac{\dd V}{V}\Bigr),
  \qquad
  \cL = (\RePart\pi^*\omega,\ \ImPart\pi^*\omega),
\]
where $\cL$ is a $2(d+s)\times n$ matrix of real rational functions (complexified by the same formulas, with denominators dividing products of real-imaginary norm squares $u^2+v^2$).

\begin{lemma}[Regular graph chart on the exact low locus of a real point]\label{lem:regular-chart}
Let $a\in\R^n$ be a real point with all $U_i(a),V_j(a)\ne 0$, let $Y\subseteq\C^n$ be the complex exact low locus of $a$, and let $X=\overline{\pi(Y)}$.
Then $Y$ is conjugation-invariant, $X$ is the complex exact low locus of $\pi(a)$, and there exist:
\begin{enumerate}
\item[\textup{(i)}] $c=n-\dim Y$ low real-algebraic polynomials $P=(P_1,\dots,P_c)$ that vanish identically on \emph{all} of $Y$, together with a low real-algebraic polynomial $g$ with $g(a)\ne 0$, such that inside $\{g\ne 0\}$ the locus $Y$ is cut out precisely by $P=0$, $DP$ has full row rank $c$ everywhere on $Y\cap\{g\ne 0\}$, and all denominators of $\cL$ are nonvanishing there;
\item[\textup{(ii)}] letting $A=\begin{bmatrix}DP\\ \cL\end{bmatrix}$ and $l=\rk_{\C(Y)}(A)$, a choice of $l$ rows of $A$ (including all $c$ rows of $DP$) and $l$ columns such that the corresponding $l\times l$ block $J$ is invertible at every point of $Y\cap\{g\ne 0\}$ and $\rk A(y)=l$ throughout $Y\cap\{g\ne 0\}$.
\end{enumerate}
Moreover, for any ambient polynomial $f(U,z,V)$ whose restriction to $X$ satisfies $\dd f|_{\ker\omega}=0$ over $\C(X)$ (with $\ker\omega$ taken in $\Der_\C(\C(X),\C(X))$), appending the differentials of $\RePart(f\circ\pi)$ or $\ImPart(f\circ\pi)$ to $A$ preserves real rank $l$ at \emph{every} real point of $Y\cap\{g\ne 0\}$ (without shrinking $\{g\ne 0\}$ for $f$).
\end{lemma}

\begin{proof}
Since $a\in\R^n$, minimality gives $\overline Y=Y$, and \Cref{in:algebraic}(iii) gives that $X=\overline{\pi(Y)}$ is the exact low locus of $\pi(a)$.
By \Cref{in:algebraic}(ii), choose a coordinate transcendence basis $t$ of $Y$ and for each of the $c=n-\dim Y$ remaining coordinates $v$ an irreducible low defining equation $Q_v(t,v)=0$ of the $(t,v)$-projection closure.
Because $\overline Y=Y$, the projection closure is conjugation-invariant, so splitting $Q_v$ into real and imaginary parts gives low real-algebraic polynomials still vanishing on all of $Y$, at least one of which has non-identically-zero $\partial_v$-derivative on $Y$ (since $\partial_v Q_v\not\equiv 0$ in characteristic $0$).
Collecting these $c$ equations yields $P=(P_1,\dots,P_c)$ vanishing on all of $Y$, whose Jacobian block with respect to the $c$ dependent variables is diagonal with determinant $b\not\equiv 0$ on $Y$.

On $\{b\ne 0\}$, the zero locus $\{P=0\}$ is smooth of pure dimension $n-c=\dim Y$, so its irreducible components are pairwise disjoint on $\{b\ne 0\}$ and $Y$ is one of them.
Hence the closure $\overline{\{P=0\}\setminus Y}$ is a low conjugation-invariant closed subset (\Cref{in:algebraic}(ii)) not containing $Y$ (and therefore not containing the low-generic point $a$).
Choose one of its low defining equations nonvanishing at $a$ (replacing it by a nonvanishing real or imaginary part if needed; take $1$ if the closure is empty), and multiply it by $b$ and all denominators of $\cL$ to form $g_0$.
Then $g_0(a)\ne 0$, and on $\{g_0\ne 0\}$ we have $Y=\{P=0\}$ with $\rk DP=c$.
Over $\C(Y)$, extend the $c$ independent rows of $DP$ to a row basis of $A$ of size $l$, choose a nonvanishing $l\times l$ minor $\det J$, clear its low denominators, and multiply its numerator into $g_0$ to obtain $g$.
Since all $(l+1)\times(l+1)$ minors of $A$ vanish generically on $Y$, they vanish throughout $Y\cap\{g\ne 0\}$, giving~(i) and~(ii).

Finally, let $f(U,z,V)$ satisfy $\dd f|_{\ker\omega}=0$ over $\C(X)$.
By linear algebra over $\C(X)$, $\dd f$ is a $\C(X)$-linear combination of the entries of $\omega$.
Pulling back along the dominant map $Y\to X$, $\dd(f\circ\pi)$ is a $\C(Y)$-linear combination of the rows of $\pi^*\omega$, hence of the rows of $\cL$.
Because $\overline Y=Y$, conjugating coefficients of rational functions defines an automorphism of $\C(Y)$ commuting with coordinate derivations and fixing the real matrix $A$.
Applying this conjugation shows that both $\dd(\RePart(f\circ\pi))$ and $\dd(\ImPart(f\circ\pi))$ lie in the $\C(Y)$-row span of $A$ on $T_{\mathrm{gen}}Y=\ker DP$.
Thus every $(l+1)\times(l+1)$ minor of $A$ augmented by $\dd(\RePart(f\circ\pi))$ or $\dd(\ImPart(f\circ\pi))$ vanishes identically on $Y$ (without introducing any extra denominators), hence vanishes at every real point of $Y\cap\{g\ne 0\}$.
\end{proof}

\subsection{Self-contained Sylvester projection for variable-length split-field formulas}\label{sec:sylvester}

The applications in \Cref{sec:path-margin,sec:compact-box} require real semialgebraic formulas of arbitrary internal finite length whose atomic polynomials are \emph{individually} low over distinct number fields (so neither the list length nor the compositum of all coefficient fields is low).
To handle such formulas without invoking low-length CAD, we establish a self-contained Sylvester projection lemma depending only on \Cref{prop:real-gap}.

\begin{proposition}[Sylvester projection, distance gap, and path lifting for split-field formulas]\label{prop:sylvester-proj}
Let $\lambda\ge 1$ be internal.
In standard total variable count, consider any internal finite real-closed-field prenex formula $\Phi$ whose atomic predicates are sign conditions on individually low real-algebraic polynomials (no bound on formula length or joint coefficient field).
\begin{enumerate}
\item[\textup{(i)}] \textup{(Sign-invariant truth on connected base pieces.)}
There exists an internal finite list $\cP_{\mathrm{free}}$ of individually low real-algebraic polynomials in the free variables of $\Phi$ (built by a single uniform internal algorithm, with no bound on list length) such that on every internally connected subset of the free-variable space on which every member of $\cP_{\mathrm{free}}$ has constant sign, the truth value of $\Phi$ is constant.
\item[\textup{(ii)}] \textup{(Distance gap at a real gap point.)}
Let $S\subseteq\R^n$ be defined by such a prenex formula $\Phi$ with standardly many quantified variables, and let $a\in\R^n$ be $\lambda$-moderate with $\lambda$-gap. Then either $a\in\overline S$ (Euclidean closure), or there exists $\tau\in(0,1]$ with $\lambda$-moderate inverse such that $\overline B_\infty(a,\tau)\cap S=\varnothing$.
In particular, if $S$ is closed and contains a point $\lambda$-congruent to $a$, then $a\in S$.
\item[\textup{(iii)}] \textup{(Continuous section through a prescribed fiber point.)}
Let $S\subseteq\R^{\dim A}\times\R\times\R^{\dim y}$ be defined by such a formula in real variables $(A,t,y)$ (single real variable $t$). Let $a\in\R^{\dim A}$ be $\lambda$-moderate with $\lambda$-gap, and let $\rho>0$ be $\lambda$-negligible. If $(a,\rho,y_*)\in S$ (no height bound on $y_*$), then there exists an internal continuous function $\gamma:(0,\rho]\to\R^{\dim y}$ with $\gamma(\rho)=y_*$ and $(a,t,\gamma(t))\in S$ for all $t\in(0,\rho]$.
\item[\textup{(iv)}] \textup{(Extending a negligible-radius witness along a base path to moderate-inverse radius.)}
Let $S\subseteq\R^{\dim B}\times\R\times\R^{\dim y}$ be defined by a quantifier-free Boolean combination of individually low real-algebraic polynomial sign conditions.
There exists an internal finite list $\cA(B)$ of individually low real-algebraic polynomials (depending only on this description of $S$) with the following property:
suppose $(b,\rho,p)\in S$, where $b$ is $\lambda$-moderate with $\lambda$-gap and $\rho>0$ is $\lambda$-negligible, and let $\beta:[0,1]\to\R^{\dim B}$ be an internal continuous path from $b$ to $b'$ such that every $A\in\cA$ has constant sign along $\beta$, $b'$ is $1$-moderate, and every nonzero $A(b')$ has $1$-moderate inverse.
Then for every $\tau\in(0,1]$ with $1/\tau$ being $1$-moderate, there exists an internal continuous path in $S$ from $(b,\rho,p)$ to some $(b',\rho',p')$ with $0<t\le\tau$ throughout, $1/\rho'$ being $1$-moderate, and base parameter tracing $b$, then $\beta$, then $b'$ (allowing pauses at the endpoints).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{One-step Sylvester projection.}
Given an internal finite list $\cF$ of individually low real-algebraic polynomials in $N$ variables with last variable $T$, form the projected list $\mathrm{Proj}_T(\cF)$ by taking:
(a) all coefficients of every $P\in\cF$ as a polynomial in $T$, and
(b) for every pair of positive-formal-degree polynomials among all top-degree truncations (dropping any number $\ge 0$ of leading $T$-terms) of members of $\cF$ and their first $T$-derivatives, all square minors of their Sylvester matrix.
For two specialized nonzero polynomials $f,g$ of actual degrees $e,f'\ge 1$, the Sylvester matrix represents $(r,s)\mapsto rf+sg$ ($\deg r<f'$, $\deg s<e$); dividing out $\gcd(f,g)$ shows its kernel dimension equals $\deg\gcd(f,g)$.
Each output polynomial in $\mathrm{Proj}_T(\cF)$ is individually low: each minor combines at most two input number fields (degree at most the product of the two degrees); if $l\in D$ bounds the total degrees and $H\in D$ bounds the sum of the two affine heights, then a $j\times j$ minor ($j\le 2l$) has degree at most $jl$ and affine logarithmic height at most
\[
  j\bigl(H + 2\log(1+l)\bigr) + \log(j!) + Nj\log(1+l) \in D,
\]
since differentiation adds at most $\log(1+l)$ and expanding a $j\times j$ determinant sums at most $j!(1+l)^{Nj}$ products at archimedean places while non-archimedean places take maxima.
Iterating over standardly many variables keeps every projected polynomial individually low.

\emph{Lifting over a connected base piece or continuous base path.}
Suppose every polynomial in $\mathrm{Proj}_T(\cF)$ has constant sign on an internally connected base set $U$ (or pulled back along a continuous curve $\beta:[0,1]\to\R^{N-1}$).
Then every $P\in\cF$ either vanishes identically or maintains constant actual $T$-degree over $U$.
Using the truncations matching the actual degrees, $\deg\gcd(P,Q)$ is constant for every pair $P,Q\in\cF$ of actual degree $\ge 1$, and $\deg\gcd(P,\partial_T P)$ is constant whenever $\deg_T P\ge 2$; when $\deg_T P=1$, $P$ automatically has a unique simple real root.
Hence every nonvanishing $P\in\cF$ has a constant number of distinct complex roots over $U$.
Locally near any base point, normalizing the nonvanishing leading coefficient to $1$ uniformly bounds all roots, so by passing to convergent subsequences of root tuples the unordered multiset of complex roots varies continuously.
Inside pairwise disjoint small disks around the distinct roots, total multiplicity is locally constant; because the total count of distinct roots is constant, no root can split, and complex conjugation keeps real roots real and nonreal roots nonreal.
Moreover, distinct roots of two polynomials cannot collide locally, and coincident roots cannot separate (which would drop $\deg\gcd$).
Since $\cF$ is internally finite, intersecting finitely many neighborhoods shows that the merged list of ordered real roots of all nonvanishing $P\in\cF$ has constant cardinality, fixed multiplicities, and fixed membership, and each ordered root is a continuous function on $U$.

Consequently, the graphs of these ordered real roots and the open bands between adjacent roots (including outer bands, or the full line when there are no real roots) partition $U\times\R$ into internally connected pieces, each homeomorphic to $U$ or $U\times(0,1)$ and projecting surjectively onto $U$, on which every $P\in\cF$ has constant sign.
Given a point $(u_0,y_0)$ in any piece over a connected $U$ (or over $u_0=\beta(0)$), one defines a continuous section passing through $(u_0,y_0)$ (or lifting $\beta$) while staying inside the same piece by following the unique root on a root graph, fixing the affine ratio between the two bounding roots on a bounded band, fixing the positive distance to the single bounding root on a half-infinite band, or staying constant on the whole line.

\emph{Proof of (i).}
Eliminate the quantified variables of $\Phi$ in reverse order by repeated $\mathrm{Proj}$, yielding $\cP_{\mathrm{free}}$.
Over any connected piece where $\cP_{\mathrm{free}}$ is sign-invariant, lift layer by layer: on each top-level piece all atomic signs and hence the Boolean matrix have constant truth value.
Since every upper piece meets every fiber over its base piece, existential quantifiers correspond to disjunctions and universal quantifiers to conjunctions over pieces, so the truth value of $\Phi$ is constant on the base piece.

\emph{Proof of (ii).}
Apply~(i) to the predicate $\exists\,x\in\R^n:\ x\in S \land \bigwedge_{j=1}^n (-t\le x_j-A_j\le t)$ in free variables $(A,t)$ (moving the quantifiers of $S$ inside $\exists x$ and keeping distance bounds at the innermost matrix).
We obtain a finite list $\cP(A,t)$ of individually low polynomials.
Specialize $A=a$, writing each $P(a,t)=\sum_j P_j(a)t^j$.
For each $P$ with $P(a,t)\not\equiv 0$, let $i(P)$ be the least index with $P_{i(P)}(a)\ne 0$. For $t\in(0,1]$,
\[
  \left|\frac{P(a,t)}{P_{i(P)}(a)\,t^{i(P)}}-1\right| \le t\,(1+\deg P)\max_j\left|\frac{P_j(a)}{P_{i(P)}(a)}\right|.
\]
Let $H\ge 1$ be the maximum of $1$ and all factors $(1+\deg P)\max_j|P_j(a)/P_{i(P)}(a)|$ over the internal finite list.
Since the maximum is attained at some internal index and $a$ has $\lambda$-gap, $H$ is $\lambda$-moderate.
Setting $\tau=(2H)^{-1}\in(0,1]$, $1/\tau$ is $\lambda$-moderate and every $P\in\cP$ has constant sign on $\{a\}\times(0,\tau]$.
By~(i), the predicate is either constantly true on $(0,\tau]$ (giving $a\in\overline S$) or constantly false on $(0,\tau]$ (giving $\overline B_\infty(a,\tau)\cap S=\varnothing$).
Since any $\lambda$-negligible distance is strictly smaller than every $\tau$ with $\lambda$-moderate inverse, the closed-set consequence follows.

\emph{Proof of (iii).}
Apply~(i) to the quantified variables of $S$, then project out all coordinates of $y$ in reverse order to reach a list $\cP(A,t)$ of individually low polynomials.
Since $\rho>0$ is $\lambda$-negligible ($\lambda\ge 1$), we have $\rho<1$ and $\rho(1+\deg P)\max_j|P_j(a)/P_{i(P)}(a)|<1$ for every $P\in\cP$ with $P(a,t)\not\equiv 0$ (because $a$ has $\lambda$-gap).
Thus every member of $\cP$ has constant sign on $\{a\}\times(0,\rho]$.
Lifting $y$ coordinate by coordinate using the continuous section rule through $(a,\rho,y_*)$ yields $\gamma:(0,\rho]\to\R^{\dim y}$ remaining in the same truth-invariant piece, hence in $S$.

\emph{Proof of (iv).}
Project out the coordinates of $y$ in reverse order from the atomic polynomials of $S$ to obtain a list $\cP(B,t)$, and let $\cA(B)$ consist of all $t$-coefficients $P_j(B)$ of all $P\in\cP$.
Along $\beta$, every $A\in\cA$ has constant sign, so the vanishing/nonvanishing of each $P(B,t)$ and its minimal nonzero exponent $i(P)$ are constant along $\beta$.
Define the continuous positive function on $\beta([0,1])$:
\[
  H(B) = \max\Bigl(\{1\}\cup\Bigl\{(1+\deg P)\left|\frac{P_j(B)}{P_{i(P)}(B)}\right| : P\in\cP,\ P(B,t)\not\equiv 0,\ j\Bigr\}\Bigr).
\]
As above, for $0<t\le (2H(B))^{-1}$ every $P(B,t)$ has the same sign as $P_{i(P)}(B)t^{i(P)}$.
Since $H(b)$ is $\lambda$-moderate and $\rho$ is $\lambda$-negligible, we have $\rho<(2H(b))^{-1}$ and $\rho<\tau$.
By hypothesis on $b'$, $H(b')$ is $1$-moderate, so $\rho'=\min(\tau,(2H(b'))^{-1})$ has $1$-moderate inverse.
Set $\sigma = \min\bigl(\rho,\rho',(2\max_{\tau_0\in[0,1]} H(\beta(\tau_0)))^{-1}\bigr)>0$.
Trace the continuous base-and-$t$ path that decreases $t$ from $\rho$ to $\sigma$ at fixed $b$, moves along $\beta$ at fixed $t=\sigma$, and increases $t$ from $\sigma$ to $\rho'$ at fixed $b'$.
Along this entire path, $0<t\le\tau$ and every $P\in\cP$ has constant sign; lifting coordinate by coordinate from $p$ through the $y$-layers gives the required path in $S$.
\end{proof}

\subsection{Cross-level graph arcs, dimension chains, and arbitrary-precision lifting}\label{sec:cross-level}

Fix standard $d,s\ge 0$, $n=2(d+2s)$, and internal nonzero vectors $U_*\in(\C^\times)^d$, $\eta\in(\C^\times)^s$ (not required to be low).
Call a real point $y\in\R^n$ a \emph{graph point} (for $(U_*,\eta)$) if $\pi(y)=(U,z,V)$ satisfies
\begin{equation}\label{eq:graph-eq}
  U = U_*,\qquad V_j = \eta_j e^{z_j} \quad (1\le j\le s).
\end{equation}

\begin{proposition}[Cross-level sign-preserving graph arc and constant transport]\label{prop:cross-level-arc}
Let $p\in\R^n$ be a graph point whose coordinates $U_*,U_*^{-1},z(p),V(p),V(p)^{-1}$ are $1$-moderate.
Let $\lambda,\mu$ be internal reals with $\lambda\ge 1$ and $\mu > \lambda a$ for all $a\in D$ (written $\mu>\lambda D$), and set $\rho=e^{-\mu/4}$.
Suppose $b\in\R^n$ is a graph point with $\lambda$-gap satisfying $\|b-p\|_\infty\le\rho^2$, and let $a\in\R^n$ be a $\mu$-gap real representative of $p$ (not assumed to lie on the graph), with complex exact low locus $Y\subseteq\C^n$ and projection closure $X=\overline{\pi(Y)}$.
Let $\cP$ be any internal finite list of individually low real-algebraic polynomials on $\R^n$ (possibly empty, with no bound on list length or joint coefficient field).

Then there exists an internal continuous arc $c:[0,\rho]\to Y(\R)$ consisting entirely of graph points such that $c(0)=b$, the endpoint $b'=c(\rho)$ is a $\mu$-gap graph point $\mu$-congruent to $p$, and
\[
  \|c(t)-b\|_\infty \le 2t,\qquad \sgn Q(c(t)) = \sgn Q(a) \qquad (0<t\le\rho,\ Q\in\cP).
\]
Furthermore, for every low polynomial $f(U,z,V)$ satisfying $\dd f|_{\ker\omega}=0$ over $\C(X)$, $f\circ\pi$ is constant along $c$; in particular, $f(\pi(b))=0$ implies $f|_X=0$.
\end{proposition}

\begin{proof}
Note that $\rho=e^{-\mu/4}$ is $\lambda$-negligible ($\log(1/\rho)=\mu/4>\lambda D$), $\|a-p\|_\infty$ is $\mu$-negligible, hence $\|a-b\|_\infty\le\rho$, and $a,b$ (together with their $U,V$ inverses) remain $1$-moderate.
Because $b\equiv_\lambda p$, \Cref{prop:real-gap}(iv) gives $b\in Y$.

Apply \Cref{lem:regular-chart} to $a$ and $Y$ to obtain $P=(P_1,\dots,P_c)$ (vanishing on \emph{all} of $Y$), $g$ with $g(a)\ne 0$, $A=\begin{bmatrix}DP\\\cL\end{bmatrix}$, rank $l$, and the $l\times l$ block $J$.
On the ball $\overline B_\infty(b,3\rho)$, define the real-valued map $\Phi_b$ by taking real and imaginary parts of
\[
  \left(\log\frac{U(y)}{U(b)},\ z(y)-z(b)-\log\frac{V(y)}{V(b)}\right),
\]
using the principal branch of $\log$ near $1$ ($\log 1=0$).
Since $U(b)^{-1},V(b)^{-1}$ are $1$-moderate and $\rho$ is $1$-negligible, all ratios lie within $1/2$ of $1$ and all $|z_j(y)-z_j(b)|<1/2$, so $\Phi_b(y)=0$ is equivalent to the graph equations~\eqref{eq:graph-eq} on $\overline B_\infty(b,3\rho)$; in particular $\Phi_b(b)=0$ and $\Phi_b(p)=0$.
Set $G=(P,\Phi_b)$, so $DG=A$, and let $F$ be the $l$ components of $G$ selected by $J$ (including all of $P$).

By $\mu$-gap of $a$ (and clearing low denominators of $\det J$), $|g(a)|$, $|\det J(a)|$, and $|Q(a)|$ for every $Q\in\cP$ with $Q(a)\ne 0$ have $\mu$-moderate inverses.
Let $L\in\mu D$ be the maximum of $\log^+$ of these inverses over the internal finite list, and set
\[
  K = 1 + \lceil 4L/\mu\rceil \in D,\qquad M = K+4 \in D,\qquad N = 16M+4 \in D.
\]
Then $|g(a)|,|\det J(a)|\ge \rho^K$ and $|Q(a)|\ge\rho^K$ whenever $Q(a)\ne 0$.
Replace each $\log(1+v)$ in $\Phi_b$ by its $N$-th Taylor polynomial $T_N(v)=\sum_{j=1}^N (-1)^{j+1}v^j/j$ to obtain $\Phi_{b,N}$.
For $0<t\le\rho$ and $\|y-b\|_\infty\le t$, each argument $v$ satisfies $|v|\le 2t\max(|U_i(b)^{-1}|,|V_j(b)^{-1}|)\le t\rho^{-1/2}\le t^{1/2}$, so the geometric-series remainder yields
\[
  \|\Phi_b(y)-\Phi_{b,N}(y)\|_\infty \le 2 t^{(N+1)/2} = 2 t^{8M+5/2} \le t^{7M+1}.
\]

Consider the real semialgebraic set $S\subseteq\R^n\times\R\times\R^n$ in variables $(B,t,y)$ defined by the conditions (with all rational denominators required to be nonzero):
\begin{equation}\label{eq:cross-S}
\begin{gathered}
  \|y-B\|_\infty\le t,\qquad P(y)=0,\qquad |g(y)|\ge t^K,\qquad |\det J(y)|\ge t^K,\\
  \|\Phi_{B,N}(y)\|_\infty\le t^{7M},\qquad (\sgn Q(a))\,Q(y)\ge t^K \quad (Q\in\cP,\ Q(a)\ne 0).
\end{gathered}
\end{equation}
Clearing denominators in $\Phi_{B,N}$ uses only $N!$ and powers of real-imaginary norm squares up to degree $N$; since $K,M,N\in D$, $\log(N!)\le N\log(N+1)\in D$, and $a$ enters only through the signs $\pm 1$, every atomic polynomial in~\eqref{eq:cross-S} is individually low.
At $(B,t,y)=(b,\rho,a)$, we have $P(a)=0$, $\|a-b\|_\infty\le\rho$, and $\Phi_b(a)=\Phi_b(a)-\Phi_b(p)$ is $\mu$-negligible (as $D\Phi_b$ is $1$-moderate on the ball), while $\rho^{7M+1}$ has $\mu$-moderate inverse; hence $\|\Phi_{b,N}(a)\|_\infty\le \|\Phi_b(a)\|_\infty+\rho^{7M+1}\le\rho^{7M}$, so $(b,\rho,a)\in S$.

We now apply \Cref{prop:sylvester-proj}(iii) with explicit parameter correspondence: precision parameter $\lambda$, variables $(A,t,y)$ taken as $(B,t,y)$, base parameter tuple $a\in\R^{\dim A}$ taken as $b\in\R^n$ ($\lambda$-moderate with $\lambda$-gap), radius $\rho=e^{-\mu/4}$ ($\lambda$-negligible), fiber endpoint $y_*\in\R^{\dim y}$ taken as $a\in\R^n$, and semialgebraic set $S\subseteq\R^n\times\R\times\R^n$ defined by~\eqref{eq:cross-S}.
This produces an internal continuous curve $\gamma:(0,\rho]\to\R^n$ with $\gamma(\rho)=a$ and $(b,t,\gamma(t))\in S$ for all $t\in(0,\rho]$.
Extending by $\gamma(0)=b$ gives a continuous curve on $[0,\rho]$ (since $\|\gamma(t)-b\|_\infty\le t$).

On $\overline B_\infty(b,3\rho)$, the first derivatives of $g$ and every $Q\in\cP$, the entries and cofactors of $A$, and $D^2G$ have a common $1$-moderate upper bound (attained at an internal index over the finite list $\cP$), hence including standard dimensional factors are bounded by $\rho^{-1}\le t^{-1}$.
For every $t\in(0,\rho]$, \eqref{eq:cross-S} and Cramer's rule give at $\gamma(t)$:
\[
  \|J(\gamma(t))^{-1}\| \le t^{-K-1} \le t^{-M},
  \qquad
  \|F(\gamma(t))\|_\infty \le \|\Phi_{b,N}(\gamma(t))\|_\infty + t^{7M+1} \le 2t^{7M} \le t^{6M},
\]
and $\|D^2F\|\le t^{-1}\le t^{-M}$ on $B_t=\overline B_\infty(\gamma(t),t^{4M})\subset\overline B_\infty(b,3\rho)$.
On $B_t$, $g$ and each $Q\in\cP$ vary by at most $t^{4M-1}<t^K$, so $g$ never vanishes on $B_t$ and every $Q$ with $Q(a)\ne 0$ keeps the sign of $Q(a)$ throughout $B_t$.
In particular, whenever $x\in\operatorname{int}(B_t)$ satisfies $F(x)=0$, we have $P(x)=0$ and $g(x)\ne 0$, hence $x\in Y\cap\{g\ne 0\}$, so \Cref{lem:regular-chart} guarantees $\rk DG(x)=l$ and $\rk D(G,\RePart(f\circ\pi))(x)=\rk D(G,\ImPart(f\circ\pi))(x)=l$ for every $f$ with $\dd f|_{\ker\omega}=0$ over $\C(X)$.

Finally, we check the endpoint hypothesis $G(\gamma(0))=0$ of \Cref{lem:arc-correct}: at $\gamma(0)=b$, $\Phi_b(b)=0$ holds by definition, and since $b\in Y$ and $P$ vanishes identically on \emph{all} of $Y$ (\Cref{lem:regular-chart}(i), regardless of whether $g(b)=0$), we have $P(b)=0$, whence $G(b)=0$.
Applying \Cref{lem:arc-correct} (with the selected-column coordinate embedding denoted by $E:\R^l\to\R^n$ so that $DF(\gamma(t))E = J(\gamma(t))$) yields a continuous arc $c:[0,\rho]\to\R^n$ with $c(0)=b$, $G(c(t))=0$ (so $c(t)$ is a graph point and $P(c(t))=0$; for $t>0$ also $g(c(t))\ne 0$, so $c(t)\in Y(\R)$, and $b\in Y(\R)$ already), $\|c(t)-\gamma(t)\|_\infty\le 2t^{-M}\|F(\gamma(t))\|_\infty\le 2t^{5M}<t^{4M}$ (hence $\|c(t)-b\|_\infty\le t+t^{4M}\le 2t$), and all $f\circ\pi$ constant along $c$.
For $Q\in\cP$, if $Q(a)\ne 0$ then $c(t)\in B_t$ gives $\sgn Q(c(t))=\sgn Q(a)$ for $0<t\le\rho$; if $Q(a)=0$, then $Q|_Y\equiv 0$ by $\mu$-gap, so $Q(c(t))=0$ for all $t$.
At $t=\rho$, \Cref{lem:arc-correct} uses the \emph{actual} residual: $\|b'-a\|_\infty\le 2\rho^{-M}\|F(a)\|_\infty\le 2\rho^{-M}\|\Phi_b(a)\|_\infty$, which is $\mu$-negligible because $\rho^{-M}$ is $\mu$-moderate ($M\in D$) and $\Phi_b(a)$ is $\mu$-negligible.
Hence $b'\equiv_\mu p$ lies on $Y$, so $b'$ has $\mu$-gap (\Cref{prop:real-gap}(iii)) and exact low locus $Y$.
If $f(\pi(b))=0$, constancy gives $f(\pi(b'))=0$, hence $f|_X=0$ since $X$ is the exact low locus of $\pi(b')$.
(When $l=0$ or $n=0$, empty determinants are $1$ and empty norms are $0$, and the same argument applies.)
\end{proof}

\begin{theorem}[Arbitrary-precision graph refinement, dimension chain, and closed-constraint paths]\label{thm:refinement-engine}
Let $p\in\R^n$ ($n=2(d+2s)$) be a graph point for $(U_*,\eta)$ with $U_*^{\pm 1},z(p),V(p)^{\pm 1}$ all $1$-moderate.
Suppose there exists a $1$-gap graph point $a_{\mathrm{init}}\in\R^n$ with $a_{\mathrm{init}}\equiv_1 p$.
\begin{enumerate}
\item[\textup{(i)}] \textup{(Arbitrary-precision real gap graph points.)}
For \emph{every} internal real $\Lambda\ge 1$, there exists a $\Lambda$-gap graph point $p_\Lambda\in\R^n$ with $p_\Lambda\equiv_\Lambda p$. In particular, for every low polynomial $f$ (in real-imaginary coordinates, possibly with complex algebraic coefficients), $f(p_\Lambda)=0$ if and only if $f(p)$ is $\Lambda$-negligible.
\item[\textup{(ii)}] \textup{(Finite dimension chain with constant transport.)}
For any internal $\Lambda\ge 1$, letting $Y_1\subseteq Y_\Lambda\subseteq Y_{\mathrm{ex}}$ be the complex exact low loci of $a_{\mathrm{init}}$, $p_\Lambda$, and $p$, there is a nested chain $Y_1=Y^{(0)}\subsetneq Y^{(1)}\subsetneq\cdots\subsetneq Y^{(m)}$ of irreducible low closed varieties with at most $n$ strict inclusions ($0\le m\le n$) ending at $Y^{(m)}=Y_\Lambda$ (and likewise one ending at $Y^{(m)}=Y_{\mathrm{ex}}$).
Letting $X_0\subseteq X_1\subseteq\cdots\subseteq X_m$ be the closures of their $\pi$-projections intersected with the open set $\{U_\iota,V_j\ne 0\}$, $X_0$ is the $g=0$ complex residue low locus of $\pi(p)$ (restricted to $\{U_\iota,V_j\ne 0\}$), $X_m$ is the $\Lambda$-residue (resp.\ exact) complex low locus of $\pi(p)$ (similarly restricted), and every step $X_i\subseteq X_{i+1}$ satisfies: for every low polynomial $f(U,z,V)$,
\[
  f|_{X_i}=0\quad\text{and}\quad \dd f|_{\ker\omega}=0 \text{ on } \C(X_{i+1})
  \quad\Longrightarrow\quad f|_{X_{i+1}}=0.
\]
\item[\textup{(iii)}] \textup{(Paths back to $p$ preserving closed constraints and monotone signs.)}
Let $\lambda\ge 1$ be internal, and let $a_0\in\R^n$ be \emph{any} $\lambda$-gap graph point with $a_0\equiv_\lambda p$.
Given any internal finite family of \emph{closed} real semialgebraic subsets of $\R^n$ containing $p$---each defined by a prenex formula with at most a standard number $k$ of quantified real variables and individually low real-algebraic atomic polynomials---and any internal finite list $\cQ$ of individually low real-algebraic polynomials, there exists an internal continuous path $c:[0,1]\to\R^n$ from $p$ to $a_0$ such that:
  \begin{itemize}
  \item $c(t)$ lies on the graph~\eqref{eq:graph-eq}, on the complex exact low locus of $p$, and inside every specified closed set for all $t\in[0,1]$ (in particular, every low complex polynomial vanishing at $p$ vanishes along $c$);
  \item $\max_{0\le t\le 1}\|c(t)-p\|_\infty$ is $\lambda$-negligible;
  \item for every $Q\in\cQ$, $\sgn Q(c(t))$ can only stay equal to $\sgn Q(p)$ or become $0$, and once $0$ remains $0$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
We establish~(iii) first, and simultaneously obtain the step-by-step climbing mechanism yielding~(i) and~(ii).

\emph{Proof of (iii) and the climbing step.}
Apply the uniform internal projection algorithm of \Cref{prop:sylvester-proj}(i) to every given closed-set formula, and merge all resulting free-variable lists with $\cQ$ into a single internal finite list $\cP$ of individually low real-algebraic polynomials.
We construct a path from $a_0$ to $p$ in at most $n$ stages, tracking a current precision $\nu\ge\lambda$ and a $\nu$-gap graph point $a\equiv_\nu p$ with complex exact low locus $Y\subseteq Y_{\mathrm{ex}}$ (starting at $\nu=\lambda$, $a=a_0$).
At each stage, take $P,g,J,l$ from \Cref{lem:regular-chart} at $a,Y$, define $\Phi_a$ and $G=(P,\Phi_a)$ on a ball around $a$ of $1$-moderate inverse radius where $\Phi_a=0$ equals the graph equations, and let $F$ be the $l$ components of $G$ selected by $J$ (containing all of $P$).
On a shrunk ball around $a$ of $\nu$-moderate inverse radius, $g\ne 0$, $J(a)^{-1}$ and the first two derivatives of $G$ are bounded by a $\nu$-moderate $M\ge 1$, and $F=0$ implies $y\in Y\cap\{g\ne 0\}$ and $\rk DG=l$.

If $p=a$, terminate. Otherwise set $R=8M^2\|p-a\|_\infty$, which is $\nu$-negligible and hence lies inside our shrunk ball (and satisfies $R\le(4M^2)^{-1}$).
For each $t\in[0,1]$, set $x_t=a+t(p-a)$ (so $\|x_t-a\|_\infty\le R/(8M^2)$) and apply \Cref{lem:reselect} to obtain $b_t\in B(a,R)$ with $G(b_t)=0$, $b_t-x_t$ supported on the selected columns $E$, and $\|b_t-x_t\|_\infty\le 2M\|F(x_t)\|_\infty$.
We verify uniqueness and continuity of $t\mapsto b_t$: if $v,w\in B(a,R)$ both satisfy $F(v)=F(w)=0$, decompose $v-w = Eh_1 + E^\perp h_2$ into selected and unselected columns.
Integrating $DF$ along the segment $[w,v]$ gives
\begin{align*}
  0 = F(v)-F(w) = J(a)h_1
  &+ \int_0^1\bigl(DF(w+\tau_0(v-w))-DF(a)\bigr)Eh_1\,\dd\tau_0\\
  &+ \int_0^1 DF(w+\tau_0(v-w))E^\perp h_2\,\dd\tau_0.
\end{align*}
Multiplying on the left by $J(a)^{-1}$ and using $M^2 R\le 1/4$ gives $\|h_1\|_\infty \le \frac{1}{4}\|h_1\|_\infty + M^2\|h_2\|_\infty$, so $h_1$ is uniquely and Lipschitz-continuously determined by $h_2$.
Hence $t\mapsto b_t$ is a continuous graph path in $Y(\R)$ from $b_0=a$ to $b=b_1$, with $\|b_t-a\|_\infty\le R$ (hence $\|b_t-p\|_\infty\le R+\|a-p\|_\infty$, which is $\nu$-negligible).
Since $b_t\in Y$ and $b_t\equiv_\nu a$, every $Q\in\cP$ has constant sign along $b_t$ (zero on all of $Y$ if $Q(a)=0$, or nonvanishing of constant sign by $\nu$-gap and $\nu$-congruence).

If $p\in Y$, then $G(p)=0$ and uniqueness gives $b=p$, terminating the climb.
Otherwise $p\notin Y$; since $g(a)^{-1}$ is $\nu$-moderate, $g(p)\ne 0$, forcing $P(p)\ne 0$.
Set
\[
  \delta = \|P(p)\|_\infty > 0,\qquad \mu = -\log\delta > \nu D,\qquad \rho = e^{-\mu/4}.
\]
Because $\Phi_a(p)=0$, we have $\|b-p\|_\infty\le 2M\|F(p)\|_\infty = 2M\delta \le \rho^2$ (since $\log(2M)\in\nu D<\mu/2$).
By \Cref{prop:real-gap}(iii), $b$ has $\nu$-gap and locus $Y$.
Pick a $\mu$-gap real representative $a^*$ of $p$ (\Cref{prop:real-gap}), with locus $Y'$.
Then $Y\subseteq Y'$, and the component of $P(p)$ of modulus $\delta$ has $\mu$-moderate inverse, so $P(a^*)\ne 0$ and therefore $Y\subsetneq Y'$, strictly increasing $\dim Y$.
Apply \Cref{prop:cross-level-arc} to $(\nu,\mu,b,a^*,\cP)$ to obtain a continuous graph path in $Y'(\R)$ from $b$ to a $\mu$-gap graph point $a'\equiv_\mu p$ of locus $Y'$, lying within $2\rho$ of $b$ (hence within $2\rho+\rho^2$ of $p$, still $\nu$-negligible), with $\sgn Q$ constant and equal to $\sgn Q(a^*)$ on $(0,\rho]$ for every $Q\in\cP$.
Replace $(\nu,a,Y)$ by $(\mu,a',Y')$ and repeat.

Since $\dim Y$ increases strictly at each cross-level step and $n$ is standard, the climb stops at $p$ after at most $n$ stages.
Concatenating all segments, reversing time from $p$ to $a_0$, and reparameterizing linearly to $[0,1]$ (taking the constant path $c\equiv p$ when $p=a_0$) yields an internal continuous graph path $c:[0,1]\to Y_{\mathrm{ex}}(\R)$ whose maximum distance to $p$ is $\lambda$-negligible.
Walking backward from $p$ to $a_0$, every same-level segment is connected and $\cP$-sign-invariant, so each specified closed set contains it once it contains its starting point (\Cref{prop:sylvester-proj}(i)).
Every reversed cross-level segment is connected and $\cP$-sign-invariant after deleting its final endpoint $b$, so it lies in each closed set up to $b$, and \emph{closedness} forces $b$ to belong as well; likewise, for every $Q\in\cQ$, $\sgn Q$ can only transition from nonzero to zero upon reaching $b$ (and thereafter $Q$ vanishes on the smaller locus $Y$, remaining $0$). This proves~(iii).

\emph{Proof of (i) and (ii).}
For~(i), fix $\Lambda\ge 1$ and run the same climbing procedure from $\nu=1, a=a_{\mathrm{init}}$ (taking $\cP=\varnothing$), stopping immediately if $p\in Y$ (then $p$ itself has $\nu$-gap, hence $\Lambda$-gap, so set $p_\Lambda=p$) or if $\mu>\Lambda D$ (then $\mu/2>\Lambda D$, so $b$ satisfies $\|b-p\|_\infty\le e^{-\mu/2}$, which is $\Lambda$-negligible, and has $\nu$-gap hence $\Lambda$-gap, so set $p_\Lambda=b$).
Otherwise $\mu\in\Lambda D$; the cross-level step yields $a'$ with strictly larger locus $Y'$. If $\mu\ge\Lambda$, then $\mu\in\Lambda D$ implies $\mu D=\Lambda D$, so $a'$ already has $\Lambda$-gap and $a'\equiv_\Lambda p$, and we stop with $p_\Lambda=a'$.
If $\mu<\Lambda$, we continue from $(\mu,a')$; termination in at most $n$ steps yields $p_\Lambda$ and the equivalence in~(i) follows from \Cref{prop:real-gap}(ii).

For~(ii), record the sequence of distinct loci $Y_1=Y^{(0)}\subsetneq Y^{(1)}\subsetneq\cdots\subsetneq Y^{(m)}$ ($0\le m\le n$) visited by this climb up to $Y_\Lambda$ (or all the way to $Y_{\mathrm{ex}}$ when stopping only at $p\in Y$).
At each step, $b\in Y^{(i)}$ and the cross-level arc from $b$ to $a'\in Y^{(i+1)}$ given by \Cref{prop:cross-level-arc} transports every low polynomial $f(U,z,V)$ with $f|_{X_i}=0$ and $\dd f|_{\ker\omega}=0$ on $\C(X_{i+1})$ to $f|_{X_{i+1}}=0$.
Because $\pi$ is a fixed $\Q(\ii)$-linear map, $\pi(a_{\mathrm{init}})$ (resp.\ $\pi(p_\Lambda)$) has $1$-gap (resp.\ $\Lambda$-gap) by \Cref{lem:cut-arith}(v), so by \Cref{lem:regular-chart} the closures $\overline{\pi(Y_1)}$, $\overline{\pi(Y_\Lambda)}$, and $\overline{\pi(Y_{\mathrm{ex}})}$ are precisely the $g=0$ residue, $\Lambda$-residue, and exact complex low loci of $\pi(p)$.
Since every point along the climb is $1$-congruent to $p$, all $U,V$ coordinates are nonvanishing at each representative, so intersecting each $\overline{\pi(Y^{(i)})}$ with the open set $\{U_\iota,V_j\ne 0\}$ produces nonempty low dense open subvarieties preserving the transport property.
\end{proof}

\subsection{Sign-preserving paths to \texorpdfstring{$1$}{1}-moderate inverse margins}\label{sec:sign-margin-model}

\begin{proposition}[Moving nonzero polynomial values to $1$-moderate inverses inside a sign type]\label{prop:sign-margin-model}
Let $p\in\R^n$ ($n=2(d+2s)$) be a graph point for $(U_*,\eta)$ with $U_*^{\pm 1},z(p),V(p)^{\pm 1}$ all $1$-moderate, and assume there exists a $1$-gap graph point $1$-congruent to $p$ ($p$ itself need not have gap).
Let $\cQ$ be any internal finite list of individually low real-algebraic polynomials on $\R^n$ (arbitrary length and separate coefficient fields), and let $r\in(0,1]$ be an internal real number with $1$-moderate inverse.

Then there exists an internal continuous path $c:[0,1]\to\R^n$ from $p$ to some point $p'$ lying entirely on the graph~\eqref{eq:graph-eq} and on the complex exact low locus $Y$ of $p$, with $\|c(\sigma)-p\|_\infty\le r$ for all $\sigma\in[0,1]$, such that
\[
  \sgn Q(c(\sigma)) = \sgn Q(p) \quad (\sigma\in[0,1],\ Q\in\cQ),
  \qquad
  Q(p)\ne 0 \implies |Q(p')|^{-1} \text{ is } 1\text{-moderate}.
\]
\end{proposition}

\begin{proof}
We proceed by external induction on $\dim Y\le n=2(d+2s)$.
If $p$ already has $1$-gap, the constant path $c(\sigma)\equiv p$ works.
Suppose $p$ does not have $1$-gap.

\emph{Step 1: Finding a strictly lower-dimensional gap center.}
Starting from $\lambda=1$, as long as $p$ lacks $\lambda$-gap, apply \Cref{thm:refinement-engine}(i) to get a $\lambda$-gap graph point $a\equiv_\lambda p$; then $Y_a\subsetneq Y$ (since $p\notin Y_a$).
Take $P_a,g_a,J_a$ from \Cref{lem:regular-chart} at $a,Y_a$, so $g_a(p)\ne 0$ and $\delta=\|P_a(p)\|_\infty>0$ is $\lambda$-negligible; set $\mu=-\log\delta>\lambda D$ and $\rho=e^{-\mu/4}$.
Applying \Cref{lem:reselect} to $(P_a,\Phi_a)$ at $a$ with $x=p$ (just as in \Cref{thm:refinement-engine}) produces a $\lambda$-gap graph point $b\in Y_a$ with $\|b-p\|_\infty\le\rho^2$.
Since $P_a(p)$ has a component of modulus $\delta$ (whose inverse is $\mu$-moderate), the $\mu$-gap representative locus of $p$ strictly contains $Y_a$.
If $p$ still lacks $\mu$-gap, replace $\lambda$ by $\mu$ and repeat.
Because the locus dimension increases strictly at most $\dim Y$ times, the last iteration produces internal $\lambda\ge 1$, $\mu>\lambda D$, $\rho=e^{-\mu/4}$, and a $\lambda$-gap graph point $b$ such that $p$ has $\mu$-gap, $\|b-p\|_\infty\le\rho^2$, and $\dim Y_b < \dim Y$.
(In particular, when $\dim Y=0$, $p$ already has $1$-gap.)

\emph{Step 2: Reducing to the lower-dimensional center via \Cref{prop:sylvester-proj}(iv).}
Apply \Cref{lem:regular-chart} to $p$ and $Y$ to obtain $P,g,J,l$, and define $G=(P,\Phi_p)$ and $F$ (the $l$ components of $G$ selected by $J$, containing $P$).
Choose $R\in(0,r/2]$ with $1$-moderate inverse such that for any two points $y_1,y_2\in\overline B_\infty(p,R)$, all ratios $U_i(y_1)/U_i(y_2)$ and $V_j(y_1)/V_j(y_2)$ lie within $1/4$ of $1$ and $|z_j(y_1)-z_j(y_2)|<1/4$.
Then for every graph point $B\in\overline B_\infty(p,R)$ and every $y\in\overline B_\infty(p,R)$, we have $\Phi_B(y)=\Phi_p(y)$: indeed, $U(B)=U(p)$, $V_j(B)=V_j(p)e^{z_j(B)-z_j(p)}$ with $|z_j(B)-z_j(p)|<1/4<\pi$ and $|V_j(y)/V_j(p)-1|<1/4$, so no $2\pi\ii$ branch jump occurs in the principal logarithm, whence $z_j(y)-z_j(B)-\log(V_j(y)/V_j(B))=z_j(y)-z_j(p)-\log(V_j(y)/V_j(p))$.

On $\overline B_\infty(p,R)$, the first derivatives of $g$ and every $Q\in\cQ$, the first and second derivatives of $G$, and the adjugate (cofactor) matrix of $J$ admit a common $1$-moderate upper bound (attained at an internal index over $\cQ$).
Because $p$ has $\mu$-gap, $|g(p)|$, $|\det J(p)|$, and $|Q(p)|$ for all $Q\in\cQ$ with $Q(p)\ne 0$ have $\mu$-moderate inverses; let $L\in\mu D$ be the maximum of their $\log^+$ inverses and set $K=1+\lceil 4L/\mu\rceil\in D$, $M=K+4\in D$, $N=16M+4\in D$.
Construct the Taylor truncation $\Phi_{B,N}$ of order $N$.
Choose $\tau\in(0,\min(R/8,1/16)]$ with $1$-moderate inverse so small that $\tau^{-1}$ dominates the common derivative/adjugate bound (including standard dimensional factors) and $\tau^{-1/2}\ge 2\max(|U_i(B)^{-1}|,|V_j(B)^{-1}|)$ on $\overline B_\infty(p,R)$.
Then for any $B,y\in\overline B_\infty(p,R)$ with $\|y-B\|_\infty\le t\le\tau$, each logarithm argument satisfies $|v|\le t^{1/2}$, and since $K\ge 1$ gives $M\ge 5$ and $t\le 1/16$,
\[
  \|\Phi_{B,N}(y)-\Phi_B(y)\|_\infty \le 2 t^{(N+1)/2} = 2 t^{8M+5/2} \le t^{7M+1}.
\]

Define $S\subseteq\R^n\times\R\times\R^n$ in variables $(B,t,y)$ by requiring $t>0$ together with~\eqref{eq:cross-S} (replacing $\cP$ by $\cQ$ and $\sgn Q(a)$ by $\sgn Q(p)$).
Each atomic polynomial is individually low, and $(b,\rho,p)\in S$ because $b,p$ are graph points with $\|b-p\|_\infty\le\rho^2\le\rho$, $\Phi_b(p)=\Phi_p(p)=0$, and $P(p)=0$.
Let $\cA(B)$ be the polynomial list produced by \Cref{prop:sylvester-proj}(iv) for $S$.
Since $\dim Y_b<\dim Y$ and $b\equiv_1 p$ shares the initial $1$-gap graph point, apply the induction hypothesis to $b$, $\cA$, and radius $R/4$: this produces a graph path $\beta:[0,1]\to\overline B_\infty(b,R/4)$ from $b$ to a $1$-moderate graph point $b'$ along which every $A\in\cA$ has constant sign and every nonzero $A(b')$ has $1$-moderate inverse.
By \Cref{prop:sylvester-proj}(iv) with upper bound $\tau$, we obtain an internal continuous path $(B_\sigma,t_\sigma,y_\sigma)$ ($\sigma\in[0,1]$) in $S$ from $(b,\rho,p)$ to some $(b',\rho',p_1)$ with $0<t_\sigma\le\tau$, $1/\rho'$ being $1$-moderate, and $B_\sigma\in\beta([0,1])$ (hence a graph point).
For every $\sigma\in[0,1]$, $\|B_\sigma-p\|_\infty\le R/4+\rho^2<R/2$ and $\|y_\sigma-B_\sigma\|_\infty\le t_\sigma\le R/8$, so $\overline B_\infty(y_\sigma,t_\sigma^{4M})\subset\overline B_\infty(p,R)$.

\emph{Step 3: Pointwise correction to a true graph path.}
At each $\sigma\in[0,1]$, write $t=t_\sigma\le 1/16$.
Since $B_\sigma$ is a graph point in $\overline B_\infty(p,R)$, we have $\Phi_{B_\sigma}=\Phi_p$, whence
\[
  \|F(y_\sigma)\|_\infty \le t^{7M}+t^{7M+1} \le 2t^{7M} \le t^{6M},
  \qquad
  \|J(y_\sigma)^{-1}\| \le t^{-K-1} \le t^{-M}.
\]
On $\overline B_\infty(y_\sigma,t^{4M})$, $g$ and each $Q\in\cQ$ vary by at most $t^{-1}t^{4M}=t^{4M-1}<t^K/2$ (as $4M-1=4K+15$ and $t\le 1/16$), so $g\ne 0$ and every $Q$ with $Q(p)\ne 0$ satisfies $(\sgn Q(p))Q>t^K/2>0$.
Let $E:\R^l\to\R^n$ embed the $l$ selected columns; on $\overline B_\infty(0,t^{4M})$, the map $v\mapsto v - J(y_\sigma)^{-1}F(y_\sigma+Ev)$ has derivative norm at most $t^{-M}t^{-1}t^{4M}=t^{3M-1}<1/2$ and first step at most $t^{5M}\le\frac{1}{16}t^{4M}$ (uniformly $<1$), hence converges uniformly in $\sigma\in[0,1]$ to a continuous family $v_\sigma$ with $\|v_\sigma\|_\infty\le 2t^{5M}<t^{4M}$ and $v_0=0$ (as $F(p)=0$; when $l=0$, set $c(\sigma)=y_\sigma$ directly via the zero-rank convention of \Cref{sec:local-correction}).
Set $c(\sigma)=y_\sigma+Ev_\sigma$.
Then $c(0)=p$, $\|c(\sigma)-p\|_\infty<R\le r/2<r$, and at each $\sigma$ the local sheet $\{F=0\}$ near $c(\sigma)$ lies in $Y\cap\{g\ne 0\}$ where $\rk DG=l=\rk DF$, so $G\circ c$ is locally constant on $[0,1]$ and hence identically $G(p)=0$.
Thus $c(\sigma)$ stays on the graph and on $Y$, every $Q\in\cQ$ with $Q(p)=0$ vanishes identically on $Y$, every $Q$ with $Q(p)\ne 0$ maintains $\sgn Q(p)$ along $c$, and at $p'=c(1)$ satisfies $|Q(p')|\ge (\rho')^K/2$, whose inverse is $1$-moderate because $K\in D$ and $1/\rho'$ is $1$-moderate.
\end{proof}

\section{Differential Rank Defect and Small Integer Monomial Projections}\label{sec:diff-proj}

As in \Cref{sec:refinement}, we work throughout this section in an arbitrary countably saturated model $\cM$ of the finite true theory of \Cref{in:algebraic} together with \Cref{sec:alg-analysis}, without invoking \Cref{in:comparison}.
The main goal is to compress a differential rank defect along a chain of irreducible low loci $X_0\subseteq\cdots\subseteq X_m$ down to a small-integer monomial projection $\psi=(U,Bz,V^B)$ whose induced differential forms are generically injective and which transfers logarithmically bounded homogeneous relations from $X_0$ to $X_m$.

Throughout, fix standard dimensions $d,s\ge 0$, set $N=d+s$, and on any nonempty low irreducible locally closed variety $Y$ (in a standard-dimensional affine space) carrying coordinates $U=(U_1,\dots,U_d)$, $z=(z_1,\dots,z_s)$, $V=(V_1,\dots,V_s)$ with all $U_i,V_j$ nonvanishing on $Y$ (and possibly additional coordinates), write $K=\C(Y)$, $T=\Der_\C(K,K)$, and
\[
  \omega = \Bigl(\frac{\dd U}{U},\ \dd z - \frac{\dd V}{V}\Bigr) : T \longrightarrow K^N.
\]
For any internal $\Q$-subspace $R\subseteq\Q^N$ with basis matrix $A$ (rows forming a $\Q$-basis of $R$), write $\rk_Y(R\omega)=\rk_K(A\omega)$ and define the \emph{rank defect}
\[
  \delta_Y(R) = \dim_\Q R - \rk_Y(R\omega).
\]
When $L\subseteq\Q^s$, we write $R_L=\Q^d\times L$ and abbreviate $\delta_Y(L)=\delta_Y(R_L) = d+\dim_\Q L - \rk_Y(R_L\omega)$.

\subsection{Logarithmically bounded and small-equation rank-preserving subspaces}\label{sec:rank-subspaces}

\begin{proposition}[Logarithmically bounded basis and low differential certificates]\label{prop:log-bounded-subspace}
Let $Y$ be a nonempty low irreducible locally closed variety as above, and let $R\subseteq\Q^N$ be an internal $\Q$-subspace admitting a logarithmically bounded rational basis matrix $A$ (i.e.\ numerators and denominators of entries have $\log^+\in D$).
Set $\cD = \ker(A\omega)\subseteq T$ and
\[
  B = \bigl\{b=(p,q)\in R : \dd(q\cdot z)|_{\cD}=0\bigr\}.
\]
Then:
\begin{enumerate}
\item[\textup{(i)}] $B$ admits a $\Q$-basis consisting of logarithmically bounded integer rows;
\item[\textup{(ii)}] $\delta_Y(B) = \delta_Y(R)$;
\item[\textup{(iii)}] for every logarithmically bounded rational row $b=(p,q)\in B$, there exist low rational functions $a_j\in K$ (regular on a low smooth dense open subset of $Y$) such that $\dd(q\cdot z) = \sum_j a_j (A\omega)_j$ as $K$-linear functionals on $T$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $m=\dim_\Q R$, and clear row denominators in $A$ to obtain an integer basis matrix $A'$ of $R$ with $\ker(A'\omega)=\cD$.
Write $x=(0_d,z)$ and $y=(U_1^{-1},\dots,U_d^{-1},V_1,\dots,V_s)$, so $\omega = \dd x - \dd y/y$.
Putting $\widetilde x = A'x$ and $\widetilde y_i = y^{A'_i}$ (viewed solely as elements of $K^\times$, without claiming these powers are low polynomials), logarithmic differentiation gives $\dd\widetilde x - \dd\widetilde y/\widetilde y = A'\omega$.
Applying \Cref{lem:common-const-rows} to $K/\C$ produces the rational row space $\{c\in\Q^m : cA'\in B\}\simeq B$ and yields $\rk_K(B\omega) = \rk_K(A'\omega) - m + \dim_\Q B$, which is~(ii).

By \Cref{in:algebraic}(ii), choose a coordinate transcendence basis $t$ on a low smooth dense open subset of $Y$ and express all coordinate partial derivatives $\partial/\partial t_j$ as low rational functions via implicit differentiation $-\partial_{t_j}P_v/\partial_v P_v$.
In the basis $\partial/\partial t_j$, let $M$ and $J$ be the low rational matrices representing $A\omega$ and $\dd x$, respectively.
Pick a maximal-rank nonzero minor of $M$ as pivot and form a low rational column basis $G$ of $\ker M$ (taking the identity matrix if $\rk M=0$ and the empty matrix if $\ker M=0$).
Shrink to a low smooth dense open subset $O\subseteq Y$ on which all common denominators and the pivot minor are nonvanishing; then $J,M,G,JG$ are regular and low on $O$, and $B=\{b\in R : bJG=0 \text{ in } K\}$.
For any logarithmically bounded $b\in B$, $bJ$ lies in the row space of $M$; expanding $bJ$ against the pivot rows of $M$ via Cramer's rule gives low rational coefficients $a_j$ regular on $O$, proving~(iii).

To construct a logarithmically bounded integer basis of $B$, pick up to $N$ low algebraic column vectors forming a $\C$-basis of $\spn_\C\{\text{columns of }(JG)(q) : q\in O\}$: starting from the empty list, as long as the span is not full, the existence of $q\in O$ and a column of $(JG)(q)$ increasing the rank is a low constructible condition, so \Cref{in:algebraic}(ii) supplies a low sample point $q$ and low column vector.
At most $N$ (standard) steps are needed, so combining the standardly many resulting low fields produces a low matrix $H$ whose columns satisfy $bJG=0 \iff bH=0$ (as $O$ is dense in $Y$).

Write $b=cA$ with $c\in\Q^m$, and let $L\subset\C$ be the number field generated by all entries of $AH$; then $D_L=[L:\Q]\in D$ and all entries of $AH$ have logarithmic height in $D$.
Because $AH$ has standardly many entries, the products of powers (each exponent in $\{0,\dots,D_L-1\}$) of the generators of $L$ form a low finite $\Q$-spanning set $\{\gamma\}$ of $L$ with heights in $D$.
Then $cAH=0$ is equivalent to $c\Tr_{L/\Q}(\gamma AH)=0$ for all $\gamma$ (if some entry $v$ of $cAH$ were nonzero, writing $1/v$ as a $\Q$-combination of the $\gamma$'s would contradict $\Tr_{L/\Q}(1)=D_L\ne 0$).
For any $\alpha\in L$, estimating each archimedean place by $D_L$ times the product of $\max(1,|\sigma(\alpha)|)$ and non-archimedean places by maxima gives $h(\Tr_{L/\Q}(\alpha))\le D_L h(\alpha)+\log D_L\in D$ (without needing the normal closure of $L$ to have low degree).
Selecting at most $m$ linearly independent rational equations from $c\Tr_{L/\Q}(\gamma AH)=0$, solving by rational Gaussian elimination, multiplying on the right by $A$, and clearing row denominators preserves $\log^+\in D$ across standardly many operations, proving~(i).
(Degenerate cases $R=0$, $\dim Y=0$, $N=0$ are covered directly by the empty-matrix conventions.)
\end{proof}

\begin{proposition}[Small-equation rank-preserving subspace]\label{prop:small-eq-subspace}
Let $Y$, $R\subseteq\Q^N$, $\cD=\ker(A\omega)$, and $B$ be as in \Cref{prop:log-bounded-subspace} (with $A$ logarithmically bounded).
Then there exists a rational subspace $S_0\subseteq\Q^N$ defined as the rational left kernel of an integer matrix with at most $N$ columns and \emph{small} entries (absolute values in $D$) such that
\[
  B_0 = R\cap S_0 \subseteq B,\qquad \delta_Y(B_0) = \delta_Y(R).
\]
If $R=\Q^d\times L$, we may take $S_0=\Q^d\times S$ where $S\subseteq\Q^s$ is defined by small integer linear equations.
In particular, if $L\subseteq\Q^s$ admits a $\Q$-basis of \emph{small} integer rows, then $B_0=\Q^d\times L'$ with $L'=L\cap S$ again admits a $\Q$-basis of \emph{small} integer rows, preserves $\delta_Y(L')=\delta_Y(L)$, and satisfies $\dd(q\cdot z)|_{\cD}=0$ (hence $\dd(q\cdot z)|_{\ker\omega}=0$) for every $q\in L'$.
\end{proposition}

\begin{proof}
Set $x=(0_d,z)$ and $y=(U^{-1},V)$ so $\omega=\dd x-\dd y/y$.
Using generic \'etale coordinates (\Cref{in:algebraic}(ii)), represent $A\omega$ as a low rational matrix $M$ over $K=\C(Y)$.
Put $a=\delta_Y(R)=\dim_\Q R - \rk_K M$, and compute a reduced row-echelon basis $c_1,\dots,c_a\in K^{\dim R}$ of the left kernel of $M$ (forming the $a\times a$ identity matrix on $a$ chosen columns).
Every entry of each $c_i$ is a low rational function on $Y$ (computed via standard-size minors).
For every $\delta\in\cD$ and $\partial\in T$, the Cartan identity~\eqref{eq:cartan-omega} applied to $A\omega$ gives $\delta((A\omega)(\partial))-\partial((A\omega)(\delta))=(A\omega)([\delta,\partial])$, whence $(\delta c_i)A\omega=0$.
Because $\delta c_i$ vanishes on the $a$ normalized columns, $\delta c_i=0$ identically.

Let $F_0\subseteq K$ be the subfield generated over $\C$ by all entries of $c_1,\dots,c_a$, together with $U_1,\dots,U_d$ whenever $\Q^d\times\{0\}\subseteq R$.
Since $\cD$ annihilates each $U_i$ when $\Q^d\times\{0\}\subseteq R$, we have $F_0\subseteq\bigcap_{\delta\in\cD}\ker\delta$.
Crucially, $F_0$ is generated over $\C$ by a standard finite list $f$ of low rational functions.

Let $S_0\subseteq\Q^N$ be the monomial algebraic-constant lattice of \Cref{lem:monomial-lattice} applied to $K/F_0$ and $y=(U^{-1},V)$, using all affine coordinates $t_1,\dots,t_\ell$ of $Y$ as generators of $K/F_0$.
We verify that the degree bound $D_{\deg}$ of \Cref{lem:monomial-lattice} lies in $D$.
When $m=\trdeg_{F_0}K=0$, $D_{\deg}=1\in D$.
When $m\ge 1$, fix any $(m-1)$-element subset $g\subseteq\{t_1,\dots,t_\ell\}$ and $1\le j\le N$ such that $(g,y_j)$ is a transcendence basis of $K/F_0$, and set $J=F_0(g,y_j)=\C(f,g,y_j)$.
For each affine coordinate $t_i$, $t_i$ is algebraic over $J$.
On a low dense open subset of $Y$ where all denominators of $f$ are nonvanishing, form the Zariski closure $W_i$ of the image of $(f,g,y_j,t_i)$; by \Cref{in:algebraic}(ii), $W_i$ is a low irreducible closed variety whose projection to the prefix coordinates $(f,g,y_j)$ is generically finite.
Choosing a coordinate transcendence basis $u_{\mathrm{pre}}$ of the prefix projection closure, project $W_i$ onto $(u_{\mathrm{pre}},t_i)$ and take its Zariski closure $V_i\subseteq\A^{|u_{\mathrm{pre}}|+1}$, which is low and irreducible by \Cref{in:algebraic}(i)--(ii).
Since $t_i$ is algebraic over $J$, $\dim V_i = |u_{\mathrm{pre}}|$, so $V_i$ is a proper low closed subvariety and admits a nonzero low defining equation $P(u_{\mathrm{pre}},t_i)=0$ of degree in $D$.
Because the coordinates of $u_{\mathrm{pre}}$ are algebraically independent over $\C$, $P$ has positive degree in $t_i$, whence $[J(t_i):J]\le\deg P\in D$, and multiplying over the standardly many coordinates $t_1,\dots,t_\ell$ yields $[K:J]\in D$.
Taking the maximum over the standardly many choices of $(g,j)$ gives $D_{\deg}\in D$.
By \Cref{lem:monomial-lattice}, $S_0$ is cut out by at most $N$ integer columns with entries bounded in absolute value by $D_{\deg}\in D$.

Next, if $b\in R\cap S_0$ is an integer row, then $y^b$ is algebraic over $F_0\subseteq\bigcap_{\delta\in\cD}\ker\delta$, so every $\delta\in\cD$ annihilates $y^b$; since $b\omega(\delta)=0$, this gives $\delta(b\cdot x)=\delta(y^b)/y^b=0$, proving $R\cap S_0\subseteq B$.

To verify $\delta_Y(R\cap S_0)=\delta_Y(R)$, set $b_i = c_i A\in F_0^N$ ($1\le i\le a$).
We claim each $b_i\in KS_0$.
If $m=0$, then $S_0=\Q^N$ and this is immediate.
If $m\ge 1$, then for every derivation $\partial\in\Der_{F_0}(K,K)$, $b_i\omega(\partial)=0$ and $b_i\in F_0^N$ give $\partial(b_i\cdot x)=\sum_j b_{ij}\partial y_j/y_j$.
For any ordered transcendence basis $w,w_2,\dots,w_m$ of $K/F_0$, put $E=F_0(w_2,\dots,w_m)$, extend $\dd/\dd w$ uniquely to $K$, take the trace $\Tr_{K/E(w)}$, and compare residues at $w=0$ exactly as in Step~2 of \Cref{lem:common-const-rows}: we obtain $b_i\cdot v=0$ for $v_j=\ord_{w=0}\Norm_{K/E(w)}(y_j)$.
The common rational left kernel of all such columns $v$ is precisely $S_0$ (for $b\in\Z^N$, $y^b$ algebraic over $F_0$ yields zero logarithmic derivative and $bv=0$, while $y^b$ transcendental over $F_0$ allows taking $w=y^b$ to get $bv=[K:E(w)]>0$).
Passing to a finite $\Q$-column basis and extending scalars to $K$ shows $b_i\in KS_0$.
Since also $b_i\in KR$, rational linear algebra gives $b_i\in KR\cap KS_0 = K(R\cap S_0)=KB_0$.
Because $b_1,\dots,b_a$ span $\{b\in KR : b\omega=0\}$, restricting $b\mapsto b\omega$ to $KB_0$ preserves the kernel dimension $a$, yielding $\delta_Y(B_0)=\delta_Y(R)$.

Finally, if $R=\Q^d\times L$, then $U_1,\dots,U_d\in F_0$, so $\Q^d\times\{0\}\subseteq S_0$ and $S_0=\Q^d\times S$, where $S$ is cut out by dropping the first $d$ (automatically zero) coordinates of the small defining columns of $S_0$.
If $L$ has a small integer $\Q$-basis, substituting it into these small defining columns, solving by standard-size pivot minors (Cramer's rule), clearing denominators, and multiplying back produces a small integer $\Q$-basis of $L'=L\cap S$ (since smallness $|m|\in D$ is closed under standardly many additions and multiplications).
\end{proof}

\subsection{Monomial projection along a locus chain and gap preservation}\label{sec:monomial-proj}

We now combine \Cref{prop:small-eq-subspace} and \Cref{lem:rank-subvariety} to prove both the abstract locus-chain projection (used in \Cref{sec:cond-q135}) and its gap-preserving strengthening at a $1$-moderate point with an initial $1$-gap graph point (used in \Cref{sec:main-thm}).

\begin{theorem}[Small integer monomial projection along a locus chain]\label{thm:chain-monomial-proj}
Let $d,s\ge 0$ be standard.
Say that a nested inclusion $X_i\subseteq X_{i+1}$ of nonempty low irreducible relatively closed varieties in $\G_m^d\times\A^s\times\G_m^s$ (coordinates $(U,z,V)$) has the \emph{constant-transport property} if for every low complex polynomial $f(U,z,V)$,
\begin{equation}\label{eq:chain-transport}
  f|_{X_i}=0\quad\text{and}\quad \dd f|_{\ker\omega}=0 \text{ on } \C(X_{i+1})
  \quad\Longrightarrow\quad f|_{X_{i+1}}=0.
\end{equation}
\begin{enumerate}
\item[\textup{(i)}] \textup{(Abstract chain compression.)}
Let $X_0\subseteq X_1\subseteq\cdots\subseteq X_m \subseteq \G_m^d\times\A^s\times\G_m^s$ ($m\ge 0$ standard) be a chain of nonempty low irreducible relatively closed varieties such that every step $X_i\subseteq X_{i+1}$ ($0\le i<m$) satisfies~\eqref{eq:chain-transport}.
Given any internal $\Q$-subspace $L\subseteq\Q^s$ admitting a \emph{small} integer $\Q$-basis, there exist a subspace $L_*\subseteq L$ of dimension $h\in\{0,\dots,s\}$ and a full-row-rank \emph{small} integer matrix $B\in\Z^{h\times s}$ (entries having absolute value in $D$) whose rows form a $\Q$-basis of $L_*$ such that:
  \begin{enumerate}
  \item[\textup{(a)}] $\delta_{X_0}(L_*)\ge\delta_{X_m}(L)$ (in particular, if $L=\Q^s$ and $\dim X_m<d+s$, then $\delta_{X_0}(L_*)>0$);
  \item[\textup{(b)}] for every \emph{logarithmically bounded} integer row $q\in L_*$ (in particular, $q=q'B$ for every logarithmically bounded $q'\in\Z^h$), if $q\cdot z$ vanishes identically on $X_0$, then it vanishes identically on $X_m$;
  \item[\textup{(c)}] the relative closure $Z$ of the image of $X_0$ under the low morphism $\psi=(U,Bz,V^B):\G_m^d\times\A^s\times\G_m^s\to\G_m^d\times\A^h\times\G_m^h$ (where $V^B=(\prod_j V_j^{B_{ij}})_{1\le i\le h}$) is low and irreducible, with
  \[
    \dim Z = d + h - \delta_{X_0}(L_*),
  \]
  and in coordinates $(U,\xi,W)$ on $Z$, the tuple $(\dd U/U,\ \dd\xi-\dd W/W)$ is injective on the tangent space at every point of a low smooth dense open subset of $Z$.
  \end{enumerate}
\item[\textup{(ii)}] \textup{(Gap preservation at a graph point with an initial $1$-gap representative.)}
Let $x=(U,z,V)\in\G_m^d\times\A^s\times\G_m^s$ have $U^{\pm 1},z,V^{\pm 1}$ all $1$-moderate, with $V_j=\eta_j e^{z_j}$ ($\eta_j\ne 0$), and assume that the doubled tuple $\widehat x=(U,(z,-z),(V,V^{-1}))$ admits a $1$-congruent real-imaginary $1$-gap graph point (with shift vectors $(\eta,\eta^{-1})$).
Let $X_0$ and $X$ be the $g=0$ complex residue low locus and complex exact low locus of $x$ (intersected with $\G_m^d\times\A^s\times\G_m^s$).
Then for any $L\subseteq\Q^s$ with a small integer $\Q$-basis, there exist $L_*\subseteq L$ and a full-row-rank small integer basis matrix $B\in\Z^{h\times s}$ such that:
  \begin{enumerate}
  \item[\textup{(d)}] $\delta_{X_0}(L_*)=\delta_X(L_*)=\delta_X(L)$, and every logarithmically bounded integer row $q\in L_*$ satisfying $(q\cdot z)|_{X_0}\equiv 0$ also satisfies $(q\cdot z)|_X\equiv 0$;
  \item[\textup{(e)}] the projected point $x_B=(U,Bz,V^B)$ itself has $1$-gap, and its complex exact low locus $Z$ equals $\overline{\psi(X_0)}=\overline{\psi(X)}$ (relative closures in $\G_m^d\times\A^h\times\G_m^h$);
  \item[\textup{(f)}] $\dim Z = d+h-\delta_X(L)$, $x_B$ is a smooth point of $Z$, and $(\dd U/U,\ \dd\xi-\dd W/W)$ is injective on $T_{x_B}Z$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Proof of (i).}
Starting with $L_m=L$, for $i=m,m-1,\dots,1$ apply \Cref{prop:small-eq-subspace} on $X_i$ to $R_{L_i}=\Q^d\times L_i$ to obtain $L_{i-1}\subseteq L_i$ admitting a small integer $\Q$-basis such that
\[
  \delta_{X_i}(L_{i-1}) = \delta_{X_i}(L_i),
  \qquad
  \dd(q\cdot z)|_{\ker\omega}=0 \text{ on } \C(X_i)\quad (q\in L_{i-1}).
\]
Since $\omega$ is regular on $X_i\subseteq\G_m^d\times\A^s\times\G_m^s$, \Cref{lem:rank-subvariety} gives $\rk_{X_{i-1}}(R_{L_{i-1}}\omega)\le \rk_{X_i}(R_{L_{i-1}}\omega)$, so
\[
  \delta_{X_{i-1}}(L_{i-1}) \ge \delta_{X_i}(L_{i-1}) = \delta_{X_i}(L_i).
\]
Now iterate \Cref{prop:small-eq-subspace} on $X_0$ alone starting from $L_0$: each step replaces the current subspace by a sub-subspace with a small integer basis and the same defect $\delta_{X_0}$; after at most $s+1$ steps (standard), the dimension stabilizes at a subspace $L_*\subseteq L_0\subseteq\cdots\subseteq L_m$ satisfying
\[
  \dd(q\cdot z)|_{\ker(R_{L_*}\omega)} = 0 \text{ on } \C(X_0) \qquad (q\in L_*),
\]
together with $\delta_{X_0}(L_*)=\delta_{X_0}(L_0)\ge\delta_{X_m}(L)$.
Let $B\in\Z^{h\times s}$ be a small integer $\Q$-basis matrix of $L_*$ ($h=\dim_\Q L_*$; if $L=\Q^s$ and $\dim X_m<d+s$, then $\rk_{X_m}(\omega)\le\dim X_m<d+s$, so $\delta_{X_m}(\Q^s)>0$, giving~(a)).

For~(b), let $q\in L_*$ be any logarithmically bounded integer row (which includes $q=q'B$ for every logarithmically bounded $q'\in\Z^h$, since $B$ has small entries and $h,s$ are standard).
Then $q\cdot z$ is a low linear polynomial. Since $q\in L_*\subseteq L_{i-1}$, we have $\dd(q\cdot z)|_{\ker\omega}=0$ on every $\C(X_i)$ ($1\le i\le m$).
Repeatedly applying~\eqref{eq:chain-transport} transports $q\cdot z|_{X_0}=0$ to $q\cdot z|_{X_m}=0$.

For~(c), since the entries of $B$ are \emph{small} (absolute value in $D$), $\psi=(U,Bz,V^B)$ is a low morphism on $\G_m^d\times\A^s\times\G_m^s$ (clearing negative powers uses monomials in $V^{-1}$ of low degree).
By \Cref{in:algebraic}(ii), $Z=\overline{\psi(X_0)}$ is low and irreducible.
On $X_0$, write $A$ for the basis matrix of $R_{L_*}=\Q^d\times L_*$ formed by the $d$ discrete unit rows and $B$.
By stability of $L_*$ on $X_0$, every $\delta\in\ker(A\omega)$ annihilates $Bz$ as well as $U$ (since $\dd U/U$ is in $A\omega$), and hence annihilates $V^B$ via $\dd(V^B)/V^B = B\,\dd V/V = B\,\dd z = 0$.
Conversely, every derivation annihilating $\psi=(U,Bz,V^B)$ clearly lies in $\ker(A\omega)$.
Thus $\ker(\dd\psi)=\ker(A\omega)$ on $\C(X_0)$.
In characteristic $0$, the dominant morphism $\psi:X_0\to Z$ induces a surjective differential at the generic point (extend a transcendence basis of $\C(Z)$ to one of $\C(X_0)$ and extend derivations across finite separable extensions), so
\[
  \dim Z = \rk_{X_0}(\dd\psi) = \rk_{X_0}(A\omega) = d + h - \delta_{X_0}(L_*).
\]
Since $A\omega$ is the pullback of $\omega_Z=(\dd U/U,\ \dd\xi-\dd W/W)$ along $\psi$, we get $\rk_Z(\omega_Z)=\rk_{X_0}(A\omega)=\dim Z$, so $\omega_Z$ is generically injective on $Z$.
By \Cref{in:algebraic}(ii), the condition $\rk(\omega_Z)=\dim Z$ cuts out a low smooth dense open subset of $Z$ (including the degenerate case $h=0$).

\emph{Proof of (ii).}
Apply \Cref{thm:refinement-engine}(ii) to the doubled system $\widehat x=(U,(z,-z),(V,V^{-1}))$ to obtain a chain of low irreducible varieties $\widehat X_0\subseteq\widehat X_1\subseteq\cdots\subseteq\widehat X_m$ (in $\G_m^d\times\A^{2s}\times\G_m^{2s}$) from the $g=0$ complex residue low locus of $\widehat x$ to its complex exact low locus, satisfying constant transport~\eqref{eq:chain-transport} for the doubled form $\widehat\omega$.
Every $\widehat X_i$ satisfies the low equations $z^-=-z$ and $V_j V_j^-=1$ (which hold on $\widehat X_m$).
Forgetting $(z^-,V^-)$ therefore induces an isomorphism of each $\widehat X_i$ onto a low irreducible relatively closed subvariety $X_i\subseteq\G_m^d\times\A^s\times\G_m^s$, with $X_0$ and $X_m=X$ equal to the $g=0$ residue and exact low loci of $x$ (by \Cref{in:algebraic}(iii) and \Cref{prop:real-gap}).
Under this isomorphism, $\ker\widehat\omega=\ker\omega$, and every low Laurent polynomial in $(U,z,V,V^{-1})$ (i.e.\ a low ordinary polynomial in $(U,z,V,V^{-1})$) whose differential vanishes on $\ker\omega$ over $\C(X_i)$ transports from $X_{i-1}$ to $X_i$.

We first run the backward descent of~(i) from any subspace $L_{\mathrm{cur}}\subseteq L$ with a small integer basis: for $i=m,\dots,1$ obtain $L_{i-1}\subseteq L_i$ on $X_i$ via \Cref{prop:small-eq-subspace} preserving $\delta_{X_i}$ and satisfying $\dd(q\cdot z)|_{\ker\omega}=0$ on $X_i$ ($q\in L_{i-1}$), arriving at $L_0\subseteq L_{\mathrm{cur}}$ with $\delta_{X_0}(L_0)\ge\delta_X(L_{\mathrm{cur}})$.
Let $B_0$ be any small integer $\Q$-basis matrix of $L_0$ (with entries bounded in absolute value by an integer $H\in D$, $H\ge 1$), and set $\psi_0=(U,B_0 z, V^{B_0})$.
Since $B_0$ has small entries and $U^{\pm 1},z,V^{\pm 1}$ are $1$-moderate, $x_{B_0}=\psi_0(x)$ is $1$-moderate.
We claim that $x_{B_0}$ has $1$-gap and $\overline{\psi_0(X_0)}=\overline{\psi_0(X)}$:
let $P$ be any low polynomial in $d+2\dim L_0$ variables of total degree $l\in D$ such that $P(x_{B_0})$ is $1$-negligible.
Replacing each negative power $V_j^{-1}$ by the inverse coordinate $V_j^-$, the pullback $P\circ\psi_0$ is a low polynomial in $(U,z,V,V^{-1})$: its degree is at most $l(1+sH)\in D$, its coefficient field is unchanged, and multiplying standardly many linear forms at most $l$ times increases $\haff$ by at most a term in $D$ (non-archimedean places do not grow; archimedean places pick up at most $(l+1)^{d+2\dim L_0}(1+sH)^l$).
Moreover, multiplying $P\circ\psi_0$ by $V^e$ (each $e_j=lH\in D$) yields an ordinary low polynomial in $(U,z,V)$ whose value at $x$ is $1$-negligible (as $V^e(x)$ is $1$-moderate), hence vanishes identically on $X_0$; thus $P\circ\psi_0$ vanishes on $X_0$.
For each $i=1,\dots,m$, on $\C(X_i)$ every $\delta\in\ker\omega$ annihilates $U$, $B_0 z$ (as $L_0\subseteq L_{i-1}$), and $V^{B_0}$ (since $\dd(V^{B_0})/V^{B_0}=B_0\,\dd V/V = B_0\,\dd z=0$), hence annihilates $P\circ\psi_0$.
Transporting $P\circ\psi_0$ itself (as a low polynomial on $\widehat X_i$, without differentiating $V^e$) step by step from $\widehat X_0$ to $\widehat X_m$ yields $(P\circ\psi_0)|_X\equiv 0$, hence $P(x_{B_0})=0$.
This proves $1$-gap of $x_{B_0}$.
Moreover, for any low defining equation $P$ of $\overline{\psi_0(X_0)}$, we already have $(P\circ\psi_0)|_{X_0}\equiv 0$, so the exact same step-by-step constant transport gives $(P\circ\psi_0)|_X\equiv 0$; therefore $\overline{\psi_0(X_0)}=\overline{\psi_0(X)}=Z_0$ (the exact low locus of $x_{B_0}$ by \Cref{in:algebraic}(iii)).

Because both $X_0\to Z_0$ and $X\to Z_0$ are dominant and $R_{L_0}\omega$ is the pullback of $\omega_{Z_0}$ along both maps, $\rk_{X_0}(R_{L_0}\omega)=\rk_{Z_0}(\omega_{Z_0})=\rk_X(R_{L_0}\omega)$, whence $\delta_{X_0}(L_0)=\delta_X(L_0)$.
Since $L_0\subseteq L_{\mathrm{cur}}$ implies $\delta_X(L_0)\le\delta_X(L_{\mathrm{cur}})$ (restricting the map $b\mapsto b\omega$ cannot increase kernel dimension), combining with $\delta_{X_0}(L_0)\ge\delta_X(L_{\mathrm{cur}})$ yields
\[
  \delta_{X_0}(L_0) = \delta_X(L_0) = \delta_X(L_{\mathrm{cur}}).
\]

Finally, to ensure injectivity of $\omega_Z$ on $T_{x_B}Z$, iterate an outer loop starting from $L_{\mathrm{cur}}=L$: run the descent above to get $L_0\subseteq L_{\mathrm{cur}}$, then apply \Cref{prop:small-eq-subspace} once more on $X$ to $L_0$ to get $L'\subseteq L_0$ with $\delta_X(L')=\delta_X(L_0)$ and $\dd(q\cdot z)|_{\ker(R_{L_0}\omega)}=0$ on $\C(X)$ ($q\in L'$).
If $\dim L'<\dim L_{\mathrm{cur}}$, set $L_{\mathrm{cur}}=L'$ and repeat.
Since $\dim L_{\mathrm{cur}}\le s$ is standard, after at most $s$ strict drops we reach a fixed point $L_*=L_0=L'$ with small integer basis matrix $B\in\Z^{h\times s}$.
Then $L_*$ satisfies~(d) (the row transport following just as in~(i)(b)) and~(e), and on $\C(X)$ we have $\dd(Bz)|_{\ker(R_{L_*}\omega)}=0$.
Just as in~(i), this gives $\ker(\dd\psi)=\ker(R_{L_*}\omega)$ on $\C(X)$, hence $\dim Z = \rk_X(R_{L_*}\omega) = d+h-\delta_X(L)$ and $\omega_Z$ is generically injective on $Z$.
Because $x_B$ is low-generic on its exact low locus $Z$ (\Cref{in:algebraic}(iii)), $x_B$ lies in the low smooth dense open locus where $\omega_Z$ is injective, proving~(f).
\end{proof}

\section{Kummer Presentation, Initial Real Gap Point, and Base-Layer Short Rows}\label{sec:kummer}

This section is the only place in the paper where the finite-precision comparison theorem (\Cref{in:comparison}, \cite[Theorem~7.6]{OAI}) is invoked.
In all proofs of our main theorems (\Cref{sec:main-thm,sec:path-margin,sec:compact-box}), \Cref{in:comparison} is used only at the single coarse precision scale $g=0$ (i.e.\ $\lambda=1$): first to construct a $1$-gap real-imaginary graph point (\Cref{prop:real-imag-gap-graph}), and second to extract base-layer short integer rows sharing a column-truncated product budget (\Cref{prop:base-shared-rows}).

\subsection{Uniform level-\texorpdfstring{$4$}{4} Kummer direct-sum presentation}\label{sec:kummer-pres}

\begin{proposition}[Uniform Kummer PG presentation in all standard dimensions]\label{prop:kummer-presentation}
There exists a single finite list of true first-order set-theoretic sentences (independent of the dimension $N$) such that in any model $\cM$ of this theory, for every standard integer $N\ge 1$, the following system satisfies all fixed-input and setting-$\mathrm R$ presentation requirements of \Cref{in:comparison}\textup{(iii)}.

On $(\G_m\setminus\{1\})^N$, pull back the Kummer path system $L(v_\nu)^\vee$ along each coordinate projection, take their direct sum, and adjoin a separate Tate summand $\Q(1)$.
Let $\mu_4$ be the set of fourth roots of unity. The level-$4$ base, covering map, and closed affine coordinates on the chart at infinity are
\[
  S = (\G_m\setminus\mu_4)^N,\qquad v_\nu = Z_\nu^4,\qquad
  x = (Z,w,H) \quad\text{with}\quad Z_\nu w_\nu = 1,\quad (1-w_\nu^4)H_\nu = 1.
\]
Standardly many real-algebraic semialgebraic sectors cover all points with $|Z_\nu|\ge 2$ ($1\le\nu\le N$); on each sector and its slightly larger continuation domain, a continuous branch $\ell_\nu = \log Z_\nu$ with $|\ImPart\ell_\nu|<2\pi$ is fixed.
For any point with $|Z_\nu|\ge 2$, one can choose a small sector in which each $\arg Z_\nu$ is within $\pi/4$ of the sector's center angle, with sector half-angle $\pi/3$ and $0<|w_\nu|<3/5$.
In the flat Betti basis (path followed by positive loop; loop line of weight $-2$, endpoint quotient of weight $0$, $F^0=\ker(\text{second de Rham coordinate})$), with $\theta=2\pi\ii$, the comparison matrix and connection on each path block are
\[
  c_\nu = \begin{pmatrix} 1 & 0 \\ 4\ell_\nu & \theta \end{pmatrix},
  \qquad
  \nabla_\nu = \dd + \begin{pmatrix} 0 & 0 \\ -4\,\dd Z_\nu/Z_\nu & 0 \end{pmatrix},
\]
while the separate Tate block has comparison $(\theta)$ and connection $\dd$.
On the subspace of the frame space where $\sigma_\nu = \bigl(\begin{smallmatrix} 1 & 0 \\ L_\nu & T \end{smallmatrix}\bigr)$ and $\sigma_{\mathrm T} = T\ne 0$, the logarithmic differential $\Omega = \sigma^{-1}\nabla\sigma$ has blocks
\begin{equation}\label{eq:kummer-omega}
  \Omega_\nu = \begin{pmatrix} 0 & 0 \\ (\dd L_\nu - 4\,\dd Z_\nu/Z_\nu)/T & \dd T/T \end{pmatrix},
  \qquad
  \Omega_{\mathrm T} = \frac{\dd T}{T}.
\end{equation}
\end{proposition}

\begin{proof}
We first verify a single coordinate $N=1$ in ordinary mathematics (all choices made once).

\emph{Cohomological presentation and relative snc compactification.}
By \Cref{in:comparison}(ii), the Kummer path system $L(v)^\vee\simeq L(v)(1)$ is isomorphic in all three realizations to $H^2(A_v)(2)$ for the smooth affine surface family $A_v=\{(x,y,z)\in\A^2\times\G_m : xy=(z-1)(z-v)\}$ of relative dimension $2$, with unit anchor $\Q(0)$ on a point.
Over $\mathbb P^1_z$, take the projective plane bundle $\mathbb P(\mathcal O(1)\oplus\mathcal O(1)\oplus\mathcal O)$ with fiber coordinates $[X:Y:D]$ over finite $z$ and $[X':Y':D]=[tX:tY:D]$ over $t=1/z$, and define the projective family by
\[
  XY = (z-1)(z-v)D^2, \qquad X'Y' = (1-t)(1-vt)D^2.
\]
Where $X$ or $Y$ is nonzero one eliminates the other; where $X=Y=0$, $D\ne 0$ and $(z-1)(z-v)$ has simple roots ($v\ne 0,1$), and similarly on the $t$-chart, so the family is smooth and projective over $v\in\G_m\setminus\{1\}$.
Removing $D=0$ and $z=0,\infty$ recovers $A_v$. The boundary consists of two disjoint sections $\{D=0, X=0\}$, $\{D=0, Y=0\}$ and two smooth conics at $z=0,\infty$; normalizing the nonzero fiber coordinate at intersections gives relative local coordinates $(D,z)$ or $(D,t)$, so the boundary is relative simple normal crossings.

The relative pair and product pair of \Cref{in:comparison}(ii) furnish explicit rational differential/cone certificates over the function field, which after clearing denominators are recorded on a dense open subset.
At a fixed algebraic basepoint, Betti homology is represented by real-algebraic semialgebraic chains (the positive unit circle in $x$ times the path or loop in $z$, capping the boundary of the former on the two lines $y=0$ by oriented disks), yielding a standard rational basis transformation, integral lattice, weight and Hodge filtrations, graded polarizations, and compatible $2$-adic root description (whose $2$-adic lattice is Galois-stable over a fixed finite-degree number field).
The separate Tate block $\Q(1)$ comes from $H^0(\mathrm{pt})(1)$.

\emph{Level cover, sectors, markings, and canonical extension.}
The map $v=Z^4$ is a connected finite \'etale cover $\G_m\setminus\mu_4\to\G_m\setminus\{1\}$; every closed loop in $Z$ changes $\log v$ by a multiple of $4\theta$, so the Betti lattice is trivialized modulo~$4$.
Compactifying $\G_m\setminus\mu_4$ to $\mathbb P^1$ with boundary $\{0,\infty\}\cup\mu_4$ and taking the chart $w=1/Z$ omitting $w^4=1$ (with $H=(1-w^4)^{-1}$) and then omitting $w=0$ (with $Z=w^{-1}$) gives the stated closed affine embedding, on which $w,H$ are bounded on $|Z|\ge 2$.
For the four center angles $0,\pi/2,\pi,-\pi/2$, take sectors of half-angle $\pi/3$ and $0<|w|<3/5$, with larger continuation sectors of half-angle $5\pi/12$ and $0<|w|<3/4$.
Connect $1$ to $Z$ by the unit circular arc to the center ray followed by a straight segment to $Z$ (staying in a half-plane avoiding $0$); its fourth power gives a relative chain with integral $4\ell$, $|\ImPart\ell|<2\pi$.
Covering the remaining regions near $0$, $\mu_4$, and the compact middle by finitely many real-algebraic sectors/disks (with fixed polygonal paths avoiding $0$) gives standard finite semialgebraic Betti topology and constant integer transition matrices.
Horizontality gives $\nabla_\nu = \dd - (\dd c_\nu)c_\nu^{-1}$, with nilpotent logarithmic residues at $0,\infty$ and no poles at $\mu_4$; subtracting the logarithmic terms yields constant frames (canonical extension) and constant $F^0$, and substituting $\sigma_\nu$ into $\sigma^{-1}\nabla\sigma$ gives~\eqref{eq:kummer-omega}.

\emph{Uniformity in $N$.}
Taking $N$-fold products of the single-coordinate cover, compactification, and charts preserves smoothness, connectedness, and simple normal crossings.
Pulling back the single-coordinate PG presentation along each projection and taking direct sums with $\Q(1)$ is carried out by a single fixed finite algorithm from the encoded single-coordinate data (without encoding any transcendental period values).
Adding the fixed single-coordinate presentation codes together with a single universal true sentence asserting that the product/direct-sum algorithm produces a valid PG presentation for every $N\ge 1$ yields all internal defining properties, while for each standard $N$ the standard finite trace of the algorithm supplies standard finite presentations in setting~$\mathrm R$.
\end{proof}

\subsection{Complex and real-imaginary gap points on the exponential graph}\label{sec:init-gap-graph}

\begin{proposition}[Complex gap point on the exponential graph]\label{prop:complex-graph-rep}
There exists a fixed finite true list of sentences (independent of dimensions and inputs) such that in any countably saturated model $\cM$ of this theory, for any infinite scale $u$, any standard $g\ge 0$ (precision cut $\{|t|\le u^{g+o(1)}\}$), and standard $d,s,r\ge 0$, the following holds.
Let $(a,\alpha)$ be a low tuple of nonzero algebraic numbers, let $n_i\in\Z$ ($1\le i\le d$) and $M=(M_{j\ell})\in\Z^{s\times r}$ be logarithmically bounded integers, and let $z\in\C^s$ be such that
\[
  U_i = a_i^{n_i},\qquad V_j(z) = e^{z_j}\prod_{\ell=1}^r \alpha_\ell^{M_{j\ell}}
\]
satisfy that $U_i^{\pm 1}, z_j, V_j(z)^{\pm 1}$ are all logarithmically bounded ($\log^+\in D$).
(No unit-modulus, multiplicative independence, or lower bound on $n_i$ is assumed here.)

Then in \Cref{prop:kummer-presentation} with $N=1+2d+r+s$ path blocks indexed by $0$, $A_1,\dots,A_d$, $B_1,\dots,B_d$, $E_1,\dots,E_r$, $C_1,\dots,C_s$, separate Tate block, and auxiliary coordinates $(\widehat U,\zeta,\widehat V)$, there exist a moderate graph point $p$ with auxiliary coordinates $(U,z,V(z))$ and a congruent \emph{gap} representative $p'$ on the comparison graph with auxiliary coordinates $(U,z',V(z'))$ (keeping $U,a,\alpha,n,M$ fixed).
Writing $Y$ and $X_0$ for the residue low loci of $p$ and its base point (both low and irreducible, with $p'$ and its base smooth), the frame coordinates on $Y$ have the shape of \Cref{prop:kummer-presentation} with lower-left entries $L_\nu$, lower-right entries equal to the Tate coordinate $T$, and $D_\nu=(L_\nu-L_0)/4$.
Moreover, there exist a logarithmically bounded positive integer $H_0$ and logarithmically bounded integers $\kappa_i,m_j$ such that \emph{throughout $Y$},
\begin{equation}\label{eq:C016-locus-eqs}
\begin{gathered}
  Z_0=H_0,\quad Z_{A_i}=H_0 a_i,\quad Z_{B_i}=H_0\widehat U_i,\quad
  Z_{E_\ell}=H_0\alpha_\ell,\quad Z_{C_j}=H_0\widehat V_j,\\
  D_{B_i} = n_i D_{A_i} - \kappa_i T,\qquad
  D_{C_j} = \zeta_j + \sum_{\ell=1}^r M_{j\ell} D_{E_\ell} - m_j T.
\end{gathered}
\end{equation}
At both $p$ and $p'$, $T=2\pi\ii$, $D_\nu=\ell_\nu-\ell_0$ (using the same small sector marking of \Cref{prop:kummer-presentation}, so $|\ImPart\ell_\nu|<2\pi$), and $z'-z$, $V(z')-V(z)$ are negligible.
Every low polynomial $P$ (over any varying low coefficient field) satisfies
\[
  P(U,z,V(z)) \text{ is negligible} \iff P(U,z',V(z'))=0,
\]
and every low polynomial---as well as every partial derivative of any internal order of a low polynomial---that vanishes at $p'$ vanishes identically on $Y$.
\end{proposition}

\begin{proof}
Set
\[
  H_0 = \Bigl\lceil 4\max\bigl(\{1\}\cup\{|a_i|^{-1},|U_i|^{-1}\}\cup\{|\alpha_\ell|^{-1}\}\cup\{|V_j(z)|^{-1}\}\bigr)\Bigr\rceil.
\]
By \Cref{lem:cut-arith}(i), $H_0$ is a logarithmically bounded positive integer.
Form $p$ on the comparison graph by substituting $(\widehat U,\zeta,\widehat V)=(U,z,V(z))$ into the first line of~\eqref{eq:C016-locus-eqs} and picking a small sector of \Cref{prop:kummer-presentation} where every $\arg Z_\nu$ is within $\pi/4$ of the center ray.
Then $|Z_\nu|\ge 4$, $\log|Z_\nu|\in D$, $|w_\nu|\le 1/4$, $|H_\nu|=|(1-w_\nu^4)^{-1}|\le 256/255$, $\RePart\ell_\nu\in D$, and $|\ImPart\ell_\nu|<2\pi$, so all affine coordinates of $p$ (including inverses of the frame matrices) are moderate.
At $p$, $\exp(D_\nu)=Z_\nu/Z_0$, so there exist integers $\kappa_i,m_j$ satisfying the second line of~\eqref{eq:C016-locus-eqs} at $p$ with $T=2\pi\ii$.
Since $|\ImPart D_\nu|<4\pi$, taking imaginary parts gives
\[
  |\kappa_i|\le 2(|n_i|+1),\qquad |m_j|\le \frac{|z_j|}{2\pi} + 2\Bigl(1+\sum_{\ell=1}^r |M_{j\ell}|\Bigr),
\]
so $\kappa_i,m_j$ are logarithmically bounded.
Hence all equations in~\eqref{eq:C016-locus-eqs} (treating $T$ as a coordinate variable, never encoding $2\pi\ii$ as a coefficient) and the frame-shape equations are low polynomial equations satisfied at $p$.

By \Cref{in:comparison}(iii) (Theorem~7.6(ii) of~\cite{OAI}), choose a gap representative $p'$ in the residue of $p$ lying on the comparison graph.
Because the small sector has half-angle $\pi/3=\pi/4+\pi/12$ and $|Z_\nu(p)|\ge 4$, the negligible displacement $p'-p$ keeps $p'$ inside the same small sector with $|Z_\nu(p')|\ge 2$, using the same marking with $T(p')=2\pi\ii$ and $D_\nu(p')=\ell_\nu(p')-\ell_0(p')$.
Every low polynomial $Q$ (and every partial derivative of $Q$, which is low by \Cref{lem:cut-arith}(iv)) has $Q(p)$ negligible iff $Q(p')$ is negligible iff $Q(p')=0$ iff $Q|_Y=0$ (by \Cref{in:algebraic}(iii)).
In particular, \eqref{eq:C016-locus-eqs} holds at $p'$ and on all of $Y$.
Setting $z'=\zeta(p')$ and exponentiating the $D$-equations at $p'$ gives exact identities
\begin{align*}
  e^{D_{A_i}(p')} &= a_i, & e^{D_{E_\ell}(p')} &= \alpha_\ell,\\
  \widehat U_i(p') &= e^{D_{B_i}(p')} = a_i^{n_i} = U_i, &
  \widehat V_j(p') &= e^{D_{C_j}(p')} = e^{z'_j}\prod_{\ell=1}^r \alpha_\ell^{M_{j\ell}} = V_j(z'),
\end{align*}
completing the proof.
\end{proof}

\begin{proposition}[Real-imaginary joint gap point on the exponential graph]\label{prop:real-imag-gap-graph}
Under the hypotheses of \Cref{prop:complex-graph-rep} (any standard $g\ge 0$, no unit-modulus, independence, or lower-bound assumption on $a_i,n_i$), writing $x=(U,z,V(z))$, there exists $z_0\in\C^s$ such that $x_0=(U,z_0,V(z_0))$ is congruent to $x$ and the real-imaginary tuple $(\RePart x_0,\ImPart x_0)$ has gap (equivalently, $(x_0,\overline{x_0})$ has gap).
In particular, for every low polynomial $P$ (over any varying low coefficient field),
\[
  P(x,\bar x)\text{ is negligible} \iff P(x_0,\overline{x_0})=0.
\]
\end{proposition}

\begin{proof}
Define the invertible $\C$-linear map $B(p,q)=\bigl(\frac{p+q}{2},\frac{p-q}{2\ii}\bigr)$, which converts $(p,q)\mapsto(\bar q,\bar p)$ into ordinary complex conjugation on $\C^{2(d+2s)}$.
By \Cref{lem:cut-arith}(v), $B$ and $B^{-1}$ preserve residues, gap, and low polynomials.

Apply \Cref{prop:complex-graph-rep} to the doubled input $(x,\bar x)$---doubling the algebraic bases to $(a,\bar a,\alpha,\bar\alpha)$ (the compositum of a low field with its conjugate has at most squared degree), duplicating $n_i$, taking $\operatorname{diag}(M,M)$, and taking $(z,\bar z)$.
Rearranging coordinates gives a congruent pair $(p_*,q_*)$ with gap such that $p_*$ and $q_*$ satisfy the exact graph equations for $x$ and $\bar x$, respectively (not yet known to be conjugate).
Put $b=B(x,\bar x)\in\R^{2(d+2s)}$ and $b_*=B(p_*,q_*)$, and let $Y$ be the complex residue low locus of $b$ (the exact low locus of $b_*$).
Since $\overline{b_*}$ also has gap and is congruent to $b$, we have $\overline Y=Y$, and every point of $Y$ congruent to $b$ has gap.

On a ball around $b$ of moderate inverse radius, write $B^{-1}(a)=(p,q)$ with $p=(\widehat U,\zeta,\widehat V)$, set $f_x(p)=(\log(\widehat U/U),\ \zeta-z-\log(\widehat V/V(z)))$ (principal branch near $1$), define $f_{\bar x}(q)$ symmetrically, and put $F(a)=B(f_x(p),f_{\bar x}(q))$.
Then $F(\bar a)=\overline{F(a)}$, $F=0$ is equivalent to the two exact graph equations (so $F(b_*)=0$), $F$ has moderate first and second derivatives on the ball, and $\dd F$ is a low rational matrix (since $\dd f_x=(\dd\widehat U/\widehat U,\ \dd\zeta-\dd\widehat V/\widehat V)$ eliminates the transcendental constants of $x$).

By \Cref{in:algebraic}(iv), take a local implicit chart $a=\psi(t)$ of $Y$ centered at $b_*=\psi(t_*)$ ($t\in\C^m$, $m=\dim Y$) on a parameter ball of moderate inverse radius mapping into the domain of $F$.
We note two consequences of \Cref{in:algebraic}(iv) used explicitly below:
\begin{enumerate}
\item[(a)] Differentiating the low implicit equations $P_y(t,\psi_y(t))=0$ once expresses $D\psi$ as low rational functions $-\partial_t P_y/\partial_y P_y$, and differentiating a second time expresses $D^2\psi$ as explicit low rational functions with denominators dividing $(\partial_y P_y)^3$; since $\partial_y P_y(b_*)$ has moderate inverse, shrinking the ball keeps $\partial_y P_y$ bounded away from $0$ with moderate inverse, giving moderate bounds on both $D\psi$ and $D^2\psi$ (alternatively, Cauchy's estimates on the shrunk ball in \Cref{in:algebraic}(iv) give moderate bounds on all fixed-order derivatives).
\item[(b)] Because the implicit graph contains all points of $Y$ inside a ball around $b_*$ of moderate inverse radius, \emph{every} point of $Y$ negligibly close to $b_*$ automatically lies on this implicit graph.
\end{enumerate}

Since $D\psi$ and $\dd F$ are low rational matrices, every minor of $D(F\circ\psi)$ is a low rational function on $Y$; by gap at $b_*$, nonzero minors at $t_*$ have moderate inverses, while minors vanishing at $t_*$ vanish identically on $Y$ (after clearing denominators).
Let $h=\rk D(F\circ\psi)(t_*)$, select $h$ components $F_J$ and $h$ parameter columns giving an invertible $h\times h$ minor at $t_*$, and let $K$ be the complementary $m-h$ columns.
Shrinking to a parameter ball of moderate inverse radius where this minor and all denominators stay nonzero, $\rk D(F_J\circ\psi)=\rk D(F\circ\psi)=h$ identically on the ball.
Set $G(t)=(F_J(\psi(t)),t_K)$ and $A=DG(t_*)$, so $A$ is invertible with moderate inverse.
Choose a closed ball $\overline B_\infty(t_*,R)$ ($R\le 1$ with moderate inverse) inside this parameter ball on which $\|A^{-1}(DG(t)-A)\|\le 1/2$ (using the moderate bound on $D^2(F\circ\psi)$ from~(a)).

If $m=0$, $Y=\{b_*\}$ is a singleton; since $\overline{b_*}\in Y$, $b_*$ is already real.
Assume $m\ge 1$. Since $b$ is real and $b_*\equiv b$, the target $v=(0,\RePart(t_*)_K)$ differs negligibly from $G(t_*)$.
For each $v_\tau=(1-\tau)G(t_*)+\tau v$ ($\tau\in[0,1]$), the map $t\mapsto t - A^{-1}(G(t)-v_\tau)$ is a contraction of ratio $\le 1/2$ on $\overline B_\infty(t_*,R)$ whose first step from $t_*$ is negligible ($<R/4$), yielding a unique $C^1$ path $t(\tau)\in\overline B_\infty(t_*,R)$ with $G(t(\tau))=v_\tau$ and $\|t(\tau)-t_*\|_\infty$ negligible.
Along $t(\tau)$, $F_J(\psi(t(\tau)))\equiv 0$; since $\ker D(F_J\circ\psi)=\ker D(F\circ\psi)$ throughout the ball, $\frac{\dd}{\dd\tau}F(\psi(t(\tau)))\equiv 0$, whence $F(a_0)=F(b_*)=0$ for $a_0=\psi(t(1))$.
Finally, $\overline{a_0}\in\overline Y=Y$, and because $b$ is real,
\[
  \|\overline{a_0}-b_*\|_\infty \le \|\overline{a_0}-\bar b\|_\infty + \|b-b_*\|_\infty
  = \|a_0-b\|_\infty + \|b-b_*\|_\infty
\]
is negligible. By~(b), $\overline{a_0}$ lies on the same implicit chart with parameter $\overline{t(1)}$ (and since $t$ is a coordinate subtuple, $\|\overline{t(1)}-t_*\|_\infty\le\|\overline{a_0}-b_*\|_\infty$ is negligible, hence $<R$, so $\overline{t(1)}\in\overline B_\infty(t_*,R)$).
Because $F(\bar a)=\overline{F(a)}$ and $v$ is real, $\overline{t(1)}$ also solves $G(t)=v$ in $\overline B_\infty(t_*,R)$.
Uniqueness of the fixed point forces $\overline{t(1)}=t(1)$, so $a_0$ is real.
Applying $B^{-1}$ yields $B^{-1}(a_0)=(x_0,\overline{x_0})$ with $x_0=(U,z_0,V(z_0))$ congruent to $x$, and $a_0\in Y$ has gap.
\end{proof}

\subsection{Generic Mumford--Tate Lie algebra projection and discrete surjectivity}\label{sec:lie-surj}

\begin{lemma}[Small integer spanning columns for the Kummer Lie algebra projection]\label{lem:lie-projection}
Work in the level-$4$ Kummer direct sum of \Cref{prop:kummer-presentation} with $l+1$ path blocks ($0,1,\dots,l$; $l\ge 0$ standard) and separate Tate block $\Q(1)$.
Let $X\subset S$ be a low irreducible locally closed subvariety marked at a smooth point in a sector, with comparison matrices $C_j=\bigl(\begin{smallmatrix} 1 & 0 \\ 4\ell_j & \theta \end{smallmatrix}\bigr)$ ($\theta=2\pi\ii$) and joint generic Mumford--Tate group $M_X$ (retaining the Tate block).
Define the fixed rational linear projection $\Pi$ retaining the Tate slot and mapping path blocks $1,\dots,l$ to $\frac{1}{4}\bigl((\text{lower-left of block }j) - (\text{lower-left of block }0)\bigr)$, and set $W=\Pi(\Lie(M_X)_\C)\subseteq\C^{1+l}$.

Then $W$ contains the genuine logarithm vector $\bigl(1,((\ell_j-\ell_0)/\theta)_{1\le j\le l}\bigr)$, and $W$ is spanned over $\C$ by standardly many internal integer columns whose entries all have absolute value at most some $H\in D$ ($H\ge 1$). This conclusion is independent of the precision parameter $g$.
\end{lemma}

\begin{proof}
At the marked point, the Betti basis $(f_j,e_j)$ of the $j$-th path block has $W_{-2}=\C e_j$ and $F^0 = \C(f_j - (4\ell_j/\theta)e_j)$.
Assigning weight-Hodge index $0$ to $P_j=\C(f_j-(4\ell_j/\theta)e_j)$, index $-1$ to $Q_j=\C e_j$, and index $-1$ to the separate Tate line splits both $W_\bullet$ and $F^\bullet$ simultaneously ($W_{2k}$ is the sum of indices $\le k$; $F^a$ is the sum of indices $\ge a$).
For $t\in\C^\times$, acting by $t^{-k}$ on index $k$ yields the path matrices $\bigl(\begin{smallmatrix} 1 & 0 \\ (t-1)4\ell_j/\theta & t \end{smallmatrix}\bigr)$ and Tate matrix $(t)$.
In every tensor representation $\bigl(\bigotimes V_i^{\otimes n_i}\bigr)(m)$ of \Cref{in:comparison}(i), tensor products add indices and Tate twist $(m)$ shifts indices by $-m$, so $W_0\cap F^0$ lies strictly in index $0$ and is fixed pointwise by this $1$-parameter group.
By \Cref{in:comparison}(i), the curve lies in $M_X(\C)$; differentiating at $t=1$ and applying $\Pi$ yields $\bigl(1,((\ell_j-\ell_0)/\theta)_{1\le j\le l}\bigr)\in W$.

By \Cref{in:comparison}(i) and Theorem~7.6(i), for each representation $\rho$ in the standard finite detection list, choose a rational basis $\{v\}$ of generic Hodge vectors whose coordinates have numerators and denominators bounded in absolute value by $u^{o(1)}$.
We claim $\Lie(M_X)_\C = \{D : \dd\rho(D)v=0 \text{ for all }\rho,v\}$: necessity follows by differentiation, and conversely if $\dd\rho(D)v=0$ then $\frac{\dd}{\dd t}\rho(\exp(tD))v = \rho(\exp(tD))\dd\rho(D)v=0$, so $\exp(tD)$ fixes every detecting vector and lies in $M_X(\C)$, giving $D\in\Lie(M_X)_\C$ (no radical-ideal assumption is needed).
In standard tensor bases, the coefficients of the linear equations $\dd\rho(D)v=0$ are standard integer combinations of the rational entries of $v$, and the number of equations and unknowns is standard.
Pivot Gaussian elimination over $\Q$ produces a rational basis of $\Lie(M_X)_\C$ with numerators and denominators in $D$; applying $\Pi$ (entries in $\{0,1,\pm 1/4\}$) and clearing column denominators yields standardly many integer spanning columns of $W$ bounded in absolute value by some $H\in D$.
\end{proof}

We next record an elementary, self-contained linear algebra lemma (without invoking \Cref{in:algebraic,in:comparison}) that extracts discrete surjectivity and row-elimination maps from $W$.

\begin{lemma}[Discrete surjectivity and row elimination]\label{lem:discrete-surj-elim}
Let $d,s,r\ge 0$, $N=1+2d+r+s$, and label coordinates of $\C^N$ as $(h,A,B,E,C)$ of lengths $1,d,d,r,s$.
Let $a\in(\C^\times)^d$ satisfy $a^v\ne 1$ for all $0\ne v\in\Z^d$, let $n\in\Z_{\ge 1}^d$, $\kappa\in\Z^d$, $m\in\Z^s$, $M\in\Z^{s\times r}$, and let $D_A,D_B\in\C^d$, $D_E\in\C^r$, $D_C,z_*\in\C^s$ satisfy
\[
  \exp(D_{A_i})=a_i,\qquad D_{B_i}=n_i D_{A_i}-\kappa_i\theta,\qquad D_C = z_* + MD_E - m\theta \qquad (\theta=2\pi\ii).
\]
Let $W\subseteq\C^N$ be spanned over $\C$ by finitely many integer columns of maximum norm at most $H\ge 1$, contain $w_{\mathrm{log}}=(1,D_A/\theta,D_B/\theta,D_E/\theta,D_C/\theta)$, and suppose $n_i>(2d)!H^{2d}$ for all $1\le i\le d$ (omitted if $d=0$).
Define linear maps (with $nA$ denoting coordinatewise product)
\[
  J(h,A,B,E,C) = (nA-\kappa h-B,\ C+mh-ME),
  \qquad
  \rho(h,A,E) = (h,A,nA-\kappa h,E,ME-mh).
\]
Then:
\begin{enumerate}
\item[\textup{(i)}] The projection of $W$ to $(h,A,B)$ is surjective, and the projection of $JW$ to the first $d$ coordinates is surjective.
\item[\textup{(ii)}] Let $D_{\mathrm{proj}}$ be the projection of $W$ to $(h,A,E)$, and let $Q=\{v_C : v\in W^\perp\}\subseteq\C^s$ (last $s$ entries of $v$). The subspace $\{v\in W^\perp : v_C=0\}$ is spanned by integer rows of maximum norm at most $N! H^N$.
\item[\textup{(iii)}] If $v\rho|_{D_{\mathrm{proj}}}=0$ for every integer row $v\in W^\perp$ with $v_C=0$ and $\|v\|_\infty\le N!H^N$, then $F:Q\to D_{\mathrm{proj}}^*$, $v_C\mapsto v\rho|_{D_{\mathrm{proj}}}$, is well-defined; for every $q\in\ker F$ we have $q\cdot z_*=0$; and if $(b,q)\in\C^{d+s}$ annihilates $JW$, then $q\in\ker F$ (with $(b,q)\mapsto q$ injective on $(JW)^\perp$).
\end{enumerate}
\end{lemma}

\begin{proof}
First recall the standard minor construction: for any $f\times k$ integer matrix of rank $t<f$ with entries bounded by $H\ge 1$, choose $t$ independent columns and $t$ pivot rows; for each non-pivot row, taking alternating $t\times t$ minors of the resulting $(t+1)\times t$ submatrix (and zeros elsewhere) yields $f-t$ linearly independent integer left-kernel rows of maximum norm at most $t!H^t$ (with empty minor $1$ when $t=0$).

(i) If the projection of $W$ to $(h,A,B)\in\C^{1+2d}$ were not surjective, its rank would be at most $2d$, so the minor construction gives a nonzero integer annihilating row $(c,p,b)$ with entries bounded in absolute value by $(2d)!H^{2d}$.
Evaluating on $w_{\mathrm{log}}$, multiplying by $\theta$, and exponentiating yields $a^{(p_i+n_i b_i)_i}=1$, so $p_i=-n_i b_i$ for all $i$.
Since $|p_i|\le (2d)!H^{2d}<n_i$, this forces $b_i=p_i=0$ for all $i$, and substituting back into $c\cdot 1 + p\cdot D_A/\theta + b\cdot D_B/\theta=0$ yields $c=0$, a contradiction (also covering $d=0$).
Holding $h=A=0$ and varying $B$ freely shows $JW$ surjects onto the first $d$ coordinates.

(ii) Appending the $s$ unit columns in the $C$-slots to the integer spanning columns of $W$ and applying the minor construction yields an integer basis of $\{v\in W^\perp : v_C=0\}$ with entries bounded by $N!H^N$.

(iii) By~(ii), the hypothesis implies $v\rho|_{D_{\mathrm{proj}}}=0$ for all $v\in W^\perp$ with $v_C=0$, making $F$ well-defined.
Note that $J(w_{\mathrm{log}})=(0,z_*/\theta)$ and $J\circ\rho=0$.
If $(b,q)\in(JW)^\perp$, then $v=(b,q)J\in W^\perp$ has $v_C=q$ and $v\rho=(b,q)J\rho=0$, so $q\in\ker F$; injectivity of $(b,q)\mapsto q$ on $(JW)^\perp$ follows from discrete surjectivity in~(i).
Conversely, if $q\in\ker F$, choose $v\in W^\perp$ with $v_C=q$; then $w_{\mathrm{log}} - \rho(1,D_A/\theta,D_E/\theta) = (0,0,0,0,z_*/\theta)$, so $q\cdot z_*/\theta = v\cdot w_{\mathrm{log}} - v\rho(1,D_A/\theta,D_E/\theta) = 0$.
\end{proof}

\subsection{Base-layer shared-column row budget and exact-locus rank defect}\label{sec:base-rows}

\begin{proposition}[Base-layer independent rows and shared-column product budget]\label{prop:base-shared-rows}
Fix standard $d,s,r\ge 0$, infinite scale $u$, and any standard $g\ge 0$.
Let $(a,\alpha)$ be a low tuple of nonzero algebraic numbers with $a^v\ne 1$ for all internal $0\ne v\in\Z^d$.
Let $n_i\ge u$ ($1\le i\le d$) and $M\in\Z^{s\times r}$ be logarithmically bounded integers, and let $x=(U,z,V)$ with $U_i=a_i^{n_i}$, $V_j=e^{z_j}\prod_\ell \alpha_\ell^{M_{j\ell}}$ have $U_i^{\pm 1},z_j,V_j^{\pm 1}$ logarithmically bounded.
Let $X_0$ be the complex residue low locus of $x$ (for $g$), and write $\omega=(\dd U/U,\ \dd z-\dd V/V)$.
\begin{enumerate}
\item[\textup{(i)}] \textup{(Arbitrary logarithmically bounded row space.)}
For any internal $\Q$-subspace $R\subseteq\Q^{d+s}$ admitting a logarithmically bounded rational basis, with defect $\delta=\dim_\Q R-\rk_{X_0}(R\omega)$, there exist $\delta$ logarithmically bounded integer rows $(p_i,q_i)\in R$ whose $q_i$-parts are $\Q$-linearly independent and satisfy $(q_i\cdot z)|_{X_0}\equiv 0$.
\item[\textup{(ii)}] \textup{(Shared-column product budget for small-basis continuous row spaces.)}
Suppose $L\subseteq\Q^s$ admits a $\Q$-basis of \emph{small} integer rows (entries in $D$), set $\cR=\Q^d\times L$, and suppose $0\le p<s$ satisfies
\[
  \dim_\Q\cR - \rk_{X_0}(\cR\omega) \ge s - p.
\]
Let $A_1\ge\cdots\ge A_{d+r+1}$ be the descending rearrangement of the $d+r+1$ quantities $n_i$ ($1\le i\le d$), $\max(1,\max_j|M_{j\ell}|)$ ($1\le\ell\le r$), and $\max(1,\|z\|_\infty)$.
Then there exist $s-p$ linearly independent integer rows $q_1,\dots,q_{s-p}\in L$ over $\Q$ such that $(q_i\cdot z)|_{X_0}\equiv 0$ for each $i$ and
\[
  \prod_{i=1}^{s-p}\bigl(2+\|q_i\|_\infty\bigr) \le u^{o(1)} \prod_{\nu=1}^{\min(p,d+r+1)} A_\nu.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Construct the gap representative $P$ on the comparison graph via \Cref{prop:complex-graph-rep} (using the level-$4$ Kummer system of \Cref{prop:kummer-presentation}), with exact low locus $Y$, auxiliary coordinates $x_*=(U,z_*,V_*)$, base residue low locus $X_{\mathrm{base}}$, and period integers $\kappa,m$.
By \Cref{in:algebraic}(iii) and \Cref{prop:complex-graph-rep}, the coordinate projection $Y\to X_0$ is dominant.
In characteristic $0$, pulling back along a dominant morphism preserves the function-field rank of $1$-forms (extend a transcendence basis of $\C(X_0)$ to one of $\C(Y)$ and extend partial derivatives across finite separable extensions), and at the smooth point $P\in Y$ evaluating regular $1$-forms on $T_P Y$ cannot increase rank.
Hence for any row space $\widetilde R\subseteq\Q^{d+s}$, $\rk_{T_P Y}(\widetilde R\omega)\le \rk_{X_0}(\widetilde R\omega)$.

Let $W=\Pi(\Lie(M_{X_{\mathrm{base}}})_\C)\subseteq\C^{1+2d+r+s}$ be the Lie algebra projection of \Cref{lem:lie-projection}, spanned by standardly many integer columns of maximum norm at most $H\in D$ ($H\ge 1$), and containing $w_{\mathrm{log}}=(1,D_A/\theta,D_B/\theta,D_E/\theta,D_C/\theta)$ evaluated at $P$ ($\theta=2\pi\ii$).
By \Cref{in:comparison}(iii) (Theorem~7.6(ii) of~\cite{OAI}), $\theta\Pi\Omega_P(T_P Y)=W$.
Computing $\theta\Pi\Omega$ from~\eqref{eq:kummer-omega} and the base equations in~\eqref{eq:C016-locus-eqs} (which hold on all of $Y$ and give $\dd Z_0=\dd Z_{A_i}=\dd Z_{E_\ell}=0$) shows that $\theta\Pi\Omega_P$ maps $T_P Y$ via
\[
  (\dd T,\ \dd D_A,\ \dd D_B-\dd\widehat U/\widehat U,\ \dd D_E,\ \dd D_C-\dd\widehat V/\widehat V).
\]
Differentiating the linear $D$-equations in~\eqref{eq:C016-locus-eqs} yields $JW = \omega(T_P Y)$ where $J,\rho$ are as in \Cref{lem:discrete-surj-elim}.
Since $H\in D$ and $n_i\ge u$, we have $n_i>(2d)!H^{2d}$ whenever $d\ge 1$, so \Cref{lem:discrete-surj-elim}(i) gives that $JW$ surjects onto the first $d$ coordinates.

\emph{Proof of (i).}
Let $A_R$ be a logarithmically bounded rational basis matrix of $R$ ($m_R=\dim_\Q R$), and let $G$ be the integer matrix whose columns are $J$ applied to the small spanning columns of $W$ (entries logarithmically bounded, as $n,\kappa,m,M$ are logarithmically bounded).
Then $\rk(A_R G) = \rk_{T_P Y}(R\omega) \le m_R-\delta$.
Computing $\delta$ independent rational left-kernel rows of $A_R G$, multiplying on the right by $A_R$, and clearing row denominators produces $\delta$ logarithmically bounded integer rows $(p_i,q_i)\in R$ annihilating $JW$.
By discrete surjectivity of $JW$, the $q_i$-parts are $\Q$-linearly independent; evaluating $(p_i,q_i)$ on $J(w_{\mathrm{log}})=(0,z_*/\theta)$ yields $q_i\cdot z_*=0$, which is a low linear equation and therefore vanishes identically on $X_0$ (the exact low locus of $x_*$).

\emph{Proof of (ii).}
First verify \Cref{lem:discrete-surj-elim}(iii): let $v\in W^\perp$ be any integer row with $v_C=0$ and $\|v\|_\infty\le N!H^N\in D$.
At the gap point $P$, evaluating $v$ on $\theta w_{\mathrm{log}}$ and using~\eqref{eq:C016-locus-eqs} and $v_C=0$ gives $v\rho(T,D_A,D_E)=0$, which is a low linear equation holding at $P$ (since $\kappa,n,m,M$ are logarithmically bounded and $v$ is small) and hence identically on $Y$.
Differentiating at $P$ and using that $(\dd T,\dd D_A,\dd D_E)(T_P Y)=D_{\mathrm{proj}}$ gives $v\rho|_{D_{\mathrm{proj}}}=0$.
Thus $F:Q\cap L_\C\to D_{\mathrm{proj}}^*$, $v_C\mapsto v\rho|_{D_{\mathrm{proj}}}$, is well-defined, $\dim_\C\ker F \ge s-p$ (since at least $s-p$ independent rows of $\cR_\C$ annihilate $JW$, and $(b,q)\mapsto q$ is injective into $\ker F$), and every $q\in\ker F$ satisfies $q\cdot z_*=0$.

Using the small spanning columns of $W$ directly as defining equations for $W^\perp$ and standard minor elimination to obtain small defining integer equations for $L_\C$ and hence a small integer basis of $\{v\in W^\perp : v_C\in L_\C\}$, select rows $v_1,\dots,v_{a_0}$ whose $C$-parts form a basis of $Q\cap L_\C$, and stack them as $E_1\in\Z^{a_0\times N}$ (entries bounded by some $H_1\in D$, $H_1\ge 1$).
Let $E_2$ have columns equal to the projections of the small spanning columns of $W$ to $D_{\mathrm{proj}}$.
Then $B_0 = E_1\rho E_2$ is an integer matrix whose left kernel corresponds isomorphically to $\ker F$ via $b\mapsto (bE_1)_C$; its rank satisfies
\[
  j = \rk B_0 \le a_0 - (s-p) \le \dim_\Q L - (s-p) \le p,
  \qquad j \le \dim D_{\mathrm{proj}} \le d+r+1,
\]
so $j\le k := \min(p,d+r+1)$.

To bound the $j\times j$ minors of $B_0$, we evaluate the imaginary parts of~\eqref{eq:C016-locus-eqs} \emph{at the gap representative $P$} (where~\eqref{eq:C016-locus-eqs} is guaranteed by \Cref{prop:complex-graph-rep}, and where the small sector marking still satisfies $|\ImPart\ell_\nu(P)|<2\pi$, hence $|\ImPart D_\nu(P)|<4\pi$):
set $c_\ell = \ImPart D_{E_\ell}(P)/(2\pi)$ and $\epsilon_i = (\ImPart z_{*,i} - \ImPart D_{C_i}(P))/(2\pi)$.
Then~\eqref{eq:C016-locus-eqs} at $P$ gives
\[
  m = Mc + \epsilon,\qquad |c_\ell|\le 2,\qquad
  |\epsilon_i|\le \frac{|z_{*,i}|}{2\pi} + 2,\qquad |\kappa_i|\le 2(n_i+1).
\]
Because $z_*-z$ is negligible (in particular $\|z_*-z\|_\infty\le 1$), we have $\max(1,\|z_*\|_\infty)\le 2\max(1,\|z\|_\infty)$.
As a real matrix, $\rho(h,A,E)=(h,A,nA-\kappa h,E,M(E-ch)-\epsilon h)$ decomposes as the sum of a fixed $\{0,1\}$-matrix (copying $h,A,E$, contributing standardly many ($1+d+r$) rank-$1$ pieces with entries in $\{0,1\}$) plus $d+r+1$ real matrices of rank at most $1$:
\begin{itemize}
\item for each $1\le i\le d$, the single $B_i$-row $n_i A_i - \kappa_i h$, with entry bound $O(n_i)$;
\item for each $1\le\ell\le r$, the single column contribution $M_{\bullet\ell}(E_\ell - c_\ell h)$ in the $C$-slots, with entry bound $O(\max(1,\max_j|M_{j\ell}|))$;
\item the single column contribution $-\epsilon h$ in the $C$-slots, with entry bound $O(\max(1,\|z\|_\infty))$.
\end{itemize}
Multiplying on the left by $E_1$ and on the right by $E_2$ preserves rank $\le 1$ of each summand and multiplies each entry bound by at most a factor in $D$.
Set $\Pi_* = \prod_{\nu=1}^k A_\nu$ (empty product $=1$ if $k=0$).
Define the \emph{internal} positive integer
\[
  D_* = \max\bigl(\{1\}\cup\bigl\{|\det((B_0)_{I,J})| : |I|=|J|=j\bigr\}\bigr)
\]
(with $D_*=1$ when $j=0$).
Expanding any $j\times j$ minor of $B_0$ multilinearily in its columns across this sum of rank-$\le 1$ matrices, any term selecting the same rank-$\le 1$ summand in two distinct columns vanishes identically; each surviving term uses at most $j\le k$ distinct scales among the $A_\nu$ (together with standardly many fixed norm-$1$ summands).
Hence externally $D_*/\Pi_*\in D$, i.e.\ $D_*\le \Pi_* u^{o(1)}$.

Applying \Cref{lem:lattice-kernel} internally to $B_0$ with the internal integer bound $D_*$ yields a $\Z$-basis $b_1,\dots,b_{a_0-j}$ of the integer left kernel of $B_0$ satisfying $\prod_{i=1}^{a_0-j}\|b_i\|_\infty \le 2^{a_0^2}D_*$.
Since $a_0-j\ge s-p$ and each $\|b_i\|_\infty\ge 1$, selecting the first $s-p$ rows and setting $q_i = (b_i E_1)_C\in L\cap\ker F$ produces $s-p$ linearly independent integer rows satisfying $q_i\cdot z_*=0$ and
\[
  \prod_{i=1}^{s-p}(2+\|q_i\|_\infty) \le (2+a_0 H_1)^{s-p}\prod_{i=1}^{s-p}\|b_i\|_\infty
  \le (2+a_0 H_1)^{s-p}\,2^{a_0^2} D_* \le u^{o(1)}\Pi_*.
\]
Since each $A_\nu$ is logarithmically bounded, every $q_i$ is logarithmically bounded, so the low equation $q_i\cdot z_*=0$ vanishes identically on $X_0$.
\end{proof}

\begin{theorem}[Rank defect on the complex exact low locus of an arbitrary graph point]\label{thm:exact-locus-rank-defect}
Under the hypotheses of \Cref{prop:base-shared-rows} (at $g=0$; not assuming $x$ itself has gap), let $X$ be the complex \emph{exact} low locus of $x=(U,z,V)$.
For any internal $\Q$-subspace $R\subseteq\Q^{d+s}$ admitting a logarithmically bounded rational basis, with defect $\delta_X(R)=\dim_\Q R-\rk_X(R\omega)$, there exist $\delta_X(R)$ logarithmically bounded integer rows $(v_i,q_i)\in R$ whose $q_i$-parts are $\Q$-linearly independent and satisfy $(q_i\cdot z)|_X\equiv 0$ (in particular $q_i\cdot z=0$ at the given point $x$).

Consequently, $\dd U/U$ has generic rank $d$ on $X$, and $t=\rk_X(\omega)$ satisfies $d\le t\le d+s$.
If for some $0\le h\le s$, every $h$-element subset $I\subseteq\{1,\dots,2s\}$ admits a nonzero low polynomial vanishing at $(U,(z,V)_I)$, then $h\ge 1$ and $t\le d+h-1$, yielding $\delta_X(\Q^{d+s})\ge s-h+1$ linearly independent logarithmically bounded integer rows $q$ with $q\cdot z=0$.
\end{theorem}

\begin{proof}
Apply \Cref{prop:real-imag-gap-graph} at $g=0$ to $x$, producing a $1$-congruent real-imaginary $1$-gap graph point for $(U,\eta)$ ($\eta_j=\prod_\ell\alpha_\ell^{M_{j\ell}}$).
By \Cref{thm:refinement-engine}(ii), there is a standard finite chain $X_0\subseteq X_1\subseteq\cdots\subseteq X_m=X$ ($m\le 2(d+2s)$) from the $g=0$ complex residue low locus $X_0$ to $X$ (intersected with $\{U_i,V_j\ne 0\}$) satisfying constant transport~\eqref{eq:chain-transport}.

We prove the first assertion for all logarithmically bounded subspaces $R\subseteq\Q^{d+s}$ simultaneously by induction on $i=0,1,\dots,m$.
The base case $i=0$ is \Cref{prop:base-shared-rows}(i) at $g=0$.
Suppose the claim holds on $X_i$, and let $R\subseteq\Q^{d+s}$ have a logarithmically bounded rational basis.
Apply \Cref{prop:log-bounded-subspace} on $X_{i+1}$ to $R$: we obtain $B=\{(v,q)\in R : \dd(q\cdot z)|_{\ker(R\omega)}=0\}$ with a logarithmically bounded integer basis and $\delta_{X_{i+1}}(B)=\delta_{X_{i+1}}(R)$.
By \Cref{lem:rank-subvariety}, restricting $B\omega$ to $X_i$ cannot increase its rank, so $\delta_{X_i}(B)\ge\delta_{X_{i+1}}(B)=\delta_{X_{i+1}}(R)$.
By the induction hypothesis on $X_i$, there exist $\delta_{X_{i+1}}(R)$ logarithmically bounded integer rows $(v_j,q_j)\in B\subseteq R$ with $\Q$-independent $q_j$-parts and $(q_j\cdot z)|_{X_i}\equiv 0$.
Since each $q_j\cdot z$ is a low polynomial and $\ker\omega\subseteq\ker(R\omega)$ on $\C(X_{i+1})$, we have $\dd(q_j\cdot z)|_{\ker\omega}=0$ on $\C(X_{i+1})$.
Constant transport~\eqref{eq:chain-transport} gives $(q_j\cdot z)|_{X_{i+1}}\equiv 0$, completing the induction.

Applying this to $R=\Q^d\times\{0\}$ forces $\delta_X(\Q^d\times\{0\})=0$ (as every row has $q=0$), so $\rk_X(\dd U/U)=d$ and $d\le t\le d+s$.
Finally, suppose every $h$-element $I\subseteq\{1,\dots,2s\}$ admits a nonzero low polynomial $P_I$ vanishing at $(U,(z,V)_I)$.
If $t\ge d+h$, then from the formula $\omega=(\dd U/U,\ \dd z-\dd V/V)$ we can extend the $d$ independent forms $\dd U/U$ by $h$ forms from $\{\dd z_j,\dd V_j\}$ to a linearly independent set over $\C(X)$, giving an $h$-element subset $I$.
In characteristic $0$, pick a lowest-order partial derivative of $P_I$ that is nonzero at $(U,(z,V)_I)$; its order is positive (for $h=0$ and $d=0$, a nonzero constant cannot vanish), so stepping back one derivative gives a partial derivative $Q$ vanishing at $(U,(z,V)_I)$ with at least one partial derivative nonzero there.
By \Cref{lem:cut-arith}(iv), $Q$ is low, so $Q|_X\equiv 0$; differentiating $Q$ on $\C(X)$ contradicts the linear independence of $\dd U$ and $\dd(z,V)_I$.
Hence $d\le t\le d+h-1$, forcing $h\ge 1$ and $\delta_X(\Q^{d+s})=d+s-t\ge s-h+1$.
\end{proof}

\section{Proof of the Main Lifting Theorem and First Derivation of Arithmetic Distance}\label{sec:main-thm}

We now assemble the coarse-scale arithmetic results of \Cref{sec:kummer} with the arbitrary-precision refinement and projection engines of \Cref{sec:refinement,sec:diff-proj} to prove \Cref{thm:main-lifting}, \Cref{cor:fixed-lifting}, and \Cref{cor:distance-arbitrary}.

\subsection{Proof of the arbitrary-precision lifting theorem}\label{sec:proof-main-lifting}

\begin{proof}[Proof of \Cref{thm:main-lifting}]
Take the union of the fixed finite true lists of set-theoretic sentences required by \Cref{in:algebraic,in:comparison} and \Cref{sec:alg-analysis,sec:refinement,sec:diff-proj,sec:kummer}, together with the elementary universal truths governing complex conjugation, heights, elementary real/complex functions, and finite polynomial operations.
This produces a single finite true list $T_{\mathrm{all}}$ independent of all dimensions and inputs.
Formulate the conclusion of \Cref{thm:main-lifting} as a single pure first-order set-theoretic formula $H((d,s,r),b)$ in which the public data and $T\ge u=X^b$ are universally quantified first, followed by the existential choice of the single point $z'\in\C^s$, followed by universal quantification over all $2(d+2s)$-variate budget-$X$ polynomials $P$, all short exact integer rows $v$, and all $0\le h\le s$ with their covering families.
No external concepts (standardness, lowness, cut $D$, or gap) appear in $H((d,s,r),b)$.

By \Cref{lem:extraction} (taking the maximum of the extracted recursive threshold with $8$), it suffices to fix standard integers $d,s,r\in\N$, an arbitrary countably saturated model $\cM\models T_{\mathrm{all}}$, and an arbitrary internal integer $b\in\omega^{\cM}$ exceeding every standard natural number, and prove $H((d,s,r),b)$ in $\cM$.

Fix any internal public datum $(a,\alpha,n,M,z)$ with parameter $X\ge 2$ and any internal real number $T\ge u := X^b$.
Set $D=\{t\in\R_{\ge 0} : t\le u^{o(1)}\}$.
Since $X\ge 2$ and $b$ is infinite, $u$ exceeds every standard natural number, $X\in D$ (as $X=u^{1/b}\le u^\epsilon$ for every standard rational $\epsilon>0$), and $\log u = b\log X\in D$ (as $b\log X\le u^\epsilon$ for every standard $\epsilon>0$).
Define the internal precision parameter
\[
  \Lambda = \frac{T}{u^{1/4}} \ge u^{3/4} \ge 1.
\]
Note that $\Lambda$ may be arbitrarily large (far outside any standard power of $u$).
Every high-precision step below uses the cut $\Lambda D$ via \Cref{thm:refinement-engine}; \Cref{in:comparison} is never invoked at precision $\Lambda$.

\emph{Step 1: Arbitrary-precision lifting, two-sided separation, and short exact relations.}
The tuple $(a,\alpha)$ is low, $n_i\ge u$ and $M_{j\ell}$ have $\log^+$ bounded by $X\in D$, $|U_i|=1$, and $z_j,V_j(z)^{\pm 1}$ have $\log^+$ bounded by $X\in D$.
Applying \Cref{prop:real-imag-gap-graph} at $g=0$ gives a $1$-congruent real-imaginary $1$-gap graph point for $(U,\eta)$ ($\eta_j=\prod_\ell\alpha_\ell^{M_{j\ell}}$).
Applying \Cref{thm:refinement-engine}(i) at precision $\Lambda$ yields a $\Lambda$-gap real graph point $p_\Lambda\equiv_\Lambda p(z)$, whose complex coordinates form $x'=(U,z',V(z'))$ with $a,\alpha,n,M$ and the formula for $V$ completely unchanged.

Since the real and imaginary parts of $x'-x$ are $\Lambda$-negligible, \Cref{lem:cut-arith}(i) gives that every coordinate of $x'-x$ is $\Lambda$-negligible, hence
\[
  \|x'-x\|_\infty \le e^{-\Lambda} = \exp(-T/u^{1/4}),
\]
proving~\textup{(i)}.

Let $P$ be any $2(d+2s)$-variate budget-$X$ polynomial.
It has at most $(1+\lfloor X\rfloor)^{2(d+2s)}$ coefficients, each with logarithmic height at most $X$, lying in a number field of degree at most $X$, so its affine height is at most $(1+\lfloor X\rfloor)^{2(d+2s)} X \in D$; thus $P$ is low.
By \Cref{lem:cut-arith}(v), rewriting $P(x,\bar x)$ in the real and imaginary coordinates $p(z)=(\RePart x,\ImPart x)$ yields a low polynomial $P_{\R}$ (over a varying number field, without requiring any joint field across different $P$).
By \Cref{thm:refinement-engine}(i), $P(x',\overline{x'})=0$ holds if and only if $P(x,\bar x)$ is $\Lambda$-negligible.
Consequently:
\begin{itemize}
\item if $P(x',\overline{x'})=0$, then $P(x,\bar x)$ is $\Lambda$-negligible, so $|P(x,\bar x)|\le e^{-\Lambda}=e^{-T/u^{1/4}}$;
\item if $P(x',\overline{x'})\ne 0$, then both $P(x,\bar x)$ and $P(x',\overline{x'})$ have $\Lambda$-moderate inverses; hence $\log^+|P(x,\bar x)^{-1}|$ and $\log^+|P(x',\overline{x'})^{-1}|$ belong to $\Lambda D$, so each is at most $\Lambda u^{1/16} < \Lambda u^{1/8} = T/u^{1/8}$, giving
\[
  \min\bigl\{|P(x,\bar x)|,\,|P(x',\overline{x'})|\bigr\} > e^{-T/u^{1/8}}.
\]
\end{itemize}
Taking the contrapositive of the second implication immediately yields the threshold $|P(x,\bar x)|\le e^{-T/u^{1/8}}\implies P(x',\overline{x'})=0$ (which in particular covers $|P(x,\bar x)|\le e^{-T}$). This proves~\textup{(ii)}.

For~\textup{(iii)}, let $0\ne v\in\Z^s$ satisfy $v\cdot z=0$ and $L(v)\le sX+b\log X$.
Since $sX+b\log X\in D$, the linear polynomial $v\cdot\zeta$ is low (degree $1$, rational coefficients with $\log^+\le L(v)\in D$) and vanishes at $z$, so it is $\Lambda$-negligible at $x$ and hence vanishes at $x'$, giving $v\cdot z'=0$.

\emph{Step 2: Shared-column row budget under $h$-tuple covering.}
Suppose $0\le h\le s$ and every $h$-element subset $I\subseteq\{1,\dots,2s\}$ admits a nonzero $(d+h)$-variate budget-$X$ polynomial $P_I$ (without conjugates) satisfying $|P_I(U,w_I(z))|\le e^{-T}$.
Viewing each $P_I$ as a $2(d+2s)$-variate budget-$X$ polynomial (independent of the remaining coordinates and conjugates), \textup{(ii)} yields $P_I(U,w_I(z'))=0$ for every $I$.

Since $\|x'-x\|_\infty\le e^{-\Lambda}$, we have $|z'_j|\le e^X+1$, $|V_j(z')|\le e^X+1$, and $|V_j(z')|\ge e^{-X}-e^{-\Lambda}\ge e^{-X}/2$, so $U_i^{\pm 1},z'_j,V_j(z')^{\pm 1}$ are all logarithmically bounded.
Applying \Cref{thm:exact-locus-rank-defect} directly to $x'=(U,z',V(z'))$ shows that $h\ge 1$ (which already excludes $h=0$ when $s=0$), and that on the complex exact low locus $Z$ of $x'$, setting $p=h-1$, we have
\[
  \delta_Z(\Q^s) = d + s - \rk_Z\Bigl(\frac{\dd U}{U},\ \dd z - \frac{\dd V}{V}\Bigr) \ge s - h + 1 = s - p.
\]

Now consider the doubled tuple $\widehat x'=(U,(z',-z'),(V(z'),V(z')^{-1}))$ at $x'$ (with shift matrix $\binom{M}{-M}$).
Applying \Cref{prop:real-imag-gap-graph} at $g=0$ to $\widehat x'$ supplies a $1$-congruent real-imaginary $1$-gap graph point for $\widehat x'$, fulfilling the hypothesis of \Cref{thm:chain-monomial-proj}(ii) at $x'$.
Applying \Cref{thm:chain-monomial-proj}(ii) to $x'$ with $L=\Q^s$ produces a subspace $L_*\subseteq\Q^s$ admitting a \emph{small} integer $\Q$-basis such that, writing $Z_0$ for the $g=0$ complex residue low locus of $x'$:
\begin{itemize}
\item $\delta_{Z_0}(L_*) = \delta_Z(\Q^s) \ge s-p$; and
\item every logarithmically bounded integer row $q\in L_*$ with $(q\cdot z)|_{Z_0}\equiv 0$ satisfies $(q\cdot z)|_Z\equiv 0$, hence $q\cdot z'=0$.
\end{itemize}
(Notice that this step does \emph{not} assume $x'$ has $g=0$-gap; $x'$ only has $\Lambda$-gap.)

Apply \Cref{prop:base-shared-rows}(ii) at $g=0$ to $x'$ and $L_*$.
We obtain $s-p$ linearly independent integer rows $q_1,\dots,q_{s-p}\in L_*$ over $\Q$ such that $(q_i\cdot z)|_{Z_0}\equiv 0$ (hence $q_i\cdot z'=0$ by the transfer property above) and
\[
  \prod_{i=1}^{s-p}(2+\|q_i\|_\infty) \le u^{o(1)} \prod_{\nu=1}^k A'_\nu,
\]
where $k=\min(p,d+r+1)$ and $A'_1\ge\cdots\ge A'_{d+r+1}$ is the descending rearrangement using $\max(1,\|z'\|_\infty)$ in place of $\max(1,\|z\|_\infty)$.
Because $\|z'-z\|_\infty\le e^{-\Lambda}\le 1$, we have $\max(1,\|z'\|_\infty)\le 2\max(1,\|z\|_\infty)$, so the largest $k$-term subproduct $\prod_{\nu=1}^k A'_\nu$ is at most $2\prod_{\nu=1}^k A_\nu$.
Absorbing the factor $2$ into $u^{o(1)}$, relaxing $u^{o(1)}\le u = X^b$, and taking logarithms gives
\[
  \sum_{i=1}^{s-p} L(q_i) \le \sum_{\nu=1}^k \log A_\nu + b\log X \le kX + b\log X \le u^{1/8} = X^{b/8},
\]
since $A_\nu\le e^X$ and $kX+b\log X\in D$.
Finally, for each $1\le i\le s-p$ (with $s\ge h\ge 1$), $(X+s+L(q_i))^4+\log s+L(q_i)\in D$, hence is strictly less than $u^{1/2}<u^{3/4}\le\Lambda$, so
\[
  \|z'-z\|_\infty \le e^{-\Lambda} \le \frac{\exp(-(X+s+L(q_i))^4)}{s(2+\|q_i\|_\infty)}.
\]
This completes the proof of~\textup{(iv)} and of \Cref{thm:main-lifting}.
\end{proof}

\subsection{Immediate corollaries: fixed-precision lifting and separation dichotomy}\label{sec:fixed-cor}

\begin{proof}[Proof of \Cref{cor:fixed-lifting}]
Set $b_2(d,s,r)=B(d,s,r)$ from \Cref{thm:main-lifting}, let $b\ge b_2(d,s,r)$, and apply \Cref{thm:main-lifting} with $T=u=X^b$.
Given a finite small-value covering family $\cF$, for each $(I,P)\in\cF$ we have $|P(U,w_I(z))|\le e^{-u}$; embedding each $P(U,w_I)$ into the $2(d+2s)$-variate variables $(x,\bar x)$ (independent of unused coordinates and conjugates) preserves nonzeroness, degree, heights, and coefficient field, so \Cref{thm:main-lifting}(ii) yields $P(U,w_I(z'))=0$ for every $(I,P)\in\cF$ simultaneously.
Taking $h=s$ in \Cref{thm:main-lifting}(iv) forces $s\ge 1$ (excluding any covering family when $s=0$) and yields $s-(s-1)=1$ nonzero integer row $q=q_1\in\Z^s$ satisfying~\eqref{eq:fixed-lifting}.

For the dichotomy, fix a public datum with $b\ge b_2(d,s,r)$.
If no $I\in\cI_s$ satisfies $|P(U,w_I(z))|>e^{-X^b}$ for all admissible tests $P$, pick one counterexample $P_I$ for each of the $\binom{2s}{s}$ subsets $I\in\cI_s$; this forms a finite small-value covering family $\cF$.
By the first part, $s\ge 1$ and there exist $z'\in\C^s$ and $0\ne q\in\Z^s$ satisfying~\eqref{eq:fixed-lifting}, whence
\[
  |q\cdot z| = |q\cdot(z-z')| \le s\|q\|_\infty\|z-z'\|_\infty
  \le \frac{\|q\|_\infty}{2+\|q\|_\infty}\exp(-(X+s+L(q))^4) < \exp(-(X+s+L(q))^4). \qedhere
\]
\end{proof}

\subsection{First derivation of the arithmetic distance lower bound}\label{sec:first-q135}

\begin{proof}[Proof of \Cref{cor:distance-arbitrary}]
Set $b_1(d,s,r)=\max\{B(d,s,r),8(s+1)\}$, fix an integer $b\ge b_1(d,s,r)$ and a public datum with $X\ge 2$, and write $H=X^b$, $k=\min(\max\{s-1,0\},d+r+1)$, and $R_* = kX + b\log X$.

We first verify $R_*\le H$. Since $k\le s$, $b\ge 8(s+1)\ge 8$, and $X\ge 2$, we have
\[
  kX \le sX \le 2^{s} X \le \tfrac{1}{2} X^{8(s+1)} \le \tfrac{1}{2} H,
  \qquad
  b\log X \le \tfrac{1}{2} X^b = \tfrac{1}{2} H
\]
(for the second bound, $g(b,X)=\frac{1}{2}X^b - b\log X$ satisfies $g(8,2)=128-8\log 2>0$ and $\partial_b g = (\frac{1}{2}X^b-1)\log X > 0$, $\partial_X g = \frac{b}{X}(\frac{1}{2}X^b - 1)>0$ for all $b\ge 8, X\ge 2$).
Hence $R_*\le H$.
For every finite $R\ge 0$, the set $\{q\in\Z^s : L(q)\le R\}$ is finite, so $\Delta_R(z)\in[0,1]$ is nonincreasing in $R$ (with $\Delta_R(z)=1$ when $s=0$).
Since $R_*\le H$ and $H^{1/4}\le H$, the second inequality $e^{-H}\Delta_{R_*}(z)^{H^{1/4}}\ge e^{-H}\Delta_H(z)^H$ follows immediately (including when $\Delta_{R_*}(z)=0$).
If $\Delta_{R_*}(z)=0$, any $I\in\cI_s$ satisfies the first inequality trivially.

Assume now that $\delta := \Delta_{R_*}(z)>0$, and set
\[
  T = H - H^{1/4}\log\delta \ge H.
\]
Suppose for contradiction that for every $I\in\cI_s$ there exists an admissible $(d+s)$-variate test $P_I$ (without conjugates, over possibly varying number fields) such that
\[
  |P_I(U,w_I(z))| \le e^{-H}\delta^{H^{1/4}} = e^{-T}.
\]
Apply \Cref{thm:main-lifting}(iv) with $u=H$, precision $T\ge H$, and $h=s$ (noting that $n_i\ge H$ is unchanged and never required to exceed $T$).
If $s=0$, \Cref{thm:main-lifting}(iv) immediately contradicts the existence of a covering test $P_\varnothing$.
If $s\ge 1$, then $p=s-1$, $k=\min(s-1,d+r+1)$, and every $A_\nu\le e^X$, so \Cref{thm:main-lifting}(i) and~\textup{(iv)} yield a lifted point $z'\in\C^s$ and a single nonzero integer row $q=q_1\in\Z^s$ satisfying
\[
  q\cdot z'=0,\qquad L(q)\le kX + b\log X = R_*,\qquad L(q)\le X^{b/8}=H^{1/8},
\]
and
\[
  \|z'-z\|_\infty \le e^{-T/H^{1/4}} = e^{-H^{3/4}}\,\delta.
\]
(In particular, \Cref{thm:main-lifting}(iv) itself enforces $L(q)\le R_*$ and $L(q)\le H^{1/8}$, so no extra minimum with $H^{1/8}$ is needed in the definition of $R_*$.)
Because $0\ne q\in\Z^s$ has $L(q)\le R_*$, the definition of $\Delta_{R_*}(z)$ gives
\[
  \delta \le |q\cdot z| = |q\cdot(z-z')| \le s\|q\|_\infty\|z-z'\|_\infty
  \le s\exp(H^{1/8}-H^{3/4})\,\delta.
\]
Setting $v = H^{1/8} = X^{b/8} \ge 2^{s+1}$, we have $\log s + v \le 2v < v^6 = H^{3/4}$ (since $v\ge 4$), whence $s\exp(H^{1/8}-H^{3/4})<1$, contradicting $\delta>0$.
Therefore some $I\in\cI_s$ satisfies $|P(U,w_I(z))| > e^{-H}\Delta_{R_*}(z)^{H^{1/4}}$ for every admissible test $P$.
\end{proof}

\section{Second Derivation of Arithmetic Distance from Fixed-Precision Lifting Alone}\label{sec:cond-q135}

In this section we prove \Cref{thm:distance-fixed}: fixed-precision common exact lifting~\eqref{eq:fixed-lifting} alone, combined with \Cref{in:algebraic}, already implies the quantitative arithmetic distance lower bound (at a changed dimension-dependent recursive exponent), without invoking \Cref{in:comparison} (\cite[Theorem~7.6]{OAI}) or the arbitrary-precision statement \Cref{thm:main-lifting}.

\subsection{Effective elimination and upgrading fixed-precision lifting}\label{sec:lifting-upgrade}

Say that a nonzero algebraic polynomial has \emph{budget $H$} if its total degree, the absolute logarithmic Weil height of every coefficient, and the absolute degree of some number field containing all of its coefficients are each at most $H$.

\begin{lemma}[Companion-matrix elimination from separated base coordinates]\label{lem:companion-elim}
Let $k\in\N$, $m\in\Z_{\ge 1}$, $N=k+m$, $Y\ge 2$, $K=Y^{8(N+1)}$, and $T\ge K^4$.
Let $x=(y,v)\in\C^k\times\C^m$ satisfy $\|x\|_\infty\le e^Y$, and assume that every $k$-variate budget-$K$ polynomial $G$ satisfies $|G(y)|>e^{-T}$ (when $k=0$, this applies to nonzero algebraic constants of budget $K$).
For each $1\le j\le m$, let $f_j(B,Z_j)$ be a budget-$Y$ polynomial in $k+1$ variables with $\deg_{Z_j}f_j\ge 1$.
Suppose $x'=(y',v')\in\C^k\times\C^m$ satisfies
\[
  \|x'-x\|_\infty \le e^{-8T}, \qquad f_j(y',v'_j)=0 \quad (1\le j\le m).
\]
Then for \emph{every} $N$-variate budget-$Y$ polynomial $P$ (over any varying budget-$Y$ number field),
\[
  |P(x)|\le e^{-8T} \implies P(x')=0.
\]
\end{lemma}

\begin{proof}
Fix such a polynomial $P$. The compositum of the coefficient fields of $f_1,\dots,f_m,P$ has absolute degree at most $Y^{m+1}\le K$.
Put $D=\lfloor Y\rfloor$, $d_j=\deg_{Z_j}f_j\ge 1$, and write
\[
  f_j(B,Z_j) = c_j(B)Z_j^{d_j} + \sum_{a<d_j} f_{j,a}(B)Z_j^a,
  \qquad F = \prod_{j=1}^m c_j^D,
  \qquad R = \prod_{j=1}^m d_j \le Y^N,
\]
where each leading coefficient $c_j(B)$ is nonzero.

\emph{Elimination polynomial.}
On the $R$-dimensional space with basis indexed by multi-indices $a=(a_1,\dots,a_m)$ ($0\le a_j<d_j$, representing $Z^a$), define $R\times R$ polynomial matrices $A_j(B)$ representing multiplication by $c_j(B)Z_j$ modulo $f_j$ on the column basis (so the $a$-th column gives the image of $e_a$): the $a$-th column of $A_j(B)$ is $c_j(B)e_{a+e_j}$ when $a_j+1<d_j$, and $-\sum_{b<d_j} f_{j,b}(B) e_{a+(b-a_j)e_j}$ when $a_j+1=d_j$.
Let $\lambda$ be the row vector with entries $(v')^a$ (whose $0$-th entry is $1$).
Since $f_j(y',v'_j)=0$, multiplying $\lambda$ on the right by $A_j(y')$ evaluates each column inner product and gives $\lambda A_j(y') = c_j(y')v'_j\lambda$ for all $1\le j\le m$.
Writing $P(B,Z)=\sum_{\alpha,\beta} p_{\alpha,\beta} B^\alpha Z^\beta$ and multiplying matrices in increasing order of $j$, put
\begin{align*}
  A(B) &= \sum_{\alpha,\beta} p_{\alpha,\beta} B^\alpha \prod_{j=1}^m c_j(B)^{D-\beta_j} A_j(B)^{\beta_j},\\
  H(B,W) &= \det\bigl(W F(B)I_R - A(B)\bigr) = \sum_{a=0}^R G_a(B)W^a.
\end{align*}
Then $G_R = F^R\not\equiv 0$, $\lambda A(y') = F(y')P(x')\lambda$, and hence $H(y',P(x'))=0$ (requiring neither $c_j(y')\ne 0$ nor simplicity of roots).

\emph{Budget check.}
We verify that every nonzero $G_a(B)$ has budget $K$.
Set $V=(D+1)^N\le Y^{2N}$, and treat all coefficients of $f_1,\dots,f_m,P$ as at most $(m+1)V$ independent formal indeterminates.
Each entry of $A(B)$ has $B$-degree at most $D+mD^2$ and total degree in the coefficient indeterminates at most $1+mD$, so $G_a(B)$ has $B$-degree at most $R(D+mD^2)\le K$ and coefficient-indeterminate degree at most $R(1+mD)$.
For integer formal polynomials, the $\ell^1$-norm (sum of absolute values of coefficients) is subadditive and submultiplicative.
Each $c_j$ and each entry of $A_j$ has $\ell^1$-norm at most $V$.
Multiplying $mD$ scalar or matrix factors (size $R\times R$) gives entry $\ell^1$-norm at most $(RV)^{mD}$ (also covering $\beta=0$, where $V^{mD}\le(RV)^{mD}$); summing over the at most $V$ terms of $P$, adding $WF I_R$, and expanding the $R\times R$ determinant yields an $\ell^1$-norm bound
\[
  S = R!\bigl(2V(RV)^{mD}\bigr)^R
\]
for every coefficient of $G_a(B)$ viewed as an integer polynomial in the input coefficients.
Evaluating an integer polynomial of total degree $\le J$ and $\ell^1$-norm $\le S$ at algebraic numbers $\gamma_i$ yields a value of height at most $\log S + J\sum_i h(\gamma_i)$ (archimedean places give $S\prod_i\max(1,|\gamma_i|_v)^J$; non-archimedean places drop $S$).
Thus each coefficient of $G_a$ has height at most $\log S + R(1+mD)(m+1)VY$.
Using $\log(R!)\le R\log R$, $\log 2 - 1 - mD < 0$, and $1+\log(RV)\le RV$, we have $\log S \le R(1+mD)(1+\log(RV)) \le R(1+mD)RV$.
Since $V\le Y^{2N}$, $R\le Y^N$, $m+1\le N+1\le 2^N\le Y^N$, and $1+mD\le (N+1)Y\le Y^{N+1}$, the height bound is at most
\[
  Y^N Y^{N+1}\bigl(Y^{3N} + Y^{3N+1}\bigr) \le Y^{5N+3} < Y^{8(N+1)} = K.
\]
Hence every nonzero $G_a$ has budget $K$.

\emph{From small value to exact zero.}
For any $N$-variate budget-$K$ polynomial $Q$, each coefficient has modulus at most $e^{K^2}$ by~\eqref{eq:height-embed}, and $\|x\|_\infty,\|x'\|_\infty\le e^Y+1\le e^{2K}$.
Since $Q$ has at most $(K+1)^N$ monomials of degree $\le K$ and $N\le K$ (as $K=Y^{8(N+1)}\ge 2^{8N+8}$), both $|Q(x)|,|Q(x')|\le (K+1)^N e^{K^2} e^{2K^2} \le e^{5K^2}$ and $|Q(x)-Q(x')|\le K(K+1)^N e^{3K^2}\|x-x'\|_\infty\le e^{5K^2}\|x-x'\|_\infty$, with $5K^2\le T$.
Let $a_0$ be the smallest index with $G_{a_0}\not\equiv 0$.
By base-coordinate separation and the perturbation bound, $|G_{a_0}(y')|>e^{-T}-e^{5K^2-8T}>e^{-T}/2$, while $|G_b(y')|\le e^{5K^2}\le e^T$ for all $b$.
If $|P(x)|\le e^{-8T}$, then $|P(x')|\le e^{-8T}+e^{5K^2-8T}<e^{-6T}$.
Were $P(x')\ne 0$, dividing $H(y',P(x'))=0$ by $P(x')^{a_0}$ and isolating $G_{a_0}(y')$ would yield
\[
  |G_{a_0}(y')| \le R e^T |P(x')| < K e^T e^{-6T} < e^{-T}/2,
\]
contradicting $|G_{a_0}(y')|>e^{-T}/2$. Hence $P(x')=0$.
\end{proof}

\begin{lemma}[Conjugate norm and denominator clearing]\label{lem:norm-clear}
Let $N\in\N$, $Y\ge 2$, and $K=Y^{8(N+1)}$.
For every nonzero $N$-variate budget-$Y$ polynomial $P$, there exists a nonzero integer polynomial $P^*\in\Z[X_1,\dots,X_N]$ such that:
\begin{enumerate}
\item[\textup{(i)}] $P^*$ has total degree and every coefficient height at most $K$, and each variable appears with positive degree in $P^*$ if and only if it does in $P$;
\item[\textup{(ii)}] for every $x\in\C^N$ with $\|x\|_\infty\le e^Y$, we have $|P^*(x)|\le e^K|P(x)|$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $E\subset\C$ be the budget-$Y$ coefficient field of $P$, of degree $l=[E:\Q]\le Y$, and form the product over all embeddings $Q=\prod_{\sigma:E\hookrightarrow\C}\sigma(P)$.
Working in a finite Galois closure of $E/\Q$, every automorphism permutes the embeddings, so $Q\in\Q[X_1,\dots,X_N]$ is nonzero and preserves positive degree in every variable, with total degree at most $lY\le Y^2$.
Set $V=(1+\lfloor Y\rfloor)^N\le Y^{2N}$. Each coefficient $q$ of $Q$ is a sum of at most $V^l$ products of $l$ conjugates of coefficients of $P$; bounding archimedean places by $V^l$ times the product of $\max(1,|\sigma(c)|_v)$ and non-archimedean places by maxima (using Galois invariance of Weil height) gives
\[
  h(q) \le l\log V + l V Y \le 2 Y^{2N+2} \le Y^{2N+3}
\]
(using $\log V\le V\le VY$, also valid when $N=0$).
Since $Q$ has at most $(1+Y^2)^N\le Y^{3N}$ monomials and each rational coefficient $q=a/b$ (reduced) has $\log|b|\le h(q)$, the product $D$ of all positive denominators satisfies $\log D\le Y^{3N}\cdot Y^{2N+3}=Y^{5N+3}$.
Set $P^*=DQ\in\Z[X_1,\dots,X_N]$; its coefficients have height at most $Y^{5N+3}+Y^{2N+3}\le K$.
At every embedding $\sigma$, \eqref{eq:height-embed} gives $|\sigma(c)|\le e^{lY}\le e^{Y^2}$, and each monomial of $x$ has modulus at most $e^{Y^2}$, so $|\sigma(P)(x)|\le V e^{2Y^2}$.
Factoring out the identity embedding gives
\[
  |P^*(x)| \le |P(x)|\exp\bigl(Y^{5N+3} + l(\log V + 2Y^2)\bigr) \le |P(x)|e^K,
\]
since $Y^{5N+3}+Y^{2N+1}+2Y^3\le 4Y^{5N+3}\le Y^{5N+5}\le K$.
\end{proof}

\begin{proposition}[Equivalence of single-integer-test lifting and full-coordinate protection]\label{prop:lifting-upgrade}
Using \Cref{def:public-data} and writing $x=(U,w(z))$, $x'=(U,w(z'))$, say that $(z',q)$ satisfies the \emph{standard lifting bounds} for $(d,s,r,X,b)$ if $s\ge 1$, $z'\in\C^s$ (keeping $a,\alpha,n,M$ and the formula for $V$ fixed), and $0\ne q\in\Z^s$ satisfy
\[
  q\cdot z'=0,\qquad L(q)\le X^{b/8},\qquad
  \|z'-z\|_\infty \le \frac{\exp(-(X+s+L(q))^4)}{s(2+\|q\|_\infty)}
\]
(when $s=0$, assertions demanding $(z',q)$ mean that the small-value covering hypothesis is impossible).
Then the following statements (each asserting the existence of a total recursive function $b:\N^3\to\Z_{\ge 8}$ valid for all $(d,s,r)$, all $X\ge 2$, and all public data) are equivalent:
\begin{enumerate}
\item[\textup{(1)}] Whenever each $I\in\cI_s$ is assigned exactly one admissible \emph{integer-coefficient} test $P_I$ with $|P_I(U,w_I(z))|\le e^{-X^b}$, there exist $(z',q)$ satisfying the standard lifting bounds with $P_I(U,w_I(z'))=0$ for all $I\in\cI_s$.
\item[\textup{(2)}] For every finite small-value covering family $\cF$ (every $I\in\cI_s$ appearing at least once, $|P(U,w_I(z))|\le e^{-X^b}$ for all $(I,P)\in\cF$), there exist $(z',q)$ satisfying the standard lifting bounds~\eqref{eq:fixed-lifting} with $P(U,w_I(z'))=0$ for all $(I,P)\in\cF$.
\item[\textup{(3)}] For every finite small-value covering family $\cF$, there exist $(z',q)$ satisfying the standard lifting bounds such that \emph{every} $(d+2s)$-variate budget-$X$ polynomial $P$ (over any varying budget-$X$ number field, not required to belong to $\cF$) satisfies
\[
  \min\bigl\{|P(x)|,\,|P(x')|\bigr\} \le e^{-X^b} \implies P(x')=0.
\]
\end{enumerate}
Moreover, the total recursive exponent for~\textup{(3)} at $(d,s,r)$ is computed explicitly from the exponents of~\textup{(1)} at $(d,s,r)$ and $(d,0,r)$ alone, by purely elementary algebraic elimination.
\end{proposition}

\begin{proof}
$(3)\Rightarrow(2)\Rightarrow(1)$ is immediate (embedding $(d+s)$-variate tests into $d+2s$ variables).
Assume~(1), and denote its recursive exponents at $(d,s,r)$ and $(d,0,r)$ by $B\ge 8$ and $B_0\ge 8$.
Put $N=d+2s$ and $a=8(N+1)$, and define powers of $X$ by
\[
  R_0 = X,\qquad S_i = R_i^a\ (0\le i\le s),\qquad R_{i+1}=S_i^a\ (0\le i<s),
\]
\[
  T_s = X S_s^{B_0},\qquad T_i = X T_{i+1}^B\ (i=s-1,\dots,0),\qquad X^b = T_0.
\]
The exponent $b\ge 8$ is a total recursive integer function of $(d,s,r,B,B_0)$ independent of $X$, satisfying $T_i\ge R_i^4$, $T_i\ge 16T_{i+1}$, $T_{i+1}\ge R_{i+1}^4\ge S_i$, and $T_i-S_i\ge T_{i+1}^B$ for all $i<s$.

Fix a public datum for this $b$ and a small-value covering family $\cF$.
Call $J\subseteq\{1,\dots,2s\}$ \emph{separated at level $i$} ($0\le i\le s$) if $|G(U,w_J(z))|>e^{-T_i}$ for every $(d+|J|)$-variate budget-$R_i$ polynomial $G$.
Separation passes to subsets, and level-$(i+1)$ separation implies level-$i$ separation.
We claim $\varnothing$ is separated at level $s$: otherwise, pick a $d$-variate budget-$R_s$ polynomial $G$ with $|G(U)|\le e^{-T_s}$, and apply \Cref{lem:norm-clear} to obtain a budget-$S_s$ integer polynomial $G^*$ with $|G^*(U)|\le e^{S_s-T_s}\le e^{-S_s^{B_0}}$ (as $|U_i|=1$).
Passing to the $(d,0,r)$ datum with parameter $S_s\ge X$ (valid since $n_i\ge T_0\ge S_s^{B_0}$) contradicts~(1) at $(d,0,r)$ (including $d=0$ constants).

On the other hand, $\cF$ implies that no subset $J$ of size $\ge s$ is separated at any level.
If $s=0$, this already contradicts separation of $\varnothing$.
Assume $s\ge 1$. Let $t_i$ be the maximum size of a level-$i$ separated subset, so $s-1\ge t_0\ge t_1\ge\cdots\ge t_s\ge 0$.
By the pigeonhole principle, there exists $0\le i<s$ with $t_i=t_{i+1}$.
Pick a level-$(i+1)$ separated subset $J$ of size $t=t_{i+1}=t_i$, and set $y=(U,w_J(z))$.
For each $j\notin J$, $J\cup\{j\}$ is not level-$i$ separated, so there is a budget-$R_i$ polynomial $g_j(y,w_j)$ with $|g_j(y,w_j(z))|\le e^{-T_i}$; it must have positive degree in $w_j$ by level-$i$ separation of $J$.
By \Cref{lem:norm-clear}, $f_j=g_j^*$ is a budget-$S_i$ integer polynomial of positive degree in $w_j$ with $|f_j(y,w_j(z))|\le e^{S_i-T_i}\le e^{-T_{i+1}^B}$.

Arrange the $m=2s-t$ indices of $\{1,\dots,2s\}\setminus J$ in cyclic order.
For each $j\notin J$, let $I_j$ be the union of $J$ with the $s-t$ consecutive indices starting at $j$.
Because $1\le s-t<m$, $j$ is the unique element of $I_j\setminus J$ whose cyclic predecessor lies outside $I_j\setminus J$, so the sets $I_j$ ($j\notin J$) are pairwise distinct.
Assign $f_j$ (embedded into $I_j$) to each $I_j$, and for every remaining $I\in\cI_s$ pick one $(I,P)\in\cF$ and assign $P^*$ (from \Cref{lem:norm-clear} at budget $R_i$), which satisfies $|P^*(U,w_I(z))|\le e^{S_i-T_0}\le e^{-T_{i+1}^B}$.
Applying~(1) at parameter $T:=T_{i+1}\ge S_i$ and exponent $B$ (valid since $n_i\ge T_0\ge T^B$) yields $(z',q)$ satisfying the standard lifting bounds for $T$---hence also for $X\le T$, as $L(q)\le T^{B/8}\le X^{b/8}$ and replacing $T$ by $X$ only relaxes the distance bound---such that $f_j(y',w_j(z'))=0$ for all $j\notin J$, where $y'=(U,w_J(z'))$.

Finally, $\|z'-z\|_\infty\le e^{-T^4}$, and since $V_j(z')=V_j(z)e^{z'_j-z_j}$ and $|e^w-1|\le |w|e^{|w|}$, we get $\|x'-x\|_\infty \le e^{X+1-T^4}\le e^{-10T} < 1$ (using $X\le T$, $T\ge 4$), so $\|x'\|_\infty\le e^X+1\le e^{2K}$ for $K=R_{i+1}=S_i^a$.
For any $(d+2s)$-variate budget-$X$ polynomial $P$, the perturbation bound of \Cref{lem:companion-elim} shows $|P(x)-P(x')|\le e^{5K^2}\|x'-x\|_\infty\le e^{5K^2-10T}$ (with $5K^2\le T$).
Thus $\min\{|P(x)|,|P(x')|\}\le e^{-T_0}$ implies $|P(x)|\le e^{-T_0}+e^{5K^2-10T}\le e^{-8T}$.
Applying \Cref{lem:companion-elim} with $k=d+t$, $m=2s-t$, $Y=S_i$, $K=R_{i+1}$, and $T=T_{i+1}\ge K^4$ (using level-$(i+1)$ separation of $J$) gives $P(x')=0$.
\end{proof}

\subsection{Initial real-imaginary gap point from fixed-precision lifting alone}\label{sec:c109}

\begin{proposition}[Constructing a $1$-gap real graph point from fixed-precision lifting]\label{prop:initial-gap-from-fixed}
Suppose fixed-precision common exact lifting (\Cref{prop:lifting-upgrade}\textup{(2)}) holds for some total recursive function $b_2$.
Fix the total recursive exponent machine $M_0$ for \Cref{prop:lifting-upgrade}\textup{(3)}, and add its universal truth sentence and Turing-computation axioms (\Cref{rem:turing-theory})---along with the standard universal truths of internal compactness of closed bounded balls, elementary complex analysis, contraction mapping, and \Cref{sec:alg-analysis,sec:refinement}---to the finite true theory of \Cref{in:algebraic}.
In any countably saturated model $\cM$ of this combined theory, at infinite scale $u$ with cut $D=\{t\ge 0: t\le u^{o(1)}\}$ and precision $\lambda=1$:

Let $d,r\ge 0$ and $s\ge 1$ be standard. Let $(a,\alpha)$ be a low tuple of nonzero algebraic numbers with $|a_i|=1$ and $a^v$ not a root of unity for any internal $0\ne v\in\Z^d$.
Let $n_i\ge u$ ($1\le i\le d$) and $M\in\Z^{s\times r}$ be logarithmically bounded internal integers, and let $x=(U,z,V(z))$ with $U_i=a_i^{n_i}$, $V_j(z)=e^{z_j}\prod_\ell \alpha_\ell^{M_{j\ell}}$ have $z,V(z),V(z)^{-1}$ all $1$-moderate.
Suppose every $I\in\cI_s$ admits a nonzero low polynomial taking a $1$-negligible value at $(U,w_I(z))$.
Then there exists a graph point $x_0=(U,z_0,V(z_0))$ (preserving $a,\alpha,n,M$ and $V$) such that $x_0\equiv_1 x$ and $(\RePart x_0,\ImPart x_0)$ has $1$-gap.
\end{proposition}

\begin{proof}
Write $p=(\RePart x,\ImPart x)\in\R^{2(d+2s)}$, and let $Y=Y_1\subseteq\C^{2(d+2s)}$ be the $1$-residue low locus of $p$ given by \Cref{prop:real-gap} (without using \Cref{in:comparison}).
Fix an internal finite list of low defining equations of $Y$ (\Cref{in:algebraic}(ii)).

\emph{Step 1: Doubled system and compactness minimum-distance trick.}
Form a doubled continuous system of dimensions $(d,2s,2r)$ keeping the \emph{same} $d$ discrete bases $a_1,\dots,a_d$ and exponents $n_1,\dots,n_d$ (preserving multiplicative independence!), doubling the shift bases to $(\alpha,\bar\alpha)$ (whose compositum field with $a$ has degree at most the square of the original degree), taking shift matrix $\operatorname{diag}(M,M)$, and taking continuous coordinates $(z,\bar z)$.
Write $(w^+,w^-)$ for the two halves of the $4s$ continuous coordinates (at the input, $(w,\bar w)$ where $w=(z,V(z))$).
Every $2s$-element subset $I'\subseteq\{1,\dots,4s\}$ meets either the first $2s$ or the last $2s$ coordinates in at least $s$ indices.
If it meets the first half in $I\in\cI_s$, assign the given small polynomial $P_I(U,w^+_I)$ (embedded into $I'$).
If it meets the second half in $I\in\cI_s$, take the conjugate-coefficient polynomial $\overline{P_I}(U^{-1},w^-_I)$ (using $\bar U_i=U_i^{-1}$ since $|a_i|=1$) and multiply by $\prod_{i=1}^d U_i^{\deg P_I}$ to clear negative powers of $U$; since $|U_i|=1$, the modulus is unchanged, and multiplying by a monomial preserves nonzeroness (the map on monomial exponents is injective).
This produces a finite list of low covering polynomials for the $(d,2s,2r)$ system taking $1$-negligible values at the input.

Using the formal substitution $x^+=(U,w^+)$, $x^-=(U^{-1},w^-)$, $B(x^+,x^-)=\bigl(\frac{x^++x^-}{2},\frac{x^+-x^-}{2\ii}\bigr)$, pull back every defining equation of $Y$ along $B$, clear negative $U$-powers by multiplying by $\prod_i U_i^{\deg}$, and omit any equation that becomes formally identically zero (any formally vanishing equation already holds identically whenever $U$ is fixed and $x^-=(U^{-1},w^-)$, so omitting it does not affect recovering membership in $Y$).
Every remaining equation is a nonzero $(d+4s)$-variate low polynomial (by \Cref{lem:cut-arith}(v) for the linear substitution $B$, while replacing $U^{-1}$ and multiplying by $\prod_{i=1}^d U_i^{\deg}$ multiplies degrees by at most $d+1$ and merges at most $(1+\deg)^{2(d+2s)}$ monomials, increasing $\haff$ by a term in $D$) taking a $1$-negligible value at $(U,w(z),\overline{w(z)})$.
Let $\mathcal E$ be the internal finite list combining these nonzero pulled-back defining equations of $Y$ with the doubled covering list.

Inside the closed ball $\overline B_\infty((z,\bar z),1)\subset\C^{2s}$, let $\mathcal S$ be the internal closed bounded set of all $(z^+,z^-)$ where every polynomial in $\mathcal E$ vanishes at $(U,w^+(z^+),w^-(z^-))$.
Notice that $\mathcal S$ is defined purely internally \emph{without} mentioning any budget parameter $A$.
Now take any sufficiently large $A\in D$ exceeding the budgets of all data and all polynomials in $\mathcal E$ (an internal finite list, so the maximum budget lies in $D$) as well as $\log^+ n_i,\log^+|M_{j\ell}|,\log^+|z_j|,\log^+|V_j(z)^{\pm 1}|$.
Because $(d,2s,2r)$ is standard, the internal output $c=M_0(d,2s,2r)$ equals a standard integer (\Cref{rem:turing-theory}), so $A^c\in D$, giving $A^c\le u\le n_i\le e^A$ and $|P|\le e^{-A^c}$ for every $P\in\mathcal E$.
Applying \Cref{prop:lifting-upgrade}(3) at parameter $A$ produces a point $(z^+,z^-)\in\mathcal S$ at distance at most $e^{-A^4}\le 1$ from $(z,\bar z)$.
Hence $\mathcal S$ is nonempty, and its minimum distance $d_{\min}$ to $(z,\bar z)$ satisfies $d_{\min}\le e^{-A^4}$ for every sufficiently large $A\in D$.
Therefore $d_{\min}$ is $1$-negligible!
Pick a minimizing point $(z_*^+,z_*^-)\in\mathcal S$; then $x_*^+=(U,w^+(z_*^+))$ and $x_*^-=(U^{-1},w^-(z_*^-))$ differ $1$-negligibly from $(U,w(z))$ and $(U^{-1},\overline{w(z)})$, so $b_*=B(x_*^+,x_*^-)$ belongs to $Y$ and satisfies $b_*\equiv_1 p$.
By \Cref{prop:real-gap}(iii), the (possibly complex) point $b_*$ has $1$-gap.

\emph{Step 2: Restoring reality by conjugate-symmetric contraction.}
Allow $b\in\C^{2(d+2s)}$ with $B^{-1}(b)=(x^+,x^-)$, and on a ball around $p$ of $1$-moderate inverse radius define
\[
  \phi_x(U',z',V') = \Bigl(\log\frac{U'}{U},\ z'-z-\log\frac{V'}{V(z)}\Bigr),
  \qquad
  \Phi(b) = B\bigl(\phi_x(x^+),\,\phi_{\bar x}(x^-)\bigr),
\]
so $\Phi(\bar b)=\overline{\Phi(b)}$, $\Phi(b_*)=0$, $\Phi=0$ is equivalent to both exact graph equations, $\dd\Phi$ is low rational, and $D\Phi,D^2\Phi$ are $1$-moderate on a shrunk ball.
Apply \Cref{lem:regular-chart} (which uses only \Cref{in:algebraic}) to any real $1$-gap representative $a\in\R^{2(d+2s)}$ of $p$ (whose complex exact low locus is $Y=Y_1$ by \Cref{prop:real-gap}(i)) to obtain $c=2(d+2s)-\dim Y$ low \emph{real-algebraic} defining equations $P$ and a low real-algebraic polynomial $g$ cutting out $Y$ smoothly on $\{g\ne 0\}$; since $b_*$ is low-generic on $Y$, we have $g(b_*)\ne 0$.
Set $G=(P,\Phi)$; pick a maximal nonzero minor of $DG(b_*)$ with selected rows $F$ (containing all of $P$) and selected columns $J$, and denote the unselected columns by $K$.
Because $b_*$ has $1$-gap, $A=D_J F(b_*)$ has $1$-moderate inverse, and every higher minor vanishes identically on $Y$.
Choose $R_0\in(0,1]$ with $1$-moderate inverse so that on $\overline B_\infty(b_*,R_0)$ all open conditions hold (including $g\ne 0$ and membership in the domain of $\Phi$), $F=0$ implies $P=0$ and $\ker DF=\ker DG$, and $\|A^{-1}(D_J F(b)-A)\|\le 1/2$.

Decompose points as $b=(v,u_{\mathrm{free}})$ along $(J,K)$, writing $b_*=(v_*,u_*)$ and $p=(v_p,u_p)$ (both $v_p,u_p$ real).
For each $\tau\in[0,1]$, set $u(\tau)=(1-\tau)u_*+\tau u_p$ (so $\|u(\tau)-u_*\|_\infty$ is $1$-negligible), and iterate $v\mapsto v - A^{-1}F(v,u(\tau))$ on the closed ball $B_v=\overline B_\infty(v_*,R_0/2)$.
This is a contraction of ratio $\le 1/2$ with $1$-negligible first step from $v_*$, giving a unique $C^1$ path $v(\tau)\in B_v$ with $F(v(\tau),u(\tau))=0$ and $\|v(\tau)-v_*\|_\infty$ being $1$-negligible.
Since $\ker DF=\ker DG$ along $\{F=0\}$, $G(v(\tau),u(\tau))$ stays constant and equals $G(b_*)=0$.
Set $b_1=(v(1),u_p)$, so $\overline{b_1}=(\overline{v(1)},u_p)$ because $u_p$ is real.
Moreover, because $v_p$ is real,
\[
  \|\overline{v(1)}-v_*\|_\infty
  \le \|\overline{v(1)}-v_p\|_\infty + \|v_p-v_*\|_\infty
  = \|v(1)-v_p\|_\infty + \|v_p-v_*\|_\infty
  \le \|v(1)-v_*\|_\infty + 2\|v_p-v_*\|_\infty,
\]
which is $1$-negligible and hence strictly less than $R_0/2$, so $\overline{v(1)}\in B_v$ and $\overline{b_1}\in\overline B_\infty(b_*,R_0)$ lies in the domain of $F$.
Therefore $F(\overline{b_1})=\overline{F(b_1)}=0$, and uniqueness of the fixed point in $B_v$ forces $\overline{v(1)}=v(1)$, so $b_1\in Y(\R)$ is real, satisfies $G(b_1)=0$ and $b_1\equiv_1 p$, hence has $1$-gap (\Cref{prop:real-gap}(iii)).
Applying $B^{-1}$ yields $x_0=(U,z_0,V(z_0))$ with all desired properties. (When $J$ or $K$ is empty, the same argument applies with empty blocks.)
\end{proof}

\subsection{Proof of the reduction and comparison of the two routes}\label{sec:proof-c111}

\begin{proof}[Proof of \Cref{thm:distance-fixed}]
By \Cref{prop:lifting-upgrade}, fix a halting Turing machine $M_0$ computing the exponent function for full-coordinate protection~\textup{(3)}.
Take the finite true theory $T_{\mathrm{red}}$ combining \Cref{in:algebraic}, the universal truth sentence for $M_0$ and Turing-machine arithmetic (\Cref{rem:turing-theory}), the elementary set-theoretic axioms for numerals and order required by \Cref{lem:extraction}, and the universal truths of internal compactness, elementary complex analysis, and \Cref{sec:alg-analysis,sec:refinement,sec:diff-proj}.
Express the target assertion of \Cref{thm:distance-fixed} as a pure first-order set-theoretic formula $H_{\mathrm{dist}}((d,s,r),b)$ (containing no external notions).
By \Cref{lem:extraction}, fix standard $d,s,r\in\N$, a countably saturated model $\cM\models T_{\mathrm{red}}$, an infinite internal integer $b$, and a public datum $(a,\alpha,n,M,z)$ with parameter $X\ge 2$; set $u=H=X^b$ and $D=\{t\ge 0: t\le u^{o(1)}\}$.
Then $X\in D$, $n_i\ge u$, and $n_i,M_{j\ell},z_j,V_j(z)^{\pm 1}$ are logarithmically bounded.

Since $\Delta_R(z)\in[0,1]$ is nonincreasing in $R$ (with $\Delta_R(z)=1$ when $s=0$) and $H^{1/8}\le H$, $H^{1/4}\le H$, the second inequality $e^{-H}\Delta_{H^{1/8}}(z)^{H^{1/4}}\ge e^{-H}\Delta_H(z)^H$ is automatic, and when $\delta:=\Delta_{u^{1/8}}(z)=0$ any $I\in\cI_s$ works.
Assume $\delta>0$ and suppose for contradiction that for every $I\in\cI_s$ there exists an admissible test $P_I$ satisfying
\[
  |P_I(U,w_I(z))| \le e^{-H}\delta^{H^{1/4}} = e^{-T},
  \qquad T := u - u^{1/4}\log\delta \ge u.
\]
Set $\Lambda = T/u^{1/4} = u^{3/4} - \log\delta \ge 1$.
Since $T/\Lambda = u^{1/4}>D$, every $P_I(U,w_I(z))$ is $\Lambda$-negligible (and in particular $1$-negligible).

\emph{Step 1: Discrete separation ($U$ satisfies no $1$-negligible low equation).}
Suppose a nonzero low $d$-variate polynomial $Q$ had $Q(U)$ being $1$-negligible.
Pick $Y\in D$ sufficiently large to exceed the budget of $Q$ and of $(a,\alpha)$, as well as $\log^+ n_i$.
For the standard triple $(d,0,r)$, $c_0 = M_0(d,0,r)$ is standard, so $Y^{c_0}\in D$, giving $Y^{c_0}\le u\le n_i\le e^Y$ and $|Q(U)|\le e^{-Y^{c_0}}$, contradicting \Cref{prop:lifting-upgrade}(3) at $(d,0,r)$.
In particular, if $s=0$ then $P_\varnothing(U)$ already gives a contradiction. Assume $s\ge 1$ henceforth.

\emph{Step 2: Cross-precision locus chain and monomial compression.}
By \Cref{prop:initial-gap-from-fixed}, the $1$-negligible covering $\{P_I\}$ produces a $1$-congruent real-imaginary $1$-gap graph point $x_0=(U,z_0,V(z_0))$.
Applying \Cref{thm:refinement-engine}(i)--(ii) at precision $\Lambda$ gives a $\Lambda$-congruent $\Lambda$-gap real graph point $x_\Lambda=(U,z_\Lambda,V(z_\Lambda))$ together with a standard finite chain $X_0\subseteq X_1\subseteq\cdots\subseteq X_m\subseteq\G_m^d\times\A^s\times\G_m^s$ from the complex exact low locus $X_0$ of $x_0$ to the complex exact low locus $X_m$ of $x_\Lambda$ (using \Cref{in:algebraic}(iii) for $\pi$), satisfying constant transport~\eqref{eq:chain-transport}.
Because $P_I(U,w_I(z))$ is $\Lambda$-negligible and $x_\Lambda$ has $\Lambda$-gap, each $P_I$ vanishes identically on $X_m$.
The projection of $X_m$ to $\G_m^d$ is dominant (otherwise \Cref{in:algebraic}(ii) would give a nonzero low equation vanishing on $U$, contradicting Step~1).
If $\dim X_m\ge d+s$, then in $\C(X_m)$ the $d$ algebraically independent coordinates $U_1,\dots,U_d$ could be extended by $s$ coordinates from $(z,V)$ to an algebraically independent set, contradicting $P_I|_{X_m}\equiv 0$.
Thus $\dim X_m < d+s$.

Apply \Cref{thm:chain-monomial-proj}(i) to $X_0\subseteq\cdots\subseteq X_m$ with $L=\Q^s$: we obtain $0\le h\le s$, a full-row-rank \emph{small} integer matrix $B_0\in\Z^{h\times s}$ (entries having absolute value in $D$), and the low irreducible closure $Z=\overline{\psi(X_0)}\subseteq\G_m^d\times\A^h\times\G_m^h$ ($\dim Z<d+h$) on which $(\dd U/U,\ \dd\xi-\dd W/W)$ is injective on a low smooth dense open subset, while every logarithmically bounded integer row $q'\in\Z^h$ satisfies $(q'B_0 z)|_{X_0}\equiv 0 \implies (q'B_0 z)|_{X_m}\equiv 0$.

Set $\xi = B_0 z_0$, $W = V(z_0)^{B_0} = \exp(\xi)\,\alpha^{B_0 M}$, and $y=(U,\xi,W)$.
Then $Z$ is the complex exact low locus of $y$ (\Cref{in:algebraic}(iii)), $U,\xi,W^{\pm 1}$ are $1$-moderate, and the shift matrix $B_0 M\in\Z^{h\times r}$ is logarithmically bounded (because $B_0$ has \emph{small} entries).
Moreover, $y$ has $1$-gap: pulling back any low polynomial $P$ of degree $l\in D$ along $\psi=(U,B_0 z,V^{B_0})$ and multiplying by $V^e$ (each $e_j=l\max|B_0|\in D$) yields an ordinary low polynomial in $(U,z,V)$ (since $B_0$ has small entries), while $V^e(x_0)$ and its inverse are $1$-moderate; thus $P(y)$ being $1$-negligible forces $(V^e\cdot P\circ\psi)(x_0)=0$, hence $P(y)=0$.
Since $\dim Z<d+h$, \Cref{in:algebraic}(ii) gives a nonzero low polynomial vanishing on $(U,(\xi,W)_I)$ for every $I\in\cI_h$.
If $h=0$, this gives a nonzero low polynomial vanishing on $U$, contradicting Step~1; thus $h\ge 1$.

\emph{Step 3: Local uniqueness at $y$ and transfer back to $x_\Lambda$.}
Because $y$ is low-generic on $Z$, the forms $(\dd U/U,\ \dd\xi-\dd W/W)$ are injective on $T_y Z$.
By \Cref{in:algebraic}(ii), choose $c_Z=d+2h-\dim Z$ low defining equations of $Z$ near $y$ whose differentials cut out $T_y Z$ precisely.
Restrict these equations to the holomorphic map $\Gamma(t)=(U,t,W\exp(t-\xi))$ ($t\in\C^h$).
If $v\in\C^h$ lies in the kernel of $D(\text{equations}\circ\Gamma)(\xi)$, then $(0,v,Wv)\in T_y Z$ (coordinatewise product $Wv$), which is annihilated by $(\dd U/U,\ \dd\xi-\dd W/W)$, forcing $v=0$.
Select $h$ of these equations whose restricted map $F:\C^h\to\C^h$ has invertible Jacobian $DF(\xi)$.
Its determinant is a low polynomial in $(U,\xi,W)$ (since $\frac{\partial}{\partial t_i}$ corresponds to $\partial_{\xi_i}+W_i\partial_{W_i}$), nonzero at the $1$-gap point $y$, so $\|DF(\xi)^{-1}\|$ is $1$-moderate.
On the unit ball $\overline B_\infty(\xi,1)$, $|e^{t_i-\xi_i}|\le e$ and $W$ is $1$-moderate, so $\|D^2F\|$ is bounded by a $1$-moderate constant.
Let $M_0'\ge 1$ be a common $1$-moderate upper bound for $\|DF(\xi)^{-1}\|$ and $\sup_{\overline B_\infty(\xi,1)}\|D^2F\|$.
For any $v\in\C^h$ with $0<\|v\|_\infty<\frac{1}{2(M_0')^2}<1$ (so $\xi+v\in\overline B_\infty(\xi,1)$), Taylor's integral remainder
\[
  F(\xi+v) - F(\xi) - DF(\xi)v = \int_0^1 \bigl(DF(\xi+\tau v)-DF(\xi)\bigr)v\,\dd\tau
\]
shows that $F(\xi+v)=0$ would imply $\|v\|_\infty \le \|DF(\xi)^{-1}\|\cdot\frac{1}{2}M_0'\|v\|_\infty^2 \le \frac{1}{2}(M_0')^2\|v\|_\infty^2 < \frac{1}{4}\|v\|_\infty$, impossible.
Thus $t=\xi$ is the \emph{unique} zero of $F$ in $\{t\in\C^h : \|t-\xi\|_\infty < 1/(2(M_0')^2)\}$.

Now choose an internal budget $A\in D$ large enough to bound the public data of $y=(U,\xi,W)$ (with shift matrix $B_0 M$), the $\binom{2h}{h}$ exact zero covering equations on $Z$, and the $h$ full-coordinate low equations defining $F$ (a standard finite collection), and also satisfying $e^{-A^4}<1/(2(M_0')^2)$ (possible since $\log(2(M_0')^2)\in D$).
For the standard triple $(d,h,r)$, $c_h=M_0(d,h,r)$ is standard, so $A^{c_h}\in D$ and $A^{c_h}\le u\le n_i\le e^A$.
Applying \Cref{prop:lifting-upgrade}(3) to the exact zero covering at $y$ produces $\xi'\in\C^h$ and $0\ne q'\in\Z^h$ with $q'\cdot\xi'=0$, $L(q')\le A^{c_h/8}\in D$, $\|\xi'-\xi\|_\infty\le e^{-A^4}<1/(2(M_0')^2)$, and all $h$ equations of $F$ vanishing at $\xi'$.
By local uniqueness, $\xi'=\xi$, whence $q'\cdot\xi = (q'B_0)\cdot z_0 = 0$.

Set $q = q'B_0\in\Z^s$. Because $B_0$ has full row rank $h$ and $q'\ne 0$, we have $q\ne 0$.
Since $q'$ is logarithmically bounded ($L(q')\in D$) and $B_0$ has small entries, $L(q)\in D$, and in particular $L(q)\le u^{1/8}$.
Moreover, $q\cdot z = (q'B_0)\cdot z$ vanishes at $x_0$, hence identically on $X_0$, and therefore identically on $X_m$ by \Cref{thm:chain-monomial-proj}(i)(b).
In particular, $q\cdot z_\Lambda = 0$.
Since $z-z_\Lambda$ is $\Lambda$-negligible and $q$ is $1$-moderate, $q\cdot z = q\cdot(z-z_\Lambda)$ is $\Lambda$-negligible.
Yet $0\ne q\in\Z^s$ satisfies $L(q)\le u^{1/8}$, so $|q\cdot z|\ge\delta$, giving $-\log|q\cdot z|\le -\log\delta = \Lambda - u^{3/4} < \Lambda\in\Lambda D$, contradicting $\Lambda$-negligibility.
Finally, \Cref{lem:extraction} (taking the maximum with $8$) yields $B_{\mathrm{dist}}(d,s,r)$.
\end{proof}

\begin{remark}[Comparison of the two arithmetic distance derivations]\label{rem:compare-q135}
Both \Cref{cor:distance-arbitrary} and \Cref{thm:distance-fixed} recover the full same-scale arithmetic distance inequality $|P(U,w_I(z))|\ge e^{-H}\Delta_H(z)^H$ as well as the sharper distance exponent $H^{1/4}$ (strict when the relevant distance is positive).
They differ in three structural respects:
\begin{enumerate}
\item \emph{Row budget:} \Cref{cor:distance-arbitrary} inherits the shared-column budget of \Cref{thm:main-lifting}(iv), sharpening the row threshold to $R_*=kX+b\log X$ ($k=\min(\max\{s-1,0\},d+r+1)$), whereas \Cref{thm:distance-fixed} yields $R=H^{1/8}$.
\item \emph{Threshold reuse:} \Cref{cor:distance-arbitrary} explicitly reuses $B(d,s,r)$ via $b_1=\max\{B,8(s+1)\}$, whereas \Cref{thm:distance-fixed} extracts a new existential threshold $B_{\mathrm{dist}}$ via \Cref{lem:extraction}.
\item \emph{Logical dependencies:} \Cref{thm:distance-fixed} does not invoke \Cref{in:comparison} (\cite[Theorem~7.6]{OAI}), demonstrating that the arithmetic distance lower bound is already a purely algebraic consequence of fixed-precision common exact lifting (\Cref{cor:fixed-lifting}) and \Cref{in:algebraic}.
\end{enumerate}
\end{remark}

\section{Path Lifting, Isolated-Solution Separation, and Computable Nonzero Margins}\label{sec:path-margin}

We now apply our real-analytic refinement engine (\Cref{sec:refinement}) together with the coarse-scale results of \Cref{sec:kummer} to establish \Cref{thm:path-lifting}, \Cref{cor:isolated-sep}, and the sign-preserving nonzero-margin theorem (\Cref{thm:nonzero-margin}) needed for \Cref{sec:compact-box}.

\subsection{Proof of path lifting and isolated-solution separation}\label{sec:proof-path-lifting}

\begin{proof}[Proof of \Cref{thm:path-lifting}]
Form the combined finite true theory $T_{\mathrm{path}}$ of \Cref{in:algebraic,in:comparison}, the elementary set-theoretic axioms for numerals and order required by \Cref{lem:extraction}, and \Cref{sec:alg-analysis,sec:refinement,sec:diff-proj,sec:kummer}, together with uniform truths for finite formula encodings, truth evaluation over real closed fields, heights, distances, and continuous curves.
Encode the conclusions~\textup{(i)}--\textup{(iii)} of \Cref{thm:path-lifting} (with $(d,s,r,k)$ encoded as a single natural number via Cantor pairing, $\eps\in(0,e^{-u}]$ universally quantified, $z'$ chosen before $v$, and $v$ universally quantified over $\|v-z\|_\infty\le\eps$) as a pure first-order set-theoretic formula $H_{\mathrm{path}}((d,s,r,k),b)$.
By \Cref{lem:extraction} (taking the maximum with $8$), fix standard $d,s,r,k\in\N$, a countably saturated model $\cM\models T_{\mathrm{path}}$, an infinite internal integer $b$, an internal public datum $(a,\alpha,n,M,z)$ with $X\ge 2$, and an arbitrary internal $\eps\in(0,e^{-u}]$ where $u=X^b$.

Set $m=d+2s$, $D=\{t\ge 0: t\le u^{o(1)}\}$ (so $X\in D$), and
\[
  \Lambda = (-\log\eps)\,u^{-1/4} \ge u^{3/4} \ge 1.
\]
Then $R = \eps^{u^{-1/4}} = e^{-\Lambda}$, $D_* = \eps^{u^{-1/8}} = e^{-\Lambda u^{1/8}}$, and $\eps = e^{-\Lambda u^{1/4}}$ is $\Lambda$-negligible (since every element of $D$ is $<u^{1/4}$).
Every $\Lambda$-negligible quantity has modulus $<e^{-\Lambda}=R$, and every nonzero number with $\Lambda$-moderate inverse has modulus $\ge e^{-\Lambda u^{1/16}} > 2 D_*$.

Apply \Cref{prop:real-imag-gap-graph} at $g=0$ to $x(z)$ to obtain an initial $1$-gap real graph point $1$-congruent to $p(z)$ for $(U,\eta)$ ($\eta_j=\prod_\ell\alpha_\ell^{M_{j\ell}}$).
By \Cref{thm:refinement-engine}(i) at precision $\Lambda$, there exists a single $\Lambda$-gap real graph point $p(z')\equiv_\Lambda p(z)$ (with $x(z')=(U,z',V(z'))$ keeping $a,\alpha,n,M$ fixed).
Now let $v\in\C^s$ be \emph{any} internal point with $\|v-z\|_\infty\le\eps$.
Because $V_j(v)=V_j(z)\exp(v_j-z_j)$ and $|e^w-1|\le 3|w|$ for $|w|\le 1$, we have
\[
  \|x(v)-x(z)\|_\infty \le 3e^X\eps,
\]
which is $\Lambda$-negligible; moreover, $v_j,V_j(v)^{\pm 1}$ remain $1$-moderate (even if $v$ slightly exceeds $|z_j|\le e^X$, its $\log^+$ stays $\le X+1\in D$).
Hence the \emph{same} point $p(z')$ is a $\Lambda$-gap graph point $\Lambda$-congruent to $p(v)$.

\emph{Internal finiteness of all budget-$X$ polynomials and $(k,X)$-real constraint sets.}
Every atomic polynomial in a $(k,X)$-real constraint set involves only the $2m$ free real coordinates and at most $k$ quantified real variables, hence at most $2m+k$ (standard) variables; it has at most $(1+\lfloor X\rfloor)^{2m+k}$ coefficients and affine height in $D$, so it is individually low.
Likewise, every $2m$-variate complex budget-$X$ polynomial in $(x,\bar x)$ rewrites as a low polynomial in real-imaginary coordinates (\Cref{lem:cut-arith}(v)).
We claim that for fixed internal $X$ and standard variable count $N\le 2m+k$, the set of all $N$-variate budget-$X$ polynomials is internally finite:
if an algebraic number $\xi$ has degree $j\le X$ and $h(\xi)\le X$, then each coefficient of its monic minimal polynomial over $\Q$ is (up to sign) an elementary symmetric polynomial in the $j$ conjugates of $\xi$; at non-archimedean places this is bounded by the product of $\max(1,|\sigma(\xi)|_v)$, and at archimedean places by $2^j$ times the same product, giving height at most $jX + j\log 2$.
Thus the reduced rational numerators and denominators of the minimal polynomial are uniformly bounded, leaving only internally finitely many possible minimal polynomials and roots, and hence internally finitely many $N$-variate budget-$X$ polynomials.
Renaming the at most $k$ quantified variables canonically to $t_1,\dots,t_k$, each quantifier prefix admits internally finitely many distinct Boolean combinations of atomic sign conditions (keeping one canonical formula per truth table).
Thus all closed $(k,X)$-real constraint sets containing $p(v)$, together with all $2m$-variate real budget-$X$ polynomials, form internal finite lists of individually low data (no low bound on list length is needed).

\emph{Proof of (i).}
Apply \Cref{thm:refinement-engine}(iii) at $p=p(v)$ and $\lambda=\Lambda$ with endpoint $a_0=p(z')$, the internal finite family of all closed $(k,X)$-real constraint sets containing $p(v)$, and the internal finite list $\cQ$ of all $2m$-variate real budget-$X$ polynomials.
Extracting the $z$-coordinates of the resulting graph path yields a continuous path $\gamma_v:[0,1]\to\C^s$ from $v$ to $z'$ satisfying all closed-set, sign-monotonicity, and complex budget-equation preservation requirements (every complex budget-$X$ polynomial vanishing at $(x(v),\overline{x(v)})$ vanishes on the complex exact low locus of $p(v)$).
Along the path, $\|p(\gamma_v(t))-p(v)\|_\infty$ is $\Lambda$-negligible, so adding $\|p(v)-p(z)\|_\infty$ and combining real and imaginary parts (at most a factor of $2$) gives $\|x(\gamma_v(t))-x(z)\|_\infty$ is $\Lambda$-negligible, hence $\le e^{-\Lambda}=R$.

\emph{Proof of (ii).}
Every $2m$-variate budget-$X$ polynomial $P$ (in $p(v)$ or $(x(v),\overline{x(v)})$) is low in real-imaginary coordinates, so $P(y(v))\equiv_\Lambda P(y(z'))$ (\Cref{lem:cut-arith}(iii)).
By $\Lambda$-gap of $p(z')$, $|P(y(v))|\le\eps$ ($\Lambda$-negligible) implies $P(y(z'))=0$.
If $P(y(z'))\ne 0$, then both $P(y(z'))$ and $P(y(v))$ have $\Lambda$-moderate inverses, so both moduli are at least $e^{-\Lambda u^{1/16}} > D_*$.
For any $(k,X)$-real constraint set $S$, if $p(z')\notin\overline S$, \Cref{prop:sylvester-proj}(ii) gives $\tau\in(0,1]$ with $\Lambda$-moderate inverse such that $\overline B_\infty(p(z'),\tau)\cap S=\varnothing$, so $\dist_\infty(p(z'),S)\ge\tau$.
Because $(\tau/2)^{-1}$ is $\Lambda$-moderate (so $\log(2/\tau)\in\Lambda D$) while $\|p(v)-p(z')\|_\infty$ is $\Lambda$-negligible, we have $\|p(v)-p(z')\|_\infty < \tau/2$.
The triangle inequality yields $\dist_\infty(p(v),S)\ge \dist_\infty(p(z'),S)-\|p(v)-p(z')\|_\infty > \tau/2$; since $(\tau/2)^{-1}$ is $\Lambda$-moderate, we obtain $\min\{\dist_\infty(p(v),S),\dist_\infty(p(z'),S)\} > \tau/2 \ge e^{-\Lambda u^{1/16}} > 2D_* > D_*$.
By contrapositive (using $\eps=e^{-\Lambda u^{1/4}}<D_*$), $\dist_\infty(p(v),S)\le\eps$ implies $p(z')\in\overline S$ (with empty $S$ having $\dist_\infty=+\infty$).

\emph{Proof of (iii).}
If every $I\in\cI_s$ admits $v_I$ with $\|v_I-z\|_\infty\le\eps$ and an admissible test $P_I$ with $|P_I(U,w_I(v_I))|\le\eps$, then~(ii) applied at each $v_I$ yields $P_I(U,w_I(z'))=0$ at the \emph{same} endpoint $z'$.
Since $z',V(z')^{\pm 1}$ remain logarithmically bounded and $a^v\ne 1$ for all internal $0\ne v\in\Z^d$, \Cref{thm:exact-locus-rank-defect} at $x(z')$ with $h=s$ gives $s\ge 1$ and $0\ne q\in\Z^s$ with $q\cdot z'=0$ and $L(q)\in D$.
Thus $L(q)\le u^{1/8}=X^{b/8}$ and $(X+s+L(q))^4+\log s+L(q)\in D$, hence strictly less than $u^{3/4}\le\Lambda$, giving $R=e^{-\Lambda}\le \exp(-(X+s+L(q))^4)/(s(2+\|q\|_\infty))$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:isolated-sep}]
Let $Z = \bigcap_\iota \{v\in\C^s : p(v)\in S_\iota\}$ be the common solution set of the given family of closed $(k,X)$-real constraint sets, and suppose $z$ is an isolated point of $Z$.
Then $\{z\}$ is both open and closed in $Z$.
For any $\eps\in(0,e^{-u}]$, let $z'$ be the common endpoint of \Cref{thm:path-lifting}.
Applying \Cref{thm:path-lifting}(i) with starting point $v=z$ produces a continuous path $\gamma_z:[0,1]\to\C^s$ from $z$ to $z'$ lying entirely in $Z$ (since $p(z)\in S_\iota$ for every $\iota$).
Because $\gamma_z([0,1])$ is connected and meets the clopen singleton $\{z\}\subset Z$, we must have $\gamma_z([0,1])=\{z\}$, hence $z'=z$.
In particular, taking $\eps=e^{-u}$, if there existed any $v\in Z$ with $0<\|v-z\|_\infty\le e^{-u}$, then \Cref{thm:path-lifting}(i) would also give a continuous path $\gamma_v:[0,1]\to Z$ from $v$ to $z'=z$, contradicting that $\{z\}$ is clopen in $Z$.
\end{proof}

\subsection{Sign-preserving paths to computable nonzero margins}\label{sec:nonzero-margin}

\begin{theorem}[Sign-preserving paths to computable nonzero margins]\label{thm:nonzero-margin}
There exists an existential total recursive function $B_{\mathrm{mar}}:\N^4\to\Z_{\ge 8}$ (with $B_{\mathrm{mar}}(d,s,r,k)>k$; no explicit numerical formula is currently known) with the following property.
Let $d,s,r,k\in\N$, $b\ge B_{\mathrm{mar}}(d,s,r,k)$, and $X\ge 2$.
Let $a_1,\dots,a_d,\alpha_1,\dots,\alpha_r\in\C^\times$ be nonzero algebraic numbers in a single number field of degree at most $X$, each of height at most $X$, and let $n_i,M_{j\ell}\in\Z$ satisfy $|n_i|,|M_{j\ell}|\le e^X$.
(No unit-modulus assumption, multiplicative independence, or lower bound on $n_i$ is required.)
Set $U_i=a_i^{n_i}$, $V_j(v)=e^{v_j}\prod_{\ell=1}^r \alpha_\ell^{M_{j\ell}}$, $x(v)=(U,v,V(v))$, and $p(v)=(\RePart x(v),\ImPart x(v))\in\R^{2(d+2s)}$.
Assume $z\in\C^s$ satisfies $|U_i^{\pm 1}|,|z_j|,|V_j(z)^{\pm 1}|\le e^X$.

Given any finite list $\cP$ of $2(d+2s)$-variate real-algebraic budget-$X$ polynomials (each with its own budget-$X$ coefficient field), there exists a continuous path $\gamma:[0,1]\to\C^s$ from $z$ to a single endpoint $z_*\in\C^s$ (moving only the continuous coordinates) such that for all $t\in[0,1]$ and all $P\in\cP$:
\[
  \|x(\gamma(t))-x(z)\|_\infty \le e^{-X^k},\qquad
  \sgn P(p(\gamma(t))) = \sgn P(p(z)),
\]
and
\[
  P(p(z))\ne 0 \implies |P(p(z_*))| > e^{-X^b}.
\]
(Note: $z_*$ is not required to satisfy the original size bounds; to keep $\gamma$ inside a prescribed budget-$X$ box, simply include the box-face linear polynomials in $\cP$.)
\end{theorem}

\begin{proof}
Form the combined finite true theory of \Cref{in:algebraic,in:comparison}, the elementary set-theoretic axioms for numerals and order required by \Cref{lem:extraction}, and \Cref{sec:alg-analysis,sec:refinement,sec:kummer}, together with uniform truths for finite lists, real powers, moduli, Weil heights, and continuous curves. Express the conclusion of \Cref{thm:nonzero-margin} as a pure first-order formula $H_{\mathrm{mar}}((d,s,r,k),b)$ (universally quantifying all inputs and $\cP$ after fixing $(d,s,r,k)$ and $b$).
By \Cref{lem:extraction} (taking the maximum with $\max(8,k+1)$), fix standard $d,s,r,k\in\N$, a countably saturated model $\cM$, and an infinite internal integer $b$, and set $u=X^b$ and $D=\{t\ge 0: t\le u^{o(1)}\}$.

Since $X\ge 2$ and $b$ is infinite, both $X$ and $X^k$ lie in $D$.
All algebraic inputs $(a,\alpha)$ are low, $n_i,M_{j\ell}$ and $U_i^{\pm 1},z_j,V_j(z)^{\pm 1}$ are logarithmically bounded, and every polynomial in the internal finite list $\cP$ is individually low (having at most $(1+\lfloor X\rfloor)^{2(d+2s)}$ coefficients of height $\le X$).
Applying \Cref{prop:real-imag-gap-graph} at $g=0$ (which requires no unit-modulus, independence, or lower bound on $n_i$) yields a $1$-congruent real-imaginary $1$-gap graph point for $(U,\eta)$ ($\eta_j=\prod_\ell\alpha_\ell^{M_{j\ell}}$).
Applying \Cref{prop:sign-margin-model} at $p(z)$ with list $\cP$ and radius $r_0 = \frac{1}{2}e^{-X^k}$ (whose inverse has $\log^+(1/r_0) = X^k+\log 2\in D$, hence is $1$-moderate) produces an internal continuous graph path from $p(z)$ to some $p(z_*)$ along which $\|p(\gamma(t))-p(z)\|_\infty \le \frac{1}{2}e^{-X^k}$ (so $\|x(\gamma(t))-x(z)\|_\infty\le e^{-X^k}$), every $P\in\cP$ keeps constant sign $\sgn P(p(z))$, and every $P\in\cP$ with $P(p(z))\ne 0$ has $|P(p(z_*))|^{-1}$ being $1$-moderate.
Therefore $\log^+|P(p(z_*))^{-1}|\in D$, hence is strictly less than $u^{1/2}<u=X^b$, giving $|P(p(z_*))|>e^{-X^b}$ uniformly across all internal indices of $\cP$.
(When $s=0$, the graph is a single point $U$, $p(z)$ already has $1$-gap, and the constant path works.)
\end{proof}

\section{Effective Decision and Topology in Compact Boxes}\label{sec:compact-box}

In this section we combine elementary, self-contained real quantifier elimination (\Cref{prop:effective-qe}) with \Cref{thm:path-lifting,thm:nonzero-margin} to prove \Cref{thm:box-emptiness,thm:box-components}.

\subsection{Effective real quantifier elimination, algebraic budgets, and approximation}\label{sec:qe-budget}

Represent each real algebraic input $\xi\in\R\cap\Qbar$ by a squarefree integer polynomial $f_\xi\in\Z[T]$ together with a rational open interval $(a_\xi,b_\xi)$ containing $\xi$ as its unique real root (with $f_\xi(a_\xi)\ne 0$, $f_\xi(b_\xi)\ne 0$, hence $f_\xi(a_\xi)f_\xi(b_\xi)<0$ since the root is simple), and represent complex algebraic inputs by their real and imaginary parts.

\begin{proposition}[Self-contained real quantifier elimination and budget computation]\label{prop:effective-qe}
(Elementary and self-contained; uses neither \Cref{in:algebraic} nor \Cref{in:comparison}.)
Given finite lists of complex algebraic numbers $U_1,\dots,U_d\in\Qbar$ and nonzero complex algebraic numbers $c_1,\dots,c_s\in\Qbar^\times$ (each of which may be specified as an integer-power product of given nonzero algebraic numbers), set
\[
  x(z) = (U,z,(c_j e^{z_j})_{j=1}^s),
  \qquad
  y(z) = (\RePart z,\ \ImPart z,\ \RePart e^z,\ \ImPart e^z) \in \R^{4s}.
\]
Given a real-closed-field formula $\varphi$ with real algebraic coefficients whose free variables are $(\RePart x,\ImPart x)$ (allowing arbitrary additional quantified real variables), there is a uniform halting algorithm that computes a quantifier-free Boolean formula $\widetilde\varphi(y)$ whose atoms are sign conditions on real-algebraic polynomials in $y$ (with coefficients represented as explicit rational polynomial expressions in the input real algebraic numbers) such that $\widetilde\varphi(y(z))\iff\varphi(\RePart x(z),\ImPart x(z))$ holds identically for all $z\in\C^s$ (indeed for all independent complex variables $(z,w)$ replacing $(z,e^z)$).

Moreover, the algorithm computes an integer $X\ge 2$ simultaneously bounding the total degree, every coefficient's absolute logarithmic Weil height, and the absolute degree of a single number field containing all coefficients of all polynomials appearing in $\widetilde\varphi$, together with rational upper bounds on all coefficient moduli and rational approximations to any prescribed rational error $\eta>0$. (The same budget and approximation routines apply after adjoining additional rational polynomials, such as box-face or threshold polynomials.)
\end{proposition}

\begin{proof}
\emph{Step 1: Eliminating parameters and quantifiers.}
Computing integer powers of nonzero complex numbers uses only rational arithmetic in the real algebraic input numbers $\vec\theta=(\theta_1,\dots,\theta_q)$, which collect the real and imaginary parts of all algebraic base/parameter inputs together with all real algebraic coefficients occurring in $\varphi$ (for negative powers, dividing by the positive norm square $u^2+v^2>0$).
Substituting the affine expressions for $(\RePart x,\ImPart x)$ in terms of $y$ and $\vec\theta$ into $\varphi$, treating $\vec\theta$ as free parameters alongside $y$, and clearing denominators by multiplying each atomic polynomial by an even power of its denominator yields a real-closed-field formula over $\Q$ with free variables $(\vec\theta,y)$.
Note that every output polynomial after quantifier elimination will have coefficients expressed as rational polynomials in $\vec\theta$, so no zero-test on output coefficients is ever required.

We eliminate quantified real variables from innermost to outermost (converting $\forall$ via $\neg\exists\neg$; cf.~\cite{Tarski51,BPR06}).
To eliminate a single existentially quantified variable $T$ from a quantifier-free matrix with atomic polynomials $P_1,\dots,P_m\in\Q[\vec\theta,y][T]$:
branch finitely over all sign combinations ($<0,=0,>0$) of all coefficients of all $P_i$ with respect to $T$ (or at least over zero/nonzero of every coefficient and signs of constant polynomials and leading coefficients of nonconstant polynomials).
On each branch, every $P_i$ has fixed actual $T$-degree, the signs of all constant $P_i$ are fixed, and the signs of all nonconstant $P_i$ as $T\to\pm\infty$ are fixed.
If no $P_i$ has positive $T$-degree, the branch is already quantifier-free.
Otherwise let $F=\prod_{\deg_T P_i\ge 1} P_i$.
By Rolle's theorem, every sign vector realized by $(P_1,\dots,P_m)$ at some $t\in\R$ is realized at $T\to-\infty$, at $T\to+\infty$, at a real root of $F$, or at a real root of $F'$.

To count the real roots of $FF'$ realizing each sign vector, compute $g=\gcd(FF',(FF')')$ by Euclidean division in $\Q(\vec\theta,y)[T]$, branching finitely over the actual degree (zero/nonzero leading coefficient) of each remainder; all intermediate data are rational functions in $(\vec\theta,y)$ with denominators nonzero on the current branch.
Then $D = (FF'/g)/\lc(FF'/g)$ divides $FF'$ exactly on the branch, is monic and squarefree, and has $h=\deg_T D\ge 1$ (since $\deg_T F\ge 1$ in characteristic~$0$, we have $\deg_T(FF')=2\deg_T F-1\ge 1$, so $h=\deg_T D\ge 1$).
For any $Q\in\Q(\vec\theta,y)[T]$, let $A=\R[T]/(D)$ with power basis $1,T,\dots,T^{h-1}$, and form the symmetric $h\times h$ Hermite matrix
\[
  H_Q = \bigl(\Tr_A(M_{Q T^{i+j}})\bigr)_{0\le i,j<h},
\]
where $M_f$ is multiplication by $f$ modulo $D$, computed explicitly by polynomial remainder.
We claim that the signature $\sigma(H_Q) = n_+(H_Q)-n_-(H_Q)$ (number of positive minus negative eigenvalues) equals
\[
  \sigma(H_Q) = \sum_{t\in\R:\,D(t)=0} \sgn Q(t).
\]
Indeed, since $D$ is squarefree, evaluation at the real roots of $D$ and at one representative from each complex conjugate pair of nonreal roots induces an $\R$-algebra isomorphism $A\simeq \R^{r_1}\times\C^{r_2}$ ($r_1+2r_2=h$, injective because conjugate roots also vanish).
On a real factor $\R$, the quadratic form $x\mapsto\Tr(Q(t)x^2)=Q(t)x^2$ contributes $\sgn Q(t)$ to the signature; on a complex factor $\C$, writing $w=u+\ii v$ and $Q(\beta)=\alpha_1+\ii\alpha_2$, the trace form is $2\RePart(Q(\beta)w^2)=2\alpha_1(u^2-v^2)-4\alpha_2 uv$, whose $2\times 2$ matrix has determinant $-4|Q(\beta)|^2$: when $Q(\beta)\ne 0$, it has one positive and one negative eigenvalue (signature $0$), and when $Q(\beta)=0$ it is identically zero (signature $0$).

The signature $\sigma(H_Q)$ is computed by finite branching and congruence elimination over $\Q(\vec\theta,y)$: if a nonzero diagonal entry exists, pivot on it; if all diagonal entries vanish but an off-diagonal entry $S_{jk}\ne 0$ exists, replace basis vector $e_j$ by $e_j+e_k$ (creating diagonal entry $2S_{jk}\ne 0$) and pivot; if the remaining matrix is zero, stop (Sylvester's law of inertia guarantees invariance of $(n_+,n_-)$ under congruence).
Now, for any target sign vector $\epsilon=(\epsilon_1,\dots,\epsilon_m)\in\{-1,0,1\}^m$, the indicator of $v=\epsilon$ on $v_i=\sgn P_i(t)\in\{-1,0,1\}$ is the product of single-coordinate indicators ($1-v_i^2$ for $\epsilon_i=0$, $(v_i^2+v_i)/2$ for $\epsilon_i=+1$, $(v_i^2-v_i)/2$ for $\epsilon_i=-1$).
Expanding this product expresses the number of real roots of $D$ realizing $\epsilon$ as a $\Q$-linear combination of the signatures $\sigma(H_{Q_a})$ for $Q_a=\prod_{i=1}^m P_i^{a_i}$ ($a_i\in\{0,1,2\}$, with the convention $P_i^0\equiv 1$, so $a=0$ gives $Q_0\equiv 1$ counting all real roots of $D$).
Retaining the branches where at least one sign vector realized at $\pm\infty$ or at a real root of $D$ satisfies the Boolean matrix, and clearing denominators of all rational-function sign tests via $N/E\gtrless 0 \iff NE\gtrless 0$ (since $E\ne 0$ on the branch) and $N/E=0\iff N=0$, yields an equivalent quantifier-free formula in one fewer variable. Iterating eliminates all quantifiers.

\emph{Step 2: Budget and rational approximation.}
For each input real algebraic number $\xi$ with squarefree $f_\xi(T)=a T^d+\sum_{i=0}^{d-1}a_i T^i\in\Z[T]$ ($a\ne 0$) and isolating interval $(a_\xi,b_\xi)$, since $f_\xi(a_\xi)f_\xi(b_\xi)<0$, bisection halves the interval at each step (halting immediately if a midpoint is a root), yielding rational approximations to arbitrary precision and isolating nonzero denominators away from $0$ in finite time.
Thus interval arithmetic on the explicit polynomial expressions in $\vec\theta$ produces rational modulus upper bounds and arbitrary-precision rational approximations for all coefficients of $\widetilde\varphi$.

All $\theta_1,\dots,\theta_q$ lie in a single number field of absolute degree at most $\prod_{j=1}^q \deg f_{\theta_j}$.
For each $\xi=\theta_j$, multiplying $f_\xi(\xi)=0$ by $a^{d-1}$ shows that $a\xi$ is an algebraic integer, so $|\xi|_v\le |a|_v^{-1}$ at every non-archimedean place $v$.
At every archimedean place $v$, Cauchy's root bound gives $|\xi|_v\le 1+\max_{0\le i<d}|a_i/a|$ (if $|\xi|_v>1$, then $|a||\xi|_v^d\le \max_{i<d}|a_i|\sum_{i=0}^{d-1}|\xi|_v^i < \max_{i<d}|a_i|\frac{|\xi|_v^d}{|\xi|_v-1}$).
Summing over all places $v\in M_K$ and using the product formula $\frac{1}{[K:\Q]}\sum_{v\nmid\infty} d_v\log|a|_v^{-1} = \log|a|$ (since $a\in\Z\setminus\{0\}$ has $|a|_v\le 1$ at all finite places and $|a|_v=|a|$ at all infinite places) yields
\[
  h(\xi) \le \log|a| + \log\Bigl(1+\max_{0\le i<d}|a_i/a|\Bigr).
\]
Applying the elementary rules $h(uv)\le h(u)+h(v)$, $h(u+v)\le h(u)+h(v)+\log 2$, and $h(u^{-1})=h(u)$ ($u\ne 0$) recursively to the explicit rational polynomial expressions for the coefficients of $\widetilde\varphi$ (bounding $\log H\le H$ for $H\ge 1$ when convenient) produces a computable integer $X\ge 2$ bounding all formal total degrees, coefficient heights, and the joint number-field degree.
\end{proof}

\subsection{Decision algorithm for emptiness in compact boxes}\label{sec:proof-box-emptiness}

\begin{proof}[Proof of \Cref{thm:box-emptiness}]
Use \Cref{prop:effective-qe} to rewrite $\varphi(\RePart x(z),\ImPart x(z))$ as an equivalent quantifier-free Boolean formula $\widetilde\varphi(y(z))$ in $y(z)=(\RePart z,\ImPart z,\RePart e^z,\ImPart e^z)$, absorbing the fixed $U_i$ and nonzero algebraic shifts $c_j$ into the coefficients.
Throughout the rest of the proof we apply \Cref{thm:path-lifting} and \Cref{thm:nonzero-margin} with $d=r=0$ (and $k=0$ in \Cref{thm:path-lifting}), permuting the $4s$ real coordinates of $y(z)$ to match $p(z)=(\RePart(z,e^z),\ImPart(z,e^z))$.
Whenever we compute a budget $X$ via \Cref{prop:effective-qe} for a finite list of real-algebraic polynomials in $y$, we always adjoin the $4s$ box-face polynomials $H\pm\RePart z_j$, $H\pm\ImPart z_j$ ($1\le j\le s$) and enforce $X\ge\max(2,2H)$.
Then every $z\in K_H$ satisfies $|z_j|\le \sqrt{2}H\le 2H\le e^X$ and $|e^{\pm z_j}|\le e^H\le e^X$, meeting the input size bounds of \Cref{thm:path-lifting,thm:nonzero-margin}.

\emph{Step 1: Halting subroutine for closed conjunctions in $K_H$.}
We first decide whether a finite conjunction
\[
  Q_i(y(z)) = 0\ (i\in I_0),\qquad R_j(y(z))\ge 0\ (j\in I_1),\qquad z\in K_H
\]
has a solution, where all $Q_i,R_j$ are real-algebraic polynomials given in the representation of \Cref{prop:effective-qe}.
Compute a joint budget $X\ge\max(2,2H)$ covering all $Q_i,R_j$ and box-face polynomials.
Call the existential total recursive function $B_{\mathrm{path}}$ of \Cref{thm:path-lifting} to obtain $b=B_{\mathrm{path}}(0,s,0,0)$, set $u=X^b$, and set $\delta = 2^{-2u-6}$, so $3\delta < e^{-u}$ (as $e<4$).

We compute a rational Lipschitz constant $L\ge 1$ for all $z\mapsto Q_i(y(z))$ and $z\mapsto R_j(y(z))$ on $K_H$ with respect to the real maximum norm $\|z_1-z_2\|_{\R,\infty} = \max_j\max(|\RePart(z_{1,j}-z_{2,j})|,|\ImPart(z_{1,j}-z_{2,j})|)$:
on $K_H$, every coordinate of $y(z)$ has modulus at most $\max(H,e^H)\le 3^H$ (including $H=0$).
For $z_j=u_j+\ii v_j$, $\partial_{u_j}(e^{u_j}\cos v_j)$ and $\partial_{v_j}(e^{u_j}\cos v_j)$ satisfy $|\partial_{u_j}|+|\partial_{v_j}|=e^{u_j}(|\cos v_j|+|\sin v_j|)\le \sqrt{2}e^H\le 2\cdot 3^H$, and similarly for $e^{u_j}\sin v_j$; integrating along segments in $K_H$ gives $\|y(z_1)-y(z_2)\|_\infty\le 2\cdot 3^H\|z_1-z_2\|_{\R,\infty}$.
Telescoping each monomial of degree $m$ gives a factor $m(3^H)^m$; summing over all monomials weighted by the rational coefficient modulus upper bounds from \Cref{prop:effective-qe} and multiplying by $2\cdot 3^H$ yields a computable rational $L\ge 1$.

Cover the real cube $[-H,H]^{2s}$ by a finite rational grid $\mathcal G\subset K_H$ so that every $z\in K_H$ lies at real maximum-norm distance at most $\delta/L$ from some grid point $z_0\in\mathcal G$ (taking the single point $0$ if $s=0$ or $H=0$).
At each $z_0\in\mathcal G$, compute rational approximations $\widehat Q_i(z_0),\widehat R_j(z_0)$ within error at most $\delta$: coefficients are approximated via \Cref{prop:effective-qe}, and $e^{z_{0,j}}$ is evaluated by truncating the power series at $N$ with $N+2>2A$ (for a rational bound $A\ge\max(1,|z_{0,j}|)$), whose remainder is at most $2A^{N+1}/(N+1)!$, using finite rational interval arithmetic.
Output \textsc{nonempty} if some $z_0\in\mathcal G$ satisfies
\[
  |\widehat Q_i(z_0)|\le 2\delta\ \ (\forall i\in I_0),
  \qquad
  \widehat R_j(z_0)\ge -2\delta\ \ (\forall j\in I_1),
\]
and \textsc{empty} otherwise.

\emph{Correctness of Step~1.}
If an exact solution $z\in K_H$ exists, choosing $z_0\in\mathcal G$ with $\|z_0-z\|_{\R,\infty}\le\delta/L$ gives $|Q_i(y(z_0))|\le\delta$ and $R_j(y(z_0))\ge -\delta$, hence $|\widehat Q_i(z_0)|\le 2\delta$ and $\widehat R_j(z_0)\ge -2\delta$, so the algorithm outputs \textsc{nonempty}.
Conversely, if $z_0\in\mathcal G$ passes the test, then $|Q_i(y(z_0))|\le 3\delta<e^{-u}$ and $R_j(y(z_0))\ge -3\delta>-e^{-u}$.
Apply \Cref{thm:path-lifting} with center and starting point both equal to $z_0$ and $\eps=e^{-u}$ (in applying \Cref{thm:path-lifting}, restrict attention to those $Q_i,R_j$ that are not identically zero as polynomials in $y$ at the actual algebraic input $\vec\theta$; any identically zero $Q_i$ or $R_j$ vanishes identically at all points and satisfies every requirement automatically without ever needing a zero-test in the algorithm): at the lifted endpoint $z'\in\C^s$,
\begin{itemize}
\item because $z_0\in K_H$ and the box-face conditions are closed $(0,X)$-real constraints, \Cref{thm:path-lifting}(i) keeps $z'\in K_H$;
\item for every $i\in I_0$, $|Q_i(y(z_0))|<e^{-u}$ implies $Q_i(y(z'))=0$ by \Cref{thm:path-lifting}(ii);
\item for every $j\in I_1$, if $R_j(y(z_0))\ge 0$ then \Cref{thm:path-lifting}(i) keeps $R_j(y(z'))\ge 0$, while if $R_j(y(z_0))<0$ then $|R_j(y(z_0))|<e^{-u}$ implies $R_j(y(z'))=0\ge 0$ by \Cref{thm:path-lifting}(ii).
\end{itemize}
Thus $z'\in K_H$ is an exact solution.

\emph{Step 2: General Boolean formulas with strict inequalities and box boundaries.}
Let $\cP$ consist of all atomic real-algebraic polynomials appearing in $\widetilde\varphi$ together with all $4s$ box-face polynomials $H\pm\RePart z_j$, $H\pm\ImPart z_j$.
Compute a joint budget $X\ge\max(2,2H)$ for $\cP$ via \Cref{prop:effective-qe}.
Call the existential total recursive function $B_{\mathrm{mar}}$ of \Cref{thm:nonzero-margin} to compute $b_1 = B_{\mathrm{mar}}(0,s,0,1)$, and set the positive rational margin
\[
  \theta = 2^{-2X^{b_1}-1} < e^{-X^{b_1}}.
\]
Enumerate all sign assignments $\sigma:\cP\to\{-1,0,+1\}$ that make $\widetilde\varphi$ true and assign $\sigma(f)\in\{0,+1\}$ to every box-face polynomial $f$.
For each such $\sigma$, form the closed conjunction on $K_H$:
\begin{align*}
  \mathcal C_\sigma:\qquad
  &P(y(z)) = 0 \ \ (\sigma(P)=0),\\
  &P(y(z))-\theta \ge 0 \ \ (\sigma(P)=+1),\qquad
  -P(y(z))-\theta \ge 0 \ \ (\sigma(P)=-1).
\end{align*}
Notice that if $\sigma$ is realized by some $z\in K_H$ (including when $z$ lies on the boundary of $K_H$, where some box-face polynomials vanish), then any $P\in\cP$ that happens to vanish identically in $y$ at the actual input $\vec\theta$ must satisfy $\sigma(P)=0$ and vanishes identically along every path.
Applying \Cref{thm:nonzero-margin} to $z$ and the sublist of all \emph{non-identically-zero} polynomials in $\cP$ (which still includes all box-face polynomials!) moves $z$ to $z_*$ while preserving every sign in $\cP$---so zero box faces stay zero and positive box faces stay positive, keeping $z_*\in K_H$---and pushing every nonzero $P\in\cP$ to $|P(y(z_*))|>e^{-X^{b_1}}>\theta$.
Thus $z_*\in K_H$ satisfies $\mathcal C_\sigma$.
Conversely, since $\theta>0$, any solution $z\in K_H$ of $\mathcal C_\sigma$ realizes $\sigma$ and hence satisfies $\widetilde\varphi(y(z))$.

Finally, run the Step~1 closed-conjunction subroutine on each $\mathcal C_\sigma$---\emph{recomputing a fresh joint budget $X_{\mathrm{new}}\ge X$ via \Cref{prop:effective-qe} that incorporates the rational threshold $\theta$ in $P-\theta$ and $-P-\theta$}!
Output \textsc{nonempty} if any $\mathcal C_\sigma$ is nonempty, and \textsc{empty} otherwise.
Every step performs only finitely many rational operations and comparisons (also valid for $s=0$ and $H=0$), giving a uniform halting decision algorithm.
\end{proof}

\subsection{Computing connected components, isolated points, and Hausdorff approximations}\label{sec:proof-box-components}

\begin{proof}[Proof of \Cref{thm:box-components}]
Use \Cref{prop:effective-qe} to convert $\varphi(\RePart x(z),\ImPart x(z))$ to an equivalent quantifier-free Boolean formula $\widetilde\varphi(y(z))$ with atomic real-algebraic polynomials $P_1,\dots,P_m$, and compute a joint budget $X\ge\max(2,2H)$ covering $P_1,\dots,P_m$ and all $4s$ box-face polynomials.
Call $B_{\mathrm{path}}$ from \Cref{thm:path-lifting} to obtain $b=B_{\mathrm{path}}(0,s,0,0)$, set $u=X^b$, and set the rational threshold $\delta = 2^{-2u} < e^{-u}$.

\emph{Step 1: Nearby points of $Z$ are path-connected inside $Z$.}
Let $z,v\in Z$ satisfy $\|z-v\|_\infty\le\delta$.
Since $z\in K_H$, $z$ satisfies the size bounds of \Cref{thm:path-lifting} ($d=r=k=0$), and $\|v-z\|_\infty\le\delta<e^{-u}$.
Apply \Cref{thm:path-lifting} with center $z$ and $\eps=e^{-u}$ to obtain a common endpoint $z'\in\C^s$ and continuous paths $\gamma_z,\gamma_v:[0,1]\to\C^s$ from $z$ and $v$ to $z'$.
We claim that both $\gamma_z$ and $\gamma_v$ lie entirely inside $Z$ (even though the ambient semialgebraic set of $\widetilde\varphi$ is not assumed closed).

Let $\gamma$ be either $\gamma_z$ or $\gamma_v$ (so $\gamma(0)\in Z$).
Because the box $K_H$ is defined by closed $(0,X)$-real constraints, \Cref{thm:path-lifting}(i) guarantees $\gamma([0,1])\subseteq K_H$.
By \Cref{thm:path-lifting}(i) (applied to those atomic polynomials $P_i$ that are not identically zero in $y$ at the actual input $\vec\theta$; any identically zero $P_i$ stays identically $0$ along $\gamma$ with zero set $[0,1]$), for every $1\le i\le m$ the sign of $t\mapsto P_i(y(\gamma(t)))$ never reverses and, once $0$, remains $0$.
By continuity, whenever the zero set $\{t\in[0,1] : P_i(y(\gamma(t)))=0\}$ is nonempty, it is a closed interval $[t_i,1]$ for $t_i=\min\{t: P_i(y(\gamma(t)))=0\}$.
Collect all these finitely many transition times $t_i$ together with $0$ and $1$, and sort them strictly as
\[
  0 = s_0 < s_1 < \cdots < s_{r+1} = 1.
\]
On each half-open interval $[s_j, s_{j+1})$ ($0\le j\le r$), every atomic polynomial $P_i$ has \emph{constant} sign equal to its sign at the left endpoint $s_j$ (those that already hit $0$ at or before $s_j$ remain $0$; those not yet $0$ at $s_j$ stay nonzero with constant sign until at least $s_{j+1}$).
We prove $\gamma(s_j)\in Z$ and $\gamma([s_j,s_{j+1}))\subseteq Z$ by induction on $j=0,\dots,r$:
at $j=0$, $\gamma(0)\in Z$; if $\gamma(s_j)\in Z$, then constancy of all atomic signs on $[s_j,s_{j+1})$ implies $\gamma([s_j,s_{j+1}))\subseteq Z$ (as $\gamma$ stays in $K_H$ and $\widetilde\varphi$ depends only on the signs of $P_1,\dots,P_m$); then because $Z$ is \emph{closed in $K_H$}, letting $t\uparrow s_{j+1}$ gives $\gamma(s_{j+1})\in Z$.
At $j=r$, taking $t\uparrow 1$ gives $\gamma(1)=z'\in Z$.
Thus $\gamma_z$ followed by the reverse of $\gamma_v$ connects $z$ to $v$ continuously inside $Z$.

\emph{Step 2: Finiteness of components and exact correspondence with a computable cell graph.}
By Step~1, any two distinct path-components of $Z$ lie at complex maximum-norm distance strictly greater than $\delta$.
Subdivide the real box $[-H,H]^{2s}$ into finitely many closed rational cubes $Q$ (allowed to share boundaries) of side length $\ell\le\delta/8$ (taking a single degenerate cell if $s=0$ or $H=0$).
For any two points $z,w$ in a single cell $Q$, $\|z-w\|_{\R,\infty}\le\ell$, so $\|z-w\|_\infty \le 2\ell\le \delta/4 < \delta$; hence $Q\cap Z$ meets at most one path-component of $Z$.
Therefore $Z$ has finitely many path-components; because distinct path-components are separated by more than $\delta$, each path-component is both open and closed in $Z$, so the connected components and path-components of $Z$ coincide.

For each cell $Q$, test whether $Q\cap Z\ne\varnothing$ by adjoining the rational linear inequalities defining $Q$ to the original formula $\varphi$ and invoking the halting algorithm of \Cref{thm:box-emptiness}.
Retain only the cells $Q$ with $Q\cap Z\ne\varnothing$, and form the finite graph $\mathcal G$ whose vertices are the retained cells and whose edges connect pairs of retained cells with nonempty intersection (decided directly by checking overlap of rational intervals in each coordinate).
If two retained cells $Q_1,Q_2$ share a point, then any $z_1\in Q_1\cap Z$ and $z_2\in Q_2\cap Z$ satisfy $\|z_1-z_2\|_{\R,\infty}\le 2\ell$, whence $\|z_1-z_2\|_\infty\le 4\ell\le\delta/2<\delta$, so $z_1$ and $z_2$ lie in the same connected component of $Z$.
Consequently, for each connected component $\mathcal K$ of the graph $\mathcal G$, the union $U_{\mathcal K} = \bigcup_{Q\in\mathcal K} Q$ meets $Z$ inside a single connected component of $Z$.
Conversely, the sets $U_{\mathcal K}$ (as $\mathcal K$ ranges over the connected components of $\mathcal G$) are pairwise disjoint finite closed sets covering $Z$; since no connected component of $Z$ can meet two disjoint closed sets covering $Z$, the connected components of $\mathcal G$ are in exact bijection with the connected components of $Z$.
This computes the number of connected components $C$ (with $C=0$ when $Z=\varnothing$), and sorting the components of $\mathcal G$ lexicographically by the rational coordinates of their lexicographically smallest cell assigns canonical indices $1,\dots,C$ independent of any approximation tolerance $\epsilon$.
The $i$-th component $Z_i = Z\cap U_{\mathcal K_i}$ is explicitly cut out inside $K_H$ by $\varphi$ conjoined with the finite disjunction of the rational box constraints of the cells in $\mathcal K_i$.

\emph{Step 3: Isolated points, finiteness, and Hausdorff approximations.}
For each index $i\in\{1,\dots,C\}$, test whether $Z_i$ contains two distinct points by invoking \Cref{thm:box-emptiness} in continuous dimension $2s$ with two independent copies of the continuous variables $(z^{(1)},z^{(2)})\in K_H\times K_H$, duplicated shift factors $(c,c)$, two copies of the \emph{original} formula $\varphi$ (with quantified variables renamed to avoid clashes) conjoined with $z^{(1)},z^{(2)}\in U_{\mathcal K_i}$, and the strict disequality
\[
  \bigvee_{j=1}^s \bigl(\RePart z_j^{(1)}\ne\RePart z_j^{(2)} \lor \ImPart z_j^{(1)}\ne\ImPart z_j^{(2)}\bigr)
\]
(when $s=0$, this empty disjunction is false, so a nonempty component is correctly classified as a singleton).
If $Z_i$ is a singleton, its distance $>\delta$ to every other component makes its unique point an isolated point of $Z$.
Conversely, if $Z_i$ contains two distinct points, then because $Z_i$ is path-connected, the image of $Z_i$ under some real coordinate projection contains a nondegenerate interval, so $Z_i$ is infinite and contains no isolated points.
Thus the algorithm computes the exact number of isolated points (equal to the number of singleton components), decides whether $Z$ is finite (iff every component is a singleton), and outputs $|Z|=C$ when $Z$ is finite.

Finally, given any rational $\epsilon>0$, subdivide $[-H,H]^{2s}$ into rational closed fine cells $Q'$ of side length $\ell'<\epsilon/4$.
For each $i\in\{1,\dots,C\}$, test $Q'\cap Z_i\ne\varnothing$ via \Cref{thm:box-emptiness} and output the finite set $F_i\subset(\Q+\ii\Q)^s$ of centers of all fine cells $Q'$ meeting $Z_i$.
Every cell $Q'$ has complex maximum-norm diameter at most $2\ell'<\epsilon/2<\epsilon$ (and distance from its center to any point of $Q'$ at most $\ell'<\epsilon/4<\epsilon$).
Hence every center in $F_i$ lies within $<\epsilon$ of a point of $Z_i$, and every point of $Z_i$ lies in some retained fine cell $Q'$ and thus within $<\epsilon$ of its center in $F_i$.
Since $Z_i$ is compact and $F_i$ is finite, the complex maximum-norm Hausdorff distance between $F_i$ and $Z_i$ is strictly less than $\epsilon$.
\end{proof}

\section{Concluding Remarks and Open Questions}\label{sec:concluding}

We close by summarizing the proof architecture of our results and highlighting three natural open directions.

\paragraph{1. Isolation of the coarse-scale comparison step.}
A central feature of our proof architecture is that the finite-precision comparison theorem (\Cref{in:comparison}, \cite[Theorem~7.6]{OAI}) enters only at the single coarse scale $g=0$ in \Cref{sec:kummer}, to supply a real-imaginary $1$-gap point on the exponential graph and base-layer short integer rows sharing a column-truncated product budget.
All precision amplification from $g=0$ to arbitrary $T\ge u$, all closed-constraint and sign-preserving graph paths, all differential rank-defect compressions onto small-integer monomial projections, and the reduction from fixed-precision lifting to arithmetic distance (\Cref{thm:distance-fixed}) rely solely on effective algebra and real algebraic geometry (\Cref{in:algebraic} and \Cref{sec:alg-analysis}).

\paragraph{2. Computability and bit complexity.}
Proof search in \Cref{lem:extraction} establishes the existence of
machines computing the thresholds. We do not obtain numerical values
for the exponents or time bounds for this search. For fixed dimension
the proof in Appendix~\ref{app:signs} fixes two such integers before reading
the input and then uses polynomially many bits of precision.
The analogous dependence in \Cref{cor:root-barrier} is on a fixed
definable real number. Finding explicit dimension-dependent exponents
would make these guarantees more useful for computation.

\paragraph{3. Reversing the reduction in general dimension.}
\Cref{thm:distance-fixed} proves that fixed-precision common exact lifting~\eqref{eq:fixed-lifting} implies the quantitative arithmetic distance lower bound without invoking \Cref{in:comparison}.
Whether the converse holds in general dimension $s\ge 1$---that is, whether the arithmetic distance lower bound alone (together with \Cref{in:algebraic}) suffices to recover fixed-precision or arbitrary-precision common exact lifting without invoking~\cite[Theorem~7.6]{OAI}---remains an intriguing open problem.
A natural test case is understanding quantitative single-coordinate separation at regular exact roots of shift-free integer exponential systems, where local invertibility must be reconciled with potentially large approximate integer relations.

\clearpage
\appendix
\section{Computing the zero set of a recurrence}\label{app:recurrences}

\begin{proof}[Proof of \Cref{cor:recurrence-zeros}]
We use just one consequence of \Cref{cor:fixed-lifting}.
For $s=r=0$ the only coordinate set is $\varnothing$, so a single small value would give a forbidden covering family.
Thus, with $b=b_2(d,0,0)$, whenever the bases satisfy \Cref{def:public-data} at budget $X$ and $X^b\le k\le e^X$, every admissible test $P$ satisfies
\begin{equation}\label{eq:recurrence-gap}
  |P(U(k))|>e^{-X^b},\qquad U(k)=(a_1^k,\ldots,a_d^k).
\end{equation}
On each of finitely many arithmetic progressions we will apply this bound to the sum contributed by the surviving roots of largest modulus.
The key point is that repeated roots increase the required budget only logarithmically in $k$.

\smallskip\noindent\textit{Removing the zero root.}
Write the recurrence as $u_{n+q}=\sum_{j=0}^{q-1}c_j u_{n+j}$ for $n\ge0$.
Here $q\ge1$.
Let $\nu$ be the multiplicity of zero in $Y^q-\sum_{j=0}^{q-1}c_jY^j$, and let $\lambda_j$ be its distinct nonzero roots, of multiplicities $m_j$.
Multiplying the generating series by the reciprocal polynomial gives
\[
  \sum_{n\ge0}u_n x^n=\frac{N(x)}{Q(x)},\qquad
  Q(x)=1-\sum_{j=0}^{q-1}c_jx^{q-j}=\prod_j(1-\lambda_jx)^{m_j},
  \qquad \deg N<q,
\]
since the recurrence cancels all coefficients of degree at least $q$ in the product.
As $\deg Q=q-\nu$, the polynomial part contributes only at indices $n<\nu$, which we check directly.
Compute the partial fractions of the proper part by equating coefficients.
For $1\le i\le m_j$, the coefficient of $x^n$ in $(1-\lambda_j x)^{-i}$ is $\binom{n+i-1}{i-1}\lambda_j^n$.
We therefore obtain computable $p_j\in\Qbar[Y]$ of degree less than $m_j$ with
\[
  u_n=\sum_j p_j(n)\lambda_j^n\qquad(n\ge\nu).
\]
An empty sum gives the entire tail as zeros.

\smallskip\noindent\textit{Finding independent phases.}
Put $\rho_j=|\lambda_j|$ and $\beta_j=\lambda_j/\rho_j$.
We need a subtuple $a=(a_1,\dots,a_d)$ of these phases, multiplicatively independent modulo roots of unity, an integer $T\ge1$ and vectors $v_j\in\Z^d$ with $\beta_j^T=a^{v_j}=\prod_i a_i^{v_{ji}}$.
We give the search explicitly.

We work with exact algebraic numbers.
To isolate the roots of a squarefree rational polynomial $f$ of degree $m$ and leading coefficient $c$, search for $m$ disjoint disks with centers $z\in\Q+\ii\Q$ and arbitrarily small rational radii $r$ satisfying $|f(z)|<|c|r^m$.
The factorization of $f$ puts a root in each disk, and sufficiently close centers exist by continuity.
For sums and products, polynomials with the desired roots are obtained by taking all pairwise sums or products of roots and using symmetry.
After removing repeated factors by a gcd, refinement identifies the desired root.
Reciprocals, conjugates and positive square roots use reciprocal polynomials, conjugate disks and the substitution $x\mapsto x^2$, respectively.
To compare two numbers, isolate their difference, test whether it is the root zero and, for a nonzero real difference, refine until its sign is clear.

For any nonempty subtuple $\gamma$ of length $p$, compute an upper bound $D_0$ for $[\Q(\gamma):\Q]$ by multiplying the degrees of defining polynomials.
Choose an integer $A\ge2$ bounding all conjugate moduli and clearing denominators so that each $A\gamma_i$ is an algebraic integer.
One can take a sufficiently large multiple of the leading coefficients of integer defining polynomials, since multiplying a root by the leading coefficient gives an algebraic integer.
The archimedean contribution to $h(\gamma_i)$ is at most $\log A$, and so is the finite contribution since $|\gamma_i|_v\le |A|_v^{-1}$ at finite places.
Thus $h(\gamma^v)\le2\|v\|_1\log A$ by the height definition and invariance under inversion.

For the search it suffices to construct a finite set $S$ containing every $y$ of degree at most $D_0$ and height at most $2p\log A$.
Indeed, each coefficient of the monic minimal polynomial of $y$ has height at most $D_0(\log 2+h(y))$.
At each place its absolute value is bounded by the product of $\max(1,|y'|_v)$ over the conjugates $y'$ in a splitting field, with an extra factor $2^{D_0}$ at archimedean places by the elementary symmetric formulas.
Summing gives the bound since the Galois group permutes the places with their local degrees.
For coprime integers $a,b$ with $b>0$, the height of $a/b$ is $\log\max(|a|,b)$ by definition.
Hence $S$ can consist of all roots of monic rational polynomials of degrees $1$ through $D_0$ whose coefficients have numerators and denominators of absolute value at most $(2A^{2p})^{D_0}$.

For $N=1,2,\dots$, inspect all $v\in\Z^p$ with $\|v\|_\infty=N$.
Declare dependence if any $\gamma^v=1$, and independence if every $\gamma^v$ on this shell lies outside $S$.
Indeed, any dependence gives $\gamma^w=1$ for some nonzero $w$ after clearing the order of a root of unity.
With $t=\|w\|_\infty$, rounding $Nw/t$ coordinatewise gives a vector $v$ on the shell with $\|tv-Nw\|_\infty\le t$.
Then
\[
  t h(\gamma^v)=h(\gamma^{tv-Nw})\le 2pt\log A,
\]
so no shell certifies independence.
In the independent case $v\mapsto\gamma^v$ is injective, so only finitely many vectors map into $S$.
The search therefore halts in both cases.
Choose a maximal independent subtuple $a$, possibly empty.
For each omitted phase, maximality gives a relation with $a$ that must involve that phase with nonzero exponent.
Search for $\beta_j^{t_j}=a^{w_j}$ with $t_j\ge1$ and $w_j\in\Z^d$, taking $t_j=1$ and the corresponding unit vector for selected phases.
Take a common multiple $T$ of the $t_j$ and put $v_j=(T/t_j)w_j$.

\smallskip\noindent\textit{Separating the moduli.}
Fix $0\le t<T$ and write $n=t+Tk$ with $k\in\N$.
For $n\ge\nu$, summing over the distinct $R=\rho_j^T$ gives
\[
  u_{t+Tk}=\sum_R R^k F_R(k,U(k)),\qquad
  F_R(Y,Z)=\sum_{j:\,\rho_j^T=R}\lambda_j^t p_j(t+TY)Z^{v_j}.
\]
Combine equal Laurent monomials and discard each identically zero $F_R$.
If none remain, output the progression of all $n\ge\nu$ in this residue class.
Otherwise let $R_0$ be the largest remaining $R$.
Clear negative powers in $F_{R_0}$ by multiplying by one monomial in $Z$, obtaining a nonzero ordinary polynomial $P(Y,Z)$ with
$|P(k,U(k))|=|F_{R_0}(k,U(k))|$.
Choose one nonzero coefficient $\sum_{i=0}^m b_iY^i$ of $P$ viewed as a polynomial in $Z$, with $b_m\ne0$.
Compute an integer $K_0\ge1$ strictly greater than $\sum_{i<m}|b_i/b_m|$, so the leading term dominates the rest at every $k\ge K_0$.
Thus $P(k,Z)$ is nonzero for every $k\ge K_0$.

\smallskip\noindent\textit{Computing the cutoff.}
For each integer $\ell\ge1$, on the block $2^{\ell-1}\le k<2^\ell$ set $X=C\ell$.
Let $D$ be the maximum $Y$-degree of the remaining $F_R$.
We detail how to choose an integer $C\ge2$ independent of $\ell$.
First bound $\deg_Z P$ and the degree of a field containing $a$ and all coefficients of $P$ by $C$, again using a product of degrees for the field.
Choose integers $A_1,B_1\ge1$ so that $A_1$ clears the algebraic denominators of these numbers and $B_1$ bounds the sum of their moduli under every embedding, counting all coefficient occurrences.
Each coefficient $\xi$ of $P(k,Z)$ has $A_1\xi$ integral and all conjugates of modulus at most $B_1 2^{D\ell}$.
Consequently
\[
 h(\xi)\le\log A_1+\log B_1+D\ell\log 2.
\]
The same bound covers the bases.
Taking $C\ge A_1+B_1+D$ suffices for these heights.

Increase $C$ so that $2^C$ bounds the sum of absolute values of all coefficients of the $F_R$ with $R<R_0$.
Choose a rational $0<\eta\le1$ with $R/R_0\le1-\eta$ for these $R$, taking $\eta=1$ if there are none.
Since each phase has modulus one,
\[
 \left|\sum_{R<R_0}(R/R_0)^k F_R(k,U(k))\right|
 \le 2^{C+D\ell}\exp(-\eta 2^{\ell-1}).
\]
Compute $b=b_2(d,0,0)$ and search for the first integer $L\ge2b$ satisfying
\[
 2^{L-1}\ge K_0,\qquad \eta 2^{L-1}>(CL)^b+C+DL.
\]
The search terminates and both inequalities persist for $\ell\ge L$, since the right side of the second grows by a factor at most $(1+1/\ell)^b\le e^{1/2}<2$ at each step.
Thus $X^b\le k<2^\ell\le e^X$ and the normalized sum over smaller moduli has absolute value less than $e^{-X^b}$.
By \eqref{eq:recurrence-gap} the leading term after division by $R_0^k$ has absolute value greater than $e^{-X^b}$, even when $d=0$ and $P(k,Z)$ is a nonzero constant.
This excludes every zero with $n\ge\nu$ and $k\ge2^{L-1}$ in this class.

Check all remaining $k<2^{L-1}$ with $t+Tk\ge\nu$ by the original recurrence, including $k=0$ when applicable.
Together with the initial indices $n<\nu$ and the progressions already found, this gives the full zero set.
The algorithm is uniform in the order once a machine computing $d\mapsto b_2(d,0,0)$ is fixed.
No running time bound is asserted.
\end{proof}

\section{Exact computation on a fixed real box}\label{app:signs}

We prove \Cref{cor:real-polytime,cor:root-barrier}. The two geometric
facts used here are special cases of \Cref{thm:nonzero-margin,thm:path-lifting}.
Fix $s\ge1$, let $K=[-1,1]^s$, and write $[P](t)=P(t,\exp t)$.

\subsection{One approximation for a list of sign tests}

For rational tests of budget $X\ge2$, with the numerator and denominator
in lowest terms, the coefficient height is the logarithm of their maximum
absolute value. We use two integers $a,b\ge8$ depending only on $s$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{A margin for nonzero values.}
For any finite test list and $t\in K$ there is a point of $K$ realizing
the same signs at which each nonzero value has modulus greater than
$e^{-X^a}$.
\item \emph{Simultaneous correction.}
For any finite test list, $t\in K$, and $0<\varepsilon\le e^{-X^b}$,
there is a point of $K$ at which every test of initial modulus at most
$\varepsilon$ vanishes and every initially nonnegative test stays
nonnegative.
\end{enumerate}

For (i) use \Cref{thm:nonzero-margin} with $d=r=0$ and $k=1$.
For (ii) use \Cref{thm:path-lifting} with $d=r=k=0$ and both the centre
and starting point equal to $t$. In the real and imaginary coordinates
of these results, use the real parts of the arguments and exponentials
in each test. Adjoin the equations $\ImPart z_j=0$ and the inequalities
$1\pm\RePart z_j\ge0$. In (i) these conditions persist by sign
preservation. In (ii) they persist because they are closed constraints.
Thus both witnesses are real and remain in $K$. Constant zero tests
can always be evaluated separately.

\begin{proof}[Proof of \Cref{cor:real-polytime}]
Let $P_1,\ldots,P_m$ be the integer polynomials occurring in the input.
Take an integer $X\ge2$ bounding the degrees, numbers of terms per
polynomial and coefficient bit lengths. With dense input we may take
$X$ polynomial in the input length. Define
\[
 q=2X^a+2,\qquad \theta=2^{-q},\qquad Y=X+q+2,\qquad
 r_0=2Y^b+4,\qquad \delta=2^{-r_0}.
\]
Then $\theta<e^{-X^a}$, $4\delta<\theta$ and
$2\delta\le e^{-Y^b}$. The larger budget $Y$ covers all tests
$\pm P_i-\theta$, since shifting the constant term costs at most
$q+1$ additional bits.

\smallskip\noindent\emph{Approximation.}
In $2s$ real variables $(t,w)$ impose the box condition and the equations
\[
 N!w_j=\sum_{\ell=0}^N (N!/\ell!)t_j^\ell,\qquad 1\le j\le s .
\]
On this algebraic graph, $|w_j|\le3$ and
$|w_j-e^{t_j}|\le 3/(N+1)!$. Replacing one factor at a time in each
monomial gives
\[
 |P_i(t,w)-[P_i](t)|
 \le 3 X^2 2^X 3^X/(N+1)! .
\]
Choose $N$ by increasing it until this rational upper bound is at most
$\delta$. Since $(N+1)!\ge 2^N$, this needs only $O(r_0+X)$ steps.

\smallskip\noindent\emph{Decoding.}
For $v_i=P_i(t,w)$ assign signs only in the following three disjoint
regions:
\[
 \begin{array}{c|ccc}
 \text{sign}&0&+1&-1\\ \hline
 \text{test}& |v_i|\le\delta&v_i\ge\theta-\delta&
                         -v_i\ge\theta-\delta .
 \end{array}
\]
Discard a point if any index fails all three tests.
Every true sign vector occurs in this decoding. Indeed, apply (i)
to one point realizing it. At the resulting point all nonzero entries
have modulus greater than $\theta$ and approximation changes every entry
by at most $\delta$.

Conversely, take an accepted point. A decoded zero gives
$|[P_i](t)|\le2\delta$. For a decoded sign $\sigma_i=\pm1$ we have
$\sigma_i[P_i](t)-\theta\ge-2\delta$. Apply (ii) once, at budget $Y$
and tolerance $2\delta$, to the tests $P_i$ for the zero entries and
$\sigma_iP_i-\theta$ for the others. A negative shifted value becomes
zero and a nonnegative one stays nonnegative. Hence a single real
point in $K$ realizes all the decoded signs, including all strict signs.

\smallskip\noindent\emph{Bit cost.}
Use Renegar's algorithm~\cite[Proposition~4.1]{RenegarI} on the
polynomials defining the box, the Taylor equations and the three
regions, after clearing positive denominators. There are $O(s+m)$
polynomials in $2s$ variables, of degree at most $\max(N,X)$ and
coefficient bit length $O(X+r_0+N\log(N+1))$. Their dense encodings
can be generated in polynomial bit time for fixed $s$. The integers
$a,b$ may be fixed in the machine, so $q,Y,r_0,N$ themselves are
polynomially bounded in the input length. Renegar's algorithm lists
the realizable real algebraic sign vectors in polynomial bit time.
Filter them as above, discard duplicates, and evaluate the original
Boolean formula on each vector. This avoids any expansion into disjunctive
normal form. The empty list gives just the empty vector.
\end{proof}

\subsection{A polynomial root barrier for each fixed definable number}

\begin{proof}[Proof of \Cref{cor:root-barrier}]
By Krapp~\cite[Definition~3.1 and Proposition~3.5]{Krapp}, $\xi$ occurs
as the first coordinate of a nonsingular solution of a square system
of exponential polynomials over the smallest subring of $\R$ closed
under exponentiation. Its coefficients are values of closed terms
formed from integers by ring operations and exponentiation. For each
occurrence of exponentiation in these coefficients, introduce a variable
$u_j$ for its argument, in order from inner to outer occurrences.
The added equations have the form
$u_j-H_j(e^{u_1},\ldots,e^{u_{j-1}})=0$ for integer polynomials $H_j$.
Their Jacobian in the new variables is unit lower triangular, and they
involve none of the original variables. The enlarged system therefore
has an invertible Jacobian at the enlarged solution $\beta$.
In particular, for some fixed $s$ and integer polynomial tuple $F$,
\[
  F(\beta,\exp\beta)=0,\qquad \beta_1=\xi,
\]
and there is a fixed closed rational box $I$ in which $\beta$ is the
only solution. Invertibility here refers to the derivative of the
composite map $t\mapsto F(t,\exp t)$.

Choose an integer $M\ge1$ with $I\subseteq[-M,M]^s$. On $K$, impose
$Mt\in I$ and $F(Mt,(e^{t_j M})_j)=0$. These are rational polynomial
tests on $(t,\exp t)$, since $M$ is a fixed positive integer. Their
unique solution is $\beta/M$. Given $p$ as in the statement, add the
test $p(Mt_1)$. The entire list has budget
$X=C(D+\lceil\log h\rceil)$ for some fixed integer $C\ge2$, since the
coefficients of the new test have modulus at most $hM^D$. Applying
(i) at $\beta/M$ preserves all the defining conditions. Its witness must
therefore be $\beta/M$ itself. This gives the claimed inequality with
$k=a$ and $c=C^a$.

For a sign query, adjoin the desired sign test on $p(Mt_1)$ to the
same fixed system and use \Cref{cor:real-polytime}. The scaling increases
coefficient bit lengths by $O(D\log(2M))$, and $s$ is fixed. For
approximation, bisect the first interval of $I$ using rational cuts
on $Mt_1$. The cuts can be cleared of denominators, and $n+O_I(1)$
queries of bit length $O_I(n+1)$ give error at most $2^{-n}$. This
proof makes no uniform claim about extracting the system or isolating
box from an arbitrary defining formula.
\end{proof}

\paragraph{A single predicate for integer powers.}
Take a fixed $\xi>0$ as in \Cref{cor:root-barrier}. We use the existential
language of ordered real fields with a constant for the base and the
single predicate $P_\xi(x)$ for $x\in\xi^\Z$. As in~\cite[Section~3]{GHM},
polynomials are explicit sums of monomials with binary integer coefficients
and unary exponents, including powers of the base symbol. The language
contains no general exponential function. The approximation procedure
above takes $n$ in unary and can return a reduced rational with binary
numerator and denominator by a final gcd computation.

For $\xi>1$, the approximation procedure and root barrier satisfy
\cite[Definition~2.2 and Theorem~2.3(2)]{GHM}. For $0<\xi<1$ use the
definable number $\eta=1/\xi>1$. It has the same set of integer
powers and its own barrier by \Cref{cor:root-barrier}. A single
existential variable $v$ with $\eta v=1$ replaces the old constant.
For $\xi=1$ the predicate reduces to equality with $1$.

For either resulting base $\eta>1$, a negated power predicate can be
eliminated using
\[
 \neg P_\eta(x)\quad\Longleftrightarrow\quad
 x\le0\ \lor\ \exists y\,\bigl(P_\eta(y)\land y<x<\eta y\bigr).
\]
Indeed consecutive powers partition the complement of $\eta^\Z$ in
the positive reals into these open intervals. Predicates on polynomial
terms can first be applied to fresh variables constrained to equal the
terms. These translations have polynomial size and give the stated
deterministic triply exponential time bound.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\bibliographystyle{alphaurl}
\bibliography{refs}
\endgroup
\end{document}